\documentclass[11pt,reqno]{amsart}
\usepackage[paper=a4paper,textwidth=154mm,textheight=236mm,centering,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,enumitem,xcolor,tikz}
\DeclareFontEncoding{T5}{}{}
\DeclareFontSubstitution{T5}{lmr}{m}{n}
\DeclareUnicodeCharacter{1EC5}{{\fontencoding{T5}\selectfont\symbol{185}}}
\DeclareMicrotypeSet[protrusion,expansion]{prose}{encoding={T1},family={rm*,sf*}}
\UseMicrotypeSet[protrusion,expansion]{prose}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9.6}{9.6}{8}{6}
\definecolor{ink}{HTML}{173E54}
\definecolor{teal}{HTML}{00615A}
\definecolor{rust}{HTML}{984524}
\definecolor{soft}{HTML}{E3F0EF}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=teal,urlcolor=ink,
    bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Computing contraction-star depth with an independence oracle},
  pdfauthor={Lucas Wolff},pdfsubject={Exact algorithms and obstructions for finite matroids}}
\setlist[enumerate]{leftmargin=*,label={\textup{(\roman*)}},itemsep=3pt,topsep=4pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\dep}{\operatorname{depth}}
\newcommand{\setm}{\smallsetminus}
\newcommand{\res}{\mathbin{|}}

\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\ax}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\makeatletter
\def\ps@oracle{%
 \def\@evenhead{\normalfont\small\thepage\hfil\scshape
   Computing contraction$^*$-depth\hfil\hphantom{\thepage}}%
 \def\@oddhead{\normalfont\small\hphantom{\thepage}\hfil
   \scshape\runhead\hfil\normalfont\thepage}%
 \let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\newmarks\oraclemarks
\newcommand{\runhead}{\firstmarks\oraclemarks}
\newcommand{\head}[1]{\marks\oraclemarks{#1}\nobreak}
\title[Computing contraction-star depth]{Computing contraction$^*$-depth\\with an independence oracle}
\author{Lucas Wolff}
\date{}
\newcommand{\cost}{\Psi}
\newcommand{\dd}{\mathcal D}
\begin{document}
\raggedbottom
\begin{abstract}
Using only independence tests, we compute the contraction$^*$-depth
$d$ of any finite matroid and construct one optimal labelled tree.
At threshold $t$ we return an optimum if $d\le t$ and an excluded
minor otherwise. Put $u=d$ for optimization and $u=t$ for the
threshold problem. On $n\ge1$ elements we deterministically use
\mbox{$2^{O((u+1)^2)}n+O(2^un\log(n+2))$} independence queries or
$2^{O((u+1)^2)}n$ rank queries. At depth one, construction can require
$\Omega(n\log n)$ independence queries or $\Omega(n)$ rank queries.
For infinitely many $d$, even the value can require $2^{\Omega(d^2)}$
rank queries on rationally representable matroids with \mbox{$n=2^{\Theta(d)}$}.
These lower bounds allow bounded error.

We select components of a contraction by testing pairs of closed sets.
This gives a restriction of depth $d$ on $2^{O(d)}$ elements. To find
a split we divide a union of fundamental circuits. Every completion
preserving the cost of this division gives the same labelled residual
matroid. The basic algorithm takes
$2^{O(2^u)}n^{O(1)}$ time. Matching groups of labels to their uses in
one successful tree reduces the exponent $O(2^u)$ to
\mbox{$O(2^u/((u+1)2^{\log^*(u+2)}))$}.

For nonzero matrices over any field we minimize dual tree-depth by
invertible row operations, with depth as the sole parameter. The rational
bit bound includes the multiplier.
\end{abstract}
\maketitle
\pagestyle{oracle}

\section{Introduction}\label{sec:intro}
\head{Introduction}

How far can invertible row operations reduce the dual tree-depth of a matrix?
Arrange the rows in a rooted forest so that the nonzero entries of each
column lie on one root path. Minimizing the number of rows on a longest
path gives the \emph{dual tree-depth}. Consider this row change over any field.
\[
 \begin{pmatrix}
  1&0&0&1\\
  0&1&0&1\\
  0&0&1&1
 \end{pmatrix}
 \xrightarrow{\ (R_2,\,R_1-R_2,\,R_3)\ }
 \begin{pmatrix}
  0& 1&0&1\\
  1&-1&0&0\\
  0& 0&1&1
 \end{pmatrix}
 \qquad
 \begin{tikzpicture}[baseline=-.95cm, x=1cm, y=.85cm,
      dot/.style={circle,fill=ink,inner sep=1.55pt},
      every label/.style={font=\small},font=\small]
 \draw[ink,line width=.85pt] (0,0)--(0,-1)--(-1,-2) (0,-1)--(1,-2);
 \foreach \v in {(0,0),(0,-1),(-1,-2),(1,-2)} \node[dot] at \v {};
 \node[right] at (0,-.45) {row 1};
 \node[left] at (-.52,-1.43) {row 2};
 \node[right] at (.52,-1.43) {row 3};
 \node[below] at (-1,-2) {$1,2$};
 \node[below] at (1,-2) {$3,4$};
 \end{tikzpicture}
\]
On the left the last column forces all three rows onto one path.
With any three columns as a basis, the remaining one uses all three
rows since every triple is independent. On the right two levels suffice.
With a root added, edges represent rows and leaves carry column labels.

Chan, Cooper, Koutecký, Kráľ and Pekárková~\cite[Theorem~1]{CCKKP}
showed that for a nonzero matrix the optimum under invertible row
operations equals the \emph{contraction$^*$-depth} of its column
matroid (see~\cite[Theorem~1]{BKKPS} for the nonzero hypothesis).
For optimum $d$, Kardoš et al.~\cite[Section~3]{KKLM} construct a tree
of height at most $4^d$ in polynomial oracle time. Can we find an
\emph{optimal} tree in time $g(d)n^{O(1)}$ on $n$ elements using only
independence tests? We give such an algorithm for every finite matroid,
even one with no matrix representation.

Let $M$ be a matroid on a finite set $E$ of \emph{labels}.
The rank $r(Y)$ is the size of a largest independent subset of $Y$.
For columns this is their span dimension, at most the number of rows
they use.

A \emph{depth-decomposition} consists of a rooted tree $T$ with $r(E)$
edges and a map $f\colon E\to V(T)$. The union $P(Y)$ of the edge
sets of the root paths to $f(Y)$ must satisfy
\begin{equation}\label{eq:cover}
                         r(Y)\le |P(Y)|\qquad(Y\subseteq E).
\end{equation}
The contraction$^*$-depth $\delta(M)$ is the minimum height, measured in
edges on a longest root path. A path of length $r(E)$ with all labels at its end works,
even at rank zero. Labels may be moved down to leaves, since each path
union $P(Y)$ can only grow~\cite[Lemma~3.2]{KKLM}.

In the example each label uses two edges and every triple uses all
three, so~\eqref{eq:cover} holds. At height one, pairwise independence
would require four root edges. The optimum is two.

Write $a_i$ for the original columns. The first edge represents
$a_1+a_2=a_4-a_3$, which the row change sends to $(1,0,0)^{\mathsf T}$.
Modulo this direction, $a_1,a_2$ span one line and $a_3,a_4$ another.
A \emph{principal} contraction$^*$-tree requires directions generated
by matroid elements~\cite[Section~2.4]{BKKPS}. Projecting along any
one column leaves three pairwise independent columns of rank two,
so two more levels are needed.

\step{Why depth alone matters}
Earlier finite-field and integer algorithms use the field order
or a bit bound on entries.
Neither is controlled by depth. Take arbitrarily many distinct
columns $(1,j)^{\mathsf T}$ over $\Q$. Three already force
depth two and two rows suffice for all of them. Over a field of order
$q$ there are only $q+1$ lines in a plane. Over $\Q$ any two independent
rows still distinguish the lines, precluding a fixed bit bound.

\subsection{Results}
An independence oracle answers one bit per subset of $E$. A rank
oracle returns the integer rank. Each answer costs one unit and time
includes forming the query. Write $n=|E|$ and $d=\delta(M)$.
In the global bounds all polynomial exponents are absolute.
Heights and thresholds are nonnegative integers. Logarithms
are binary, with $\log^* x$ counting iterations down to at most one.
Set
\[
                  \cost(u)=\frac{2^u}{(u+1)2^{\log^*(u+2)}} .
\]

\begin{theorem}[Oracle optimization]\label{thm:main}
For every finite matroid a deterministic algorithm finds $d$ and one
depth-decomposition of height $d$. Given a threshold $t$, it returns
an optimum if $d\le t$, and otherwise a minor of depth greater than
$t$ whose every proper minor has depth at most $t$.

Put $u=d$ for optimization and $u=t$ for the threshold problem.
Either oracle gives time \mbox{$2^{O(\cost(u))}(n+1)^{O(1)}$}.
The respective query bounds are
\begin{align*}
 \text{independence}\quad&
 2^{O((u+1)^2)}(n+1)+O\bigl(2^u(n+1)\log(n+2)\bigr),\\
 \text{rank}\quad&2^{O((u+1)^2)}(n+1).
\end{align*}
\end{theorem}

We specify the excluded minor by its surviving and contracted labels.
Checking its depth independently at variable $t$ is a separate computation.
For $d>0$ optimization can also supply one for $d-1$.
The bounds hold for the dual with the original oracle
(Corollary~\ref{cor:dual} and Theorem~\ref{thm:ranks}).

The lower bounds in size and depth are separate, even with bounded error
(Section~\ref{sec:lower}). At depth one, construction can require
$\Omega(n\log n)$ independence queries or $\Omega(n)$ rank queries.
Deciding whether the depth is at most one takes $O(n)$ randomized
independence queries and can require $\Omega(n)$ rank queries.
For infinitely many $d$, even the value can require $2^{\Omega(d^2)}$
rank queries on rationally representable matroids with $n=2^{\Theta(d)}$.
This gives no such time lower bound for a supplied matrix.

\begin{theorem}[Restrictions and obstructions]\label{thm:size}
Every matroid of depth $d$ has a restriction of depth $d$ on
$2^{O(d)}$ elements. Each excluded minor for depth at most $t$
has depth exactly $t+1$ and size $2^{O(t)}$. For $t\ge1$ the
same size bound holds for restriction-minimal failures, with the
sole possible exception of circuits.
\end{theorem}

A circuit is a minimal dependent set. One of size $k$ has depth
$\lceil\log k\rceil$, yet every proper restriction has depth at most
one. Thus circuits require the exception and at $k=2^d$, $d\ge2$,
also show the need for exponential size.

We can protect any $A\subseteq E$ at a factor $1+|A|$ in the size bound.
The same restriction preserves depth in every extension by labels
$Q$ that gain the same rank over $A$ as over $E$, even after
contracting any subset of $A\cup Q$. The new depth can be arbitrarily
large (Theorem~\ref{thm:move}).

\begin{theorem}[Row operations]\label{thm:matrix}
Given a nonzero $m\times n$ matrix $A$ over any field, one can
compute an invertible $m\times m$ matrix $D$ minimizing the dual
tree-depth of $DA$, and an attaining row forest. With $d$ the
optimum, this takes $2^{O(\cost(d))}(m+n+1)^{O(1)}$ operations
in the exact field model with zero tests. For explicit rational
input the bit cost, including $D$, is $2^{O(\cost(d))}$ times a
fixed polynomial in the input bit length.
\end{theorem}

\subsection{Earlier results and conventions}
With variable threshold, decision is NP-complete even over a fixed
finite field~\cite[Theorem~12]{BKKPS}. Chan et al.\ optimize with
parameters depth and field order~\cite[Theorem~31 and Corollary~32]{CCKKP}
or, for integers, depth and input entry complexity~\cite[Theorem~3]{CCKKP}.
Briański et al.~\cite{BKKPS} attribute Theorem~7, the rational
version, to Chan et al.\ (see Section~\ref{sec:matrix}). Theorem~8
either rules out joint bounds $t,e$ on depth and entry complexity
or meets $t$ with entry complexity bounded in terms of $t,e$.

Over $\Q$ they also minimize dual tree-depth with just one parameter,
a bound on the largest $\ell_1$-norm $c_1(A)$ of a primitive circuit
relation~\cite[Corollary~2]{BKKPS}. For $A=[1\ N]$, $N=1,2,\ldots$,
the depth is one but $(N,-1)$ gives $c_1(A)=N+1$.

Gajarský, Pekárková and Pilipczuk~\cite[Theorems~1 and~42]{GPP}
bound the size of a matroid of depth $d$ for which every single
deletion lowers the depth, with dependence on field order or rational
entry complexity. We use rank tests in place of a finite alphabet.
Korhonen and Oum~\cite{KO} give a fixed-parameter algorithm for
branch-width of connectivity functions. The connectivity function
alone cannot determine our depth. A circuit and its dual, a parallel
class, have the same connectivity function and can have arbitrarily
different depths.

Kardoš, Kráľ, Liebenau and Mach introduced our parameter as branch-depth
\cite[Definition~3.1 and Lemma~3.2]{KKLM}. We follow Briański et al.~\cite{BKKPS}
to distinguish it from the connectivity-function branch-depth of
DeVos, Kwon and Oum~\cite{DKO}. Our $\delta$ agrees with
Definition~4.9 of Balabán et al.~\cite{BHJP}. On nonempty matroids
their recursive $\mathrm c^*$-depth equals $\delta+1$, except that
both values are one on positive-rank matroids consisting entirely
of loops and coloops~\cite[Theorem~4.13]{BHJP}.
Numbering of cited results follows the listed preprints where given,
with journal numbering for~\cite{BKKPS}.

\subsection{How the algorithms work}
Contract a basis to reach rank zero. Release its elements one by one.
Each release adds at most one edge above the root. How do we turn
this slightly taller tree back into an optimum?

\step{Compress, solve, restore}
The common path above a split pays for the rank shared by its two
sides, as in the opening example. On each side we contract the exterior.
The rank left on a component is its \emph{private} rank. If there are
too many components, we delete some from the original matroid and
optimize the restriction. We must put them back even if the new tree
looks entirely different.

Measure a collection by the rank it loses on contracting the exterior.
Close it by adding all components causing no further loss. Our attachment
rule uses this closure to decide which branches must receive a missing
component. If two are incomparable or one is too deep, we get two closed
sets missing that component.

\emph{Before} seeing a tree of height at most $H$ we keep $H+1$ disjoint
layers. Each supplies a witness outside both sets, with private depth at
least that of the missing component. The witnesses may depend on the pair.
Pivots chosen from the leaves up would give them distinct edges on
one path of length at most $H$, a contradiction. A weighted count bounds
the restriction size
(Sections~\ref{sec:trees}--\ref{sec:algorithm}).
Example~\ref{ex:seven} goes from 17 columns to 7 and back.

\step{Search on the small restriction}
Guess how a split divides a few fundamental circuits. All completions
preserving the cost of this division give the same labelled residual
matroid, so one suffices. This completes the basis release algorithm
in $2^{O(2^u)}(n+1)^{O(1)}$ time (Theorem~\ref{thm:basic}).
The pivots also realize any prescribed tree for a matrix
(Section~\ref{sec:matrix}).

\step{Fewer queries}
To avoid scanning the input at each release, we learn the fundamental
circuits of one basis and merge small restrictions up a guide forest
(Section~\ref{sec:queries}). We choose deletions before seeing the tree
but allow surviving labels to move on restoration (Theorem~\ref{thm:move}).
This gives Theorem~\ref{thm:size} and limits local inputs to $2^{O(t)}$
labels at threshold $t$. Rank queries reveal many incidences at once,
removing the logarithmic factor in $n$
(Section~\ref{sec:rankaccess}).

\step{Less time}
Both algorithms can use the basic search (Section~\ref{sec:search}). Only the sharper time
bound needs Appendix~\ref{sec:fast}. It replaces exhaustive division by
matching groups of labels to their uses in \emph{one} successful tree.
The groups need not be interchangeable in other trees.

\section*{Methodology}
\head{Methodology}
The author initiated a research program in computational complexity
in September 2026 with GPT-6 Astra. The work continued with GPT-6.2 Astra
in November and GPT-6.3 Astra in December. The author contributed to the
initial ideas and subsequent changes of direction, led the investigation
of matroid depth, coordinated independent AI reviews and was closely
involved in revising the paper for readability and coherence.

Generative AI was used extensively for research, writing, revision,
code, formal proofs and checks. GPT-6.3 Astra led the mathematical research on matroid
depth, drafting and review with Gemini 4 Neon, Gemini 4 Carbon, Claude Fable 5.2 and
Claude Opus 5.5. Neon led revisions addressing seven groups of findings.
A separate Neon reader checked them. Astra and Neon each reviewed the mathematics
of an earlier 50-page draft. Another Neon reader compared Astra's edited exposition
with it. Astra prepared both TeX sources and reconciled the reviews.

The Lean~4 supplement is available at
\href{https://github.com/LucBefpon/matroid-depth-lean/tree/v1.0.0}{\nolinkurl{github.com/LucBefpon/matroid-depth-lean}}
(version~1.0.0). All 125 modules passed fresh replay with Lean's standard
kernel. The formal proofs cover the restriction and obstruction bounds
in Theorem~\ref{thm:size} and the relocation argument in
Theorem~\ref{thm:move}. They also verify a slower optimizer using $S(H)$
from~\eqref{eq:bounds}, a coarser independence-query bound, threshold
decision without minor extraction and optimal row operations over fields
with decidable equality. Finite tests covered small optima and parts of
the faster search. The written proofs establish the faster algorithm,
minor extraction, the sharper query bounds, the lower bounds and the
time, field-operation and bit estimates. No proof requires running code.

\section{Trees, pivots and splits}\label{sec:trees}
\head{Pivots in a prescribed tree}

How many components of a contraction can meet two given branches?
We assign each positive-rank component a distinct edge above all its
labels.

\subsection{Rank and contraction}
Write $r=r_M$ for the rank function and $r(M)=r_M(E)$. The rank
axioms say that $r$ is nondecreasing and integer valued,
$0\le r(X)\le|X|$, and $r(U)+r(V)\ge r(U\cup V)+r(U\cap V)$.
This last property, submodularity, is equivalent to diminishing
returns. For $Y\subseteq Z$,
\begin{equation}\label{eq:diminish}
         r(Y\cup X)-r(Y)\ \ge\ r(Z\cup X)-r(Z).
\end{equation}
The closure $\cl_M(Y)$ consists of the labels spanned by $Y$, that
is, those $e$ with $r(Y\cup\{e\})=r(Y)$. A \emph{flat} equals its
closure. Restriction $M\res B$ keeps the ranks on subsets of $B$.
Deleting $B$ means restricting to $E\setm B$. Contracting $B$ gives
the matroid $M/B$ on $E\setm B$ with $r_{M/B}(X)=r(B\cup X)-r(B)$.
For a matrix this amounts to taking the remaining columns modulo the
span of $B$. A \emph{minor} results from deletions and contractions,
which commute on disjoint sets by the rank formula. By~\eqref{eq:diminish},
the rank lost on a set by a further contraction is nondecreasing in that
set, so zero loss on a set passes to all its subsets.

A \emph{direct sum} has ranks adding over its parts. Equality on
the whole ground set implies equality on subsets by~\eqref{eq:diminish}.
A component is a nonempty indecomposable summand. A matroid with one
component is connected. Each loop (a rank-zero label) forms a component.
Nonloops spanning the same flat form a \emph{parallel class}.
A set $X$ is independent if $r(X)=|X|$. A maximal independent subset
of a set is a \emph{basis} of it and has size its rank. Greedy extension
works since a set spanned element by element is spanned as a whole,
by~\eqref{eq:diminish}.

For a basis $D$ of $M$ and $e\notin D$, there is a unique circuit in
$D\cup\{e\}$, the \emph{fundamental circuit} of $e$. Indeed the union
of two distinct circuits has rank at most its size minus two by
submodularity, since their intersection is independent. In particular,
removing any common element of two distinct circuits leaves a set
containing a circuit. A coloop is a label in every basis or,
equivalently, in no circuit. The basis labels $x$ on the fundamental
circuit of $e$ are exactly those exchangeable for $e$, meaning that
$D-x+e$ is a basis.

The \emph{fundamental graph} joins each nonbasis label to its
exchangeable basis labels. Its components are the matroid components.
Indeed no circuit crosses a direct sum, and each graph component
is spanned by its basis labels, so their ranks sum to $r(E)$.
This finds the components in polynomial time. A rank needs at most
$n$ greedy independence tests. Combining all contractions reduces
a minor rank to at most two original ranks.

\subsection{One inequality per edge}
For a nonroot vertex $v$ write $X_v$ for the labels at or below $v$,
$m_v$ for the number of edges in that branch including the edge
entering $v$, and $\dep_T(v)$ for the length of its root path.
The \emph{capacity} of a set is the rank lost on deleting it,
\[
                        \nu_M(X)=r(E)-r(E\setm X).
\]
It is nondecreasing and superadditive on disjoint sets by submodularity.
\begin{lemma}\label{lem:local}
For a tree with $r(E)$ edges and a label map, \eqref{eq:cover} is
equivalent to
\begin{equation}\label{eq:local}
                m_v\le\nu_M(X_v)\qquad(v\ne\text{root}).
\end{equation}
\end{lemma}
\begin{proof}
The paths of $E\setm X_v$ miss the entire branch. This is the
necessity argument in~\cite[Lemma~6]{BKL}. Conversely, the edges
missed by $P(Y)$ split into maximal missed branches. Their label
sets are disjoint subsets of $E\setm Y$. Hence the number of missed
edges is at most $\nu_M(E\setm Y)=r(E)-r(Y)$.
\end{proof}

Lemma~\ref{lem:local} explains the tree encoding in the separate Lean development.
The branch sets are nonempty by~\eqref{eq:local} and laminar (nested
or disjoint), with multiplicities. Order them by inclusion below the
root, stacking equal copies. Place each label at the last copy of its
least containing set, or at the root if absent. For each set it
suffices to check~\eqref{eq:local} at its highest copy.

We recall minor monotonicity~\cite[Proposition~3.3]{KKLM} in a form
that also transforms a given tree. To delete a noncoloop, erase its
label. Contracting a loop has the same effect. To contract a nonloop
$e$, contract the tree edge entering $f(e)$ and erase $e$. Such an
edge exists by~\eqref{eq:cover}. A set $Y$ whose paths lose that edge
previously covered the entire path of $e$, so $r(Y\cup\{e\})-1$
is at most its new path count. For all other sets use $r_{M/e}(Y)\le r(Y)$.
Deleting a coloop agrees with contracting it. For several deletions,
test coloop status afresh after each one. Conversely, given a tree
for $M/e$ with $e$ a nonloop, put one edge above its root and place
$e$ at the old root. Every nonempty set gets the extra edge, as required
by the contraction formula. In particular
\begin{equation}\label{eq:step}
                   \delta(M/e)\le\delta(M)\le 1+\delta(M/e).
\end{equation}

The depth of a direct sum is the maximum of the depths of the summands,
by restriction in one direction and identifying the roots in the other.

The circuit bound of~\cite[Proposition~3.4]{KKLM} is sharp.
\begin{lemma}\label{lem:circuit}
A circuit on $k$ elements has depth $\lceil\log_2 k\rceil$.
Every circuit of a matroid of depth $d$ has at most $2^d$ elements.
\end{lemma}
\begin{proof}
On a circuit with $k\ge2$ put all labels at leaves. Every nonroot
vertex has $X_v\ne\varnothing$ by~\eqref{eq:local}, so
$\nu(X_v)=|X_v|-1$ and
$b_v=|X_v|-m_v\ge1$. At the children of the root the $b_v$ sum
to one. At the children of another internal vertex $v$ they sum to
$b_v+1\le2b_v$. At a leaf $|X_v|=b_v+1\le2b_v$. Thus in a tree of height $d$,
\[
      |X_v|\le 2^{d-\dep_T(v)+1} b_v
\]
by induction from the leaves. Summing at the children of the root gives
$k\le2^d$.

For $k=2^j$ and $j\ge1$, use one edge followed by a complete binary
tree of height $j-1$, assigning two labels to each leaf. There are
$2^j-1$ edges and $b_v=1$ throughout. Shorter circuits are obtained by
contractions, and a singleton loop has depth zero. Now use minor
monotonicity for the last assertion.
\end{proof}

\subsection{Separating the contributions of summands}
The next simple choice of pivots will also recover matrix coordinates.
\begin{lemma}\label{lem:pivot}
Fix a depth-decomposition of $M$.
Process the nonroot vertices in postorder, with children before parents.
At $v$ one can choose a pivot $e_v$ outside the closure of
$(E\setm X_v)\cup\{\text{previous pivots}\}$. For each $v$ the
pivots of its branch are independent after contracting $E\setm X_v$.
\end{lemma}
\begin{proof}
Every pivot is in its own branch. Among previous pivots only the
$m_v-1$ from proper descendants can lie in $X_v$. By~\eqref{eq:local}
the set to be avoided has rank at most $r(E)-1$. This proves existence.
Each of the $m_v$ choices in the branch increases rank even in the
presence of $E\setm X_v$, since its own exterior contains this set.
\end{proof}

Fix a set $B\subseteq E$ and let $(C_i)_{i\in I}$ be the components of
$M/B$. We call $M_i=(M/B)\res C_i$ the \emph{private matroid} on $C_i$.
Write $p_i=r_{M_i}(C_i)$ and $h_i=\delta(M_i)$. The exterior $B$ can
be empty or dependent. Put $C_J=\bigcup_{i\in J} C_i$ for $J\subseteq I$.

\begin{lemma}[Edge assignment]\label{lem:colors}
Let $T$ be any depth-decomposition of $N=M\res(B\cup C_R)$, where
$R\subseteq I$. For each $i\in R$ one can mark $p_i$ edges, disjointly
over $i$, such that contracting the unmarked edges for that $i$ and
keeping just its labels gives a depth-decomposition of $M_i$.
The remaining edges similarly realize $M\res B$.
If $p_i>0$, the marks for $i$ have a unique top edge $a_i$.
It lies on every path to $C_i$, and its upper endpoint $u_i$ satisfies
\begin{equation}\label{eq:top}
                   \dep_T(u_i)+h_i\le \operatorname{height}(T).
\end{equation}
\end{lemma}
\begin{proof}
Consider the direct sum
\[
                    D=(M\res B)\oplus\bigoplus_{i\in R}M_i.
\]
It has the same total rank as $N$. Also $r_D(Y)\le r_N(Y)$ for
every $Y$, since adding $Y\setm B$ to $Y\cap B$ gains at least
as much rank as adding it to $B$. Thus $T$ also works for $D$.

Use Lemma~\ref{lem:pivot} in $D$ and mark an edge for $i$ if its
pivot is in $C_i$. The pivots form a basis of $D$, so exactly $p_i$
edges are marked for $i$. In every branch at $v$, the number of such
marks is at most $\nu_{M_i}(X_v\cap C_i)$ by the last assertion of
the pivot lemma and rank additivity. After contracting all edges except
these marks, each surviving edge still has exactly the same labels
of $C_i$ below it. Its test~\eqref{eq:local} is precisely the bound
just proved. The same argument applies to the pivots in $B$.

If $p_i>0$, connectedness rules out loops in $M_i$, so no label
can stop at the root of its projected tree. Partitioning the labels
by root branch gives a direct sum, since their ranks are bounded by
the respective edge counts, which sum to $p_i$. Each branch is
nonempty by~\eqref{eq:local}, so there is just one. The unique
first edge survives from an edge $a_i$ of $T$, so every path to $C_i$
uses it. All the marks for $i$ are in this branch. The projected
height is at most $\operatorname{height}(T)-\dep_T(u_i)$.
\end{proof}

\begin{corollary}\label{cor:exceptions}
In Lemma~\ref{lem:colors} let $T$ have height $t$, and call the
components indexed by $R$ retained.
\begin{enumerate}[beginpenalty=10000]
\item If $\dep_T(w)>t-h$, at most $t$ retained components of private
depth at least $h$ meet $X_w$.
\item If $w$ and $w'$ are incomparable, at most $t$ retained components
meet both $X_w$ and $X_{w'}$.
\end{enumerate}
\end{corollary}
\begin{proof}
In (i), we necessarily have $h>0$. A first mark $a_i$ on a path to a
label below $w$ cannot
be strictly below $w$, by~\eqref{eq:top}. Thus it is one of the edges
on the path to $w$. In (ii) it must be on the common prefix of the
two paths. The marks are distinct. A rank-zero component is a single
loop of $M/B$ and cannot contribute in either case.
\end{proof}

\subsection{The cost of a split}
\head{The cost of a split}
For any two sets, possibly overlapping, put
\[
       \lambda_M(A,B)=r(A)+r(B)-r(A\cup B).
\]
This \emph{local connectivity} is nondecreasing in each argument
by~\eqref{eq:diminish}. For columns it is the dimension of the
intersection of the two spans.
For a bipartition of $E$ into two nonempty sets $A,B$, call
$k=\lambda_M(A,B)$ its \emph{cost}. Write
\[
                    D_{A,B}=(M/B)\oplus(M/A).
\]
The two summands have label sets $A$ and $B$. Call $D_{A,B}$
the \emph{residual matroid} of the split. For columns, quotient by
the intersection of the two spans. Their images now meet only in zero,
and the projected columns represent $D_{A,B}$. In the opening example
the split $\{1,2\},\{3,4\}$ costs one and leaves two parallel pairs.

\begin{lemma}\label{lem:binary}
If $|E|\ge2$, then
\begin{equation}\label{eq:binary}
       \delta(M)=\min_{A\mathbin{\dot\cup}B=E}
        \bigl(\lambda_M(A,B)+\delta(D_{A,B})\bigr),
\end{equation}
with nonempty parts. An optimal split and optimal trees of its two
summands give an optimal tree of $M$. Conversely, from \emph{any}
tree of height at most $h$ one can find in polynomial time a split
and trees of its two summands of height at most $h-k$.
\end{lemma}
\begin{proof}
This split is the $\mathrm c^+$-transformation of Balabán
et al.~\cite[Definition~2.1]{BHJPplus}. Their earlier work gives
the corresponding split for recursive $\mathrm c^*$-depth and uses
a common path to build a tree~\cite[Lemmas~5.3 and~5.5]{BHJP}.
We give the argument in our height convention, including how to
split a prescribed tree. The ranks of $M/B$ and
$M/A$ are $\nu_M(A)$ and $\nu_M(B)$, summing to $r(E)-k$. Their
capacities on their own subsets agree with those of $M$. Identify
the roots of their trees and add $k$ common edges above the result.
This gives $r(E)$ edges. The tests~\eqref{eq:local} still hold,
including on the common path.

Conversely, in the given tree for $M$ let $\ell$ be the number of
initial edges common to all label paths. At the end of this prefix
separate the remaining branches and individual labels there into two
nonempty parts $A,B$. No branch leaves the prefix earlier
since~\eqref{eq:local} rules out empty branches, and a single remaining
branch without labels at the end of the prefix would extend it. The edge
counts $e_A,e_B$ below the prefix on the two sides satisfy
$e_A\le\nu_M(A)$ and $e_B\le\nu_M(B)$ by the local tests and
superadditivity. Since $e_A+e_B=r(E)-\ell$, the two deficits sum to $\ell-k$.
Complete each side
by adding its deficit as a common path above it. These are trees for
$M/B$ and $M/A$, each of height at most $h-\ell+(\ell-k)$. The construction
uses only the tree and ranks.
Applying it with $h=\delta(M)$ proves the reverse inequality.
\end{proof}

\subsection{The same recurrence in the dual}\label{sec:dual}
The dual $M^*$ has rank $r^*(X)=|X|-r(E)+r(E\setm X)$.
Submodularity and the zero-one increments of $r$ give the rank
axioms. Bases correspond by complementation. By substitution,
duality interchanges deletion with contraction, is involutive
and preserves the cost of bipartitions.
In particular it preserves the component partition.
Consequently a cut cannot increase in cost on passing to a minor
and restricting both parts. For deletion this is monotonicity of
$\lambda$ in its arguments, and for contraction use duality.
For a representation $[I\ B]$, the matrix $[-B^{\mathsf T}\ I]$
represents the dual, since complementary maximal minors agree
up to sign by expanding along unit columns.

For a matroid $N$ write $\dd(X)=\delta((N\res X)^*)$.
On a singleton this is one for a loop of $N$ and zero otherwise.
It is zero on the empty set and nondecreasing by minor monotonicity.
For $|X|\ge2$, Lemma~\ref{lem:binary} gives
\begin{equation}\label{eq:split}
 \dd(X)=\min_{A\mathbin{\dot\cup}B=X}
   \left(r_N(A)+r_N(B)-r_N(X)+\max\{\dd(A),\dd(B)\}\right),
\end{equation}
again with nonempty parts. Thus in the dual description both
children are simply restrictions.

\section{Selecting and restoring components}\label{sec:selection}
\head{Testing two closed sets}

A useful precedent comes from graph treedepth. In the cores of
Chen et al.~\cite[Definition~4.1 and Lemma~4.8]{Chen}, each set of
at most two ancestors adjacent to an omitted subtree is also
adjacent to several sibling subtrees of at least the same height
whose roots are retained. This permits reattachment in a new
recursively optimal elimination forest. Here the attachment tests
will depend on the \emph{future} tree. We select witnesses in advance
for every pair of closed sets in a rank calculation.

\subsection{Selection by two closed sets}
Recall the components $C_i$ of $M/B$, with private ranks $p_i$ and
depths $h_i$. On sets of indices $J\subseteq I$ put
\begin{equation}\label{eq:rho}
             \rho(J)=r_M(C_J)-\sum_{i\in J}p_i,\qquad b=\rho(I).
\end{equation}
The \emph{excess} $\rho(J)$ is the rank $C_J$ loses on contracting
$B$. In particular $b=r_M(B)+r_M(E\setm B)-r_M(E)$ is the connectivity
across the partition. The excess is integer valued, submodular and
zero on the empty set. It is nondecreasing since adding $C_i$ to
$C_J$ for $i\notin J$ gains at least $p_i$, as one sees by first
adjoining $B$. Even a single index can have excess greater than one.
We use the closure
\[
           \cl(J)=\{i\in I:\rho(J\cup\{i\})=\rho(J)\}.
\]
Diminishing returns makes $\cl$ monotone and allows all of $\cl(J)$
to be added at once without increasing $\rho$. Thus $\cl(J)$ is
\emph{closed}, meaning it equals its closure. We take closure in $I$
even when selecting from a subset.
For columns, $\rho(J)$ is the dimension of $\langle C_J\rangle\cap\langle B\rangle$,
and closure adds those indices whose inclusion leaves this subspace unchanged.

Closure lets us predict a rank gain even when only part of the
exterior is known. We have
\begin{equation}\label{eq:absorb}
 \left.
 \begin{aligned}
       j&\in\cl(J),& j&\notin J,\\
       C_J&\subseteq Y,& C_j\cap Y&=\varnothing
 \end{aligned}\right\}
 \quad\Longrightarrow\quad r_M(Y\cup C_j)-r_M(Y)=p_j .
\end{equation}
Indeed the gain is $p_j$ at $C_J$ and still $p_j$ over
$E\setm C_j$ by the direct sum in $M/B$.

\begin{lemma}[Ordered selection]\label{lem:select}
Given $G\subseteq I$ and the private depths, one can choose
$L\subseteq G$ of size at most $2^b-1$ with the following property.
For any two closed sets $P,Q$ (possibly equal) and any $i\in G$,
\begin{equation}\label{eq:pair}
     i\notin P\cup Q\quad\Longrightarrow\quad
      \text{some } j\in L\setm(P\cup Q)\text{ has }h_j\ge h_i.
\end{equation}
Moreover, for every $X\subseteq L$,
\begin{equation}\label{eq:four}
                 \sum_{i\in X}4^{\rho(\{i\})}\le 2\cdot4^{\rho(X)}.
\end{equation}
The choice takes $2^{O(b)}(|E|+1)^{O(1)}$ time with an independence
oracle.
\end{lemma}
\begin{proof}
Start with $L=\varnothing$. Process $G$ in order of nonincreasing
$h_i$, breaking ties arbitrarily. Accept $i$ into $L$ if two closed sets
missing $i$ cover all earlier acceptances. For a rejected $i$, every
pair missing it must miss an earlier acceptance, which has depth at
least $h_i$. For an accepted $i$ take $j=i$. This proves~\eqref{eq:pair}.

\step{How to test acceptance}
We use the branching argument of Korhonen and
Oum~\cite[Proposition~3.1]{KO} for covering a polymatroid by three
proper flats. Here we cover the earlier acceptances by two closed
sets that must both avoid $i$. Start at $(J,K)=(\varnothing,\varnothing)$.
Abandon a branch if $i\in\cl(J)\cup\cl(K)$. Otherwise, if this union
covers the earlier acceptances, it gives the desired pair.
If not, take any uncovered earlier acceptance $x$ and branch by adding
it either to $J$ or to $K$. For any witnessing pair $P,Q$ we can always
follow a branch keeping $J\subseteq P$ and $K\subseteq Q$. On such
a branch neither closure can contain $i$. Each step strictly increases
$\rho(J)+\rho(K)$, which is at most $2b$. This proves correctness
and bounds the number of nodes per test by $2\cdot4^b$.
Rank tests for closure give the time bound.

\step{Bounding the list}
For every $X\subseteq L$ we have $|X|\le 2^{\rho(X)}-1$. If $X$
is nonempty, take its \emph{last} acceptance $i$ and the closed sets
$P,Q$ that witnessed it. They cover $X\setm\{i\}$. Both $X\cap P$ and
$X\cap Q$ have excess strictly below $\rho(X)$, since adding $i$ to
either raises its excess. In particular a nonempty $X$ has positive
excess. Induction on $\rho(X)$ gives
\[
          |X|\le 1+|X\cap P|+|X\cap Q|
                 \le 1+2(2^{\rho(X)-1}-1).
\]
This proves the first bound. For~\eqref{eq:four} use the same induction,
charging the last acceptance at most $4^{\rho(X)}$ and each of the two
smaller sets at most $2\cdot4^{\rho(X)-1}$. Their sum is at most
$2\cdot4^{\rho(X)}$. The base case is the empty set.
\end{proof}

The guarantee~\eqref{eq:pair} for two closed sets and the cardinality
bound $2^b-1$ also follow from Kundu, Nandi and
Saurabh~\cite[Lemma~5]{KNS} (avoiding two hyperplanes) applied to one
representative per positive-rank index in the natural matroid of
$\rho$~\cite[Lemma~5.3]{BCF}. Here we additionally need the weighted
bound~\eqref{eq:four} and a selection test with parameter dependence
$2^{O(b)}$ rather than $2^{O(b^2)}$.

\subsection{Restoring deleted components}\label{sec:reduction}
\head{Restoring deleted components}

Fix a height bound $H$. Apply Lemma~\ref{lem:select} to $I$, set
the selected indices aside and repeat on the remainder for $H+1$
rounds in all. These disjoint \emph{layers} may be empty. Take
their union $R$ and, if $I\ne\varnothing$, add to $R$ one index
maximizing $h_i$ over $I$. Keep $N=M\res(B\cup C_R)$.
The extra index matters even for one nonloop with $B=\varnothing$.
All excesses vanish, so every layer is empty.

\begin{theorem}[Restoration]\label{thm:restore}
Every depth-decomposition of $N$ of height $t\le H$ extends to one of
$M$ of the same height. All old paths and label endpoints can be kept.
Given optimal private trees for the omitted components, the extension
can be constructed in polynomial time with an independence oracle.
\end{theorem}
\begin{proof}
Fix the decomposition of $N$. Write $X_w$ for the old label sets.
For every nonroot vertex $w$ put
\[
                 A_w=\{i\in R:C_i\cap X_w=\varnothing\}.
\]
For an omitted $j$, call $w$ \emph{required by our attachment rule}
if $j\notin\cl(A_w)$. We attach the private tree for $j$ at or below
every required vertex. Other valid attachments may avoid such a branch.
At a vertex that is not required, \eqref{eq:absorb} already controls
the gain in exterior rank.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.83cm,old/.style={line width=.85pt,ink},
  add/.style={line width=1.05pt,teal,densely dashed},
  dot/.style={circle,fill=ink,inner sep=1.65pt},ann/.style={font=\small}]
\begin{scope}[shift={(-3.6,0)}]
\draw[old] (0,0)--(0,-1)--(-1.45,-2)--(-1.45,-3)
 (0,-1)--(1.45,-2)--(1.45,-3);
\draw[line width=1.7pt,rust] (0,0)--(0,-1);
\foreach \p in {(0,0),(0,-1),(-1.45,-2),(-1.45,-3),(1.45,-2),(1.45,-3)}
 \node[dot] at \p {};
\node[ann,above] at (0,0){root};
\node[ann,right] at (0,-.5){$a_i$};
\node[ann,left] at (-1.45,-2){$w$};
\node[ann,right] at (1.45,-2){$w'$};
\node[ann,below] at (-1.45,-3){$x\in C_i$};
\node[ann,below] at (1.45,-3){$y\in C_i$};
\node[ann] at (0,-4.2){(a) A component meeting both branches};
\end{scope}
\begin{scope}[shift={(3.55,0)}]
\draw[old] (0,0)--(0,-1)--(-1.5,-2)--(-1.5,-3)
 (0,-1)--(1.5,-2)--(1.5,-3);
\draw[add] (0,-1)--(0,-2)--(-.58,-3) (0,-2)--(.58,-3);
\foreach \p in {(0,0),(0,-1),(-1.5,-2),(-1.5,-3),(1.5,-2),(1.5,-3)}
 \node[dot] at \p {};
\foreach \p in {(0,-2),(-.58,-3),(.58,-3)} \node[dot,fill=teal] at \p {};
\node[ann,above] at (0,0){root};
\node[ann,right] at (0,-.94){$v$};
\node[ann,below,teal] at (0,-3){$C_j$};
\node[ann] at (0,-4.2){(b) An attachment with $h_j=2$};
\end{scope}
\end{tikzpicture}
\caption{In (a) the first mark for $i$ uses the only common edge,
so no second component can meet both branches. In (b) we attach
the dashed tree at the deepest required vertex $v$. One level lower
would be too deep. Each old branch below $v$ keeps its size and
gains $p_j$ in exterior rank.}
\label{fig:attach}
\end{figure}

\step{The required vertices fit on a short path}
Put $h=h_j$. The retained maximum gives $h\le t$ by
Lemma~\ref{lem:colors}. Since $j$ was omitted, it was available
at the start of each round. Thus for \emph{any} two closed sets missing
$j$, at least $H+1$ distinct retained indices of private depth at least
$h$ lie outside their union, one from each layer by~\eqref{eq:pair}.

Suppose $\dep_T(w)>t-h$. By Corollary~\ref{cor:exceptions}(i) at
most $t$ retained indices of depth at least $h$ lie outside $A_w$.
Applying the preceding observation to two copies of $\cl(A_w)$ shows
that $j\in\cl(A_w)$. Thus $w$ cannot be required.

For incomparable $w,w'$, at most $t$ retained indices lie outside
$A_w\cup A_{w'}$, by Corollary~\ref{cor:exceptions}(ii). Taking the
two closures gives $j\in\cl(A_w)\cup\cl(A_{w'})$. Thus $w$ and $w'$
cannot both be required. The argument works even if different pairs
of vertices require different witnesses in a layer.

\step{Attach the trees}
Identify the root of an optimal tree of $M_j$ with the deepest required
vertex, or with the root of $T$ if none is required. Use fresh edges
for different $j$. All required vertices are on this root path, and
the attachment depth is at most $t-h_j$. A rank-zero component places
just its label. See Figure~\ref{fig:attach}.
These operations leave the old tree unchanged and add
$\sum_{j\notin R}p_j=r(M)-r(N)$ edges in total.

\step{Check the ranks}
For an old edge entering $w$, let $J$ index the new components
attached at or below $w$. The branch gains $\sum_{j\in J}p_j$ edges.
Each other omitted $j$ belongs to $\cl(A_w)$, since every vertex
required for $j$ lies on the root path to its attachment vertex.
As the old exterior contains $C_{A_w}$, it gains exactly $p_j$ from
$C_j$ by~\eqref{eq:absorb}, even after earlier additions.
Thus the capacity increases by $\sum_{j\in J}p_j$ too.
A fresh edge for $j$ has all of $B$ and the other components in its
exterior, so its capacity in $M$ equals its capacity in $M_j$.
Lemma~\ref{lem:local} finishes the proof. Computing $A_w$ and the
ranks in~\eqref{eq:rho} suffices to place the given trees.
We never need to find the edge assignment of Lemma~\ref{lem:colors}.
\end{proof}

\begin{example}[One round can fail]\label{ex:exceptions}
Over any field take independent $u,x_1,y_1,x_2,y_2$ and add
$z_i=u+x_i+y_i$ for $i=1,2$. Contracting $B=\{u\}$ gives two
triangles $C_i=\{x_i,y_i,z_i\}$ of depth two. Since $\rho$ is one
on every nonempty set, either component alone satisfies~\eqref{eq:pair}.
Keeping it and $u$ gives a four-circuit of depth two. With both, the
six labels outside $B$ form a circuit, ruling out depth two by
Lemma~\ref{lem:circuit}. One common edge for $u$ followed by a two-edge
path per component gives depth three. With $H=2$ the three prescribed
rounds retain both components.
\end{example}

\section{Compression and basis release}\label{sec:algorithm}
\head{Compression and basis release}

To compress a tree we track two quantities at each split, the
remaining height and the rank shared with the rest of the matroid.

\subsection{A hierarchy of contracted matroids}
In this section fix the ambient matroid $M$ on $E$. For $X\subseteq E$
write
\[
       M_X=M/(E\setm X),\qquad
       \beta(X)=r_M(X)-\nu_M(X).
\]
Thus $r(M_X)=\nu_M(X)$ and $\beta(X)$ is the connectivity of $X$
to its complement. For $Y\subseteq X$ one has $(M_X)_Y=M_Y$ and
$\nu_{M_X}(Y)=\nu_M(Y)$. Here $\beta$ is always evaluated
in $M$.

Suppose $Y,Z$ split $X$ at cost $k$ in $M_X$. Then
\begin{equation}\label{eq:boundary-cost}
   k=\nu_M(X)-\nu_M(Y)-\nu_M(Z),\qquad
   \max\{\beta(Y),\beta(Z)\}\le\beta(X)+k .
\end{equation}
The identity follows by writing the ranks of the two summands
in Lemma~\ref{lem:binary} as capacities. For the inequality use
$r_M(X)\ge r_M(Y)+\nu_M(Z)$ and its transpose.
In particular, if $C$ is a component of $M_X$, then
$\beta(C)\le\beta(X)$ and $M_X\res C=M_C$.

Given a tree of height at most $H$ for $M$, start with $X=E$
and budget $h=H$. Form the following hierarchy, keeping a tree
of height at most $h$ for $M_X$ at every step.
\begin{enumerate}
\item At a \emph{side} $X$, take all components $C$ of $M_X$
as children, at the same budget. Obtain their trees by
Lemma~\ref{lem:colors} with empty exterior in $M_X$.
There can be just one child $C=X$.
\item At a \emph{component} $C$, stop at a singleton. Otherwise
apply Lemma~\ref{lem:binary} to the given tree of $M_C$.
The resulting two sides have trees at budget $h-k$, with
$k\ge1$ by connectedness. Recurse on both.
\end{enumerate}
This takes polynomial time. Binary splits partition their parent
into smaller sets, with at most one component step between splits.
At every node on set $X$ we have
\begin{equation}\label{eq:potential}
                             \beta(X)\le H-h .
\end{equation}
Indeed $\beta(E)=0$, and by~\eqref{eq:boundary-cost} the increase
in $\beta$ is at most the budget spent, zero at a component step.

\subsection{A weighted count}
Bounding each layer by $2^{\beta(X)}-1$ would allow a factor
exponential in $H$ at every level. Instead we charge a child of
large connectivity more heavily. The cost of increasing connectivity
then comes out of the height budget.

Fix a set $A\subseteq E$ of protected labels, possibly empty. Write
$s(X)=|A\cap X|$, and call a component marked if $s(C)>0$.
We use the constants
\begin{equation}\label{eq:bounds}
        a=2H+3,\qquad R=8a,\qquad S(H)=aR^H .
\end{equation}
At each side $X$ test the inequality
\begin{equation}\label{eq:reduce}
          \sum_{C:\,s(C)=0} 4^{\beta(C)}\le a4^{\beta(X)}
\end{equation}
over its component children.

\begin{lemma}\label{lem:weighted}
At a side $X$, keep the marked components and apply the selection of
Section~\ref{sec:reduction} to the others with the prescribed height
bound $H$. The retained unmarked components satisfy~\eqref{eq:reduce}
with the original weights.
\end{lemma}
\begin{proof}
Take $B$ to be $E\setm X$ together with the marked components.
Contracting these components leaves the other summands of $M_X$
unchanged. Thus the unmarked components $C_i$ are exactly the
components of $M/B$, with private ranks $\nu_M(C_i)$.
Their singleton excesses are $\rho(\{i\})=\beta(C_i)$.
Their total excess is at most $\beta(X)$, since on the full set of
components of $M_X$ the excess is $r_M(X)-r(M_X)$ and the excess
is nondecreasing.

By the weighted bound of Lemma~\ref{lem:select}, each of the $H+1$
layers contributes at most $2\cdot4^{\beta(X)}$. The extra survivor
of maximum private depth adds at most $4^{\beta(X)}$.
\end{proof}

\begin{lemma}\label{lem:smallside}
If all tests in the subtree at a node with budget $h$ hold, then
\[
 \begin{aligned}
       |X| &\le aR^h(1+s(X))4^{\beta(X)}
                  &&\text{at a side},\\
       |C| &\le R^h(1+s(C))4^{\beta(C)}
                  &&\text{at a component}.
 \end{aligned}
\]
\end{lemma}
\begin{proof}
Proceed from the leaves. A singleton satisfies its bound. At a side
$X$ sum the bounds for the components. After taking out $R^h$,
the unmarked components contribute at most $a4^{\beta(X)}$
by~\eqref{eq:reduce}. There are at most $s(X)$ marked ones and
their mark counts sum to $s(X)$. Since $\beta(C)\le\beta(X)$, they
contribute at most $2s(X)4^{\beta(X)}$, as required since $a\ge2$.

At a nonsingleton component $C$ sum the bounds for the two sides
using~\eqref{eq:boundary-cost}. The result is at most
\[
             a R^{h-k}(2+s(C))4^{\beta(C)+k}.
\]
This is at most the claimed bound since $2a4^k\le R^k$ for $k\ge1$.
\end{proof}

\begin{proposition}[Compression]\label{prop:compress}
Given a depth-decomposition of height at most $H$ for $M$ and
$A\subseteq E$, one can find $Z\supseteq A$ with
\[
        |Z|\le (1+|A|)S(H),\qquad \delta(M\res Z)=\delta(M).
\]
Every tree of the restriction of height at most $H$ lifts to one of
$M$ of the same height. When $A=\varnothing$ one can also find an
optimal tree. The time and number of queries are at most
$2^{O(S(H)\log(S(H)+1))}(n+1)^{O(1)}$.
\end{proposition}
\begin{proof}
Form the hierarchy. If all tests hold, apply Lemma~\ref{lem:smallside}
at the root and stop. Otherwise choose a lowest side $X$ failing
\eqref{eq:reduce}. Every unmarked component $C$ there has
\[
                  |C|\le R^h 4^{\beta(C)}
                      \le R^h 4^{H-h}\le R^H
\]
by Lemma~\ref{lem:smallside} and~\eqref{eq:potential}. Compute an
optimum tree of each such $M_C$ by exhaustive search.
Apply Lemma~\ref{lem:weighted}. At least one component is omitted,
since the retained sum satisfies~\eqref{eq:reduce} with the
original weights. All protected labels remain.

When the root exceeds its size bound we need follow only one path.
Descend to any child exceeding its bound until all children fit.
The proof of Lemma~\ref{lem:smallside} forces a failing side there,
again with unmarked components of size at most $R^H$.

Record each reduction and the omitted private trees. Delete the omitted
labels one at a time as in Section~\ref{sec:trees}, keeping height at most
$H$. Rebuild the hierarchy with the restriction as ambient matroid.
For the size bound alone stop once $|E|\le(1+|A|)S(H)$. For the full
reduction continue until all tests~\eqref{eq:reduce} hold.

Lift any tree of height at most $H$ by Theorem~\ref{thm:restore} in
reverse order. The recorded ranks and components then refer to exactly
the matroid being restored. Lifting and minor monotonicity give equality
of optima. If $A=\varnothing$ solve the last restriction by exhaustive
search and lift its optimum.

There are at most $n$ strict reductions. On $s$ elements, enumerating
parent pointers and label maps for trees with the required edge count
and applying Lemma~\ref{lem:local} costs $2^{O(s\log(s+1))}$ times
polynomial oracle overhead (computing minor ranks as in
Section~\ref{sec:trees}). The polynomial work and the searches in
Lemma~\ref{lem:select} fit the stated bound.
\end{proof}

\begin{example}[From seventeen columns to seven and back]\label{ex:seven}
Here we run the weight test even below the size bound. Over any
field take independent vectors $u,x_1,\ldots,x_8$ and add
$u-x_i$ for each $i$. Put $C_i=\{x_i,u-x_i\}$ and $X=\bigcup_i C_i$.
Use one edge from the root to a vertex $v$ carrying $u$, and one
edge from $v$ to a leaf for each pair $C_i$. With edge coordinates
$u,x_1,\ldots,x_8$ each column uses only its path, and the nine
edges equal the rank. The triangle $\{u\}\cup C_1$ forces height two.

Split off $\{u\}$ at cost one. On the side $X$ the budget is now
$h=1$ and $M_X=M/u$ consists of eight parallel pairs. Each has
private depth one. Since $r_M(C_J)=|J|+1$ for $J\ne\varnothing$,
we have $\beta(X)=\beta(C_i)=1$. With no protected labels and
$H=2$, test~\eqref{eq:reduce} fails at $X$ since $8\cdot4=32>7\cdot4$.
All descendants pass. Every nonempty set of pairs has excess one,
so each of the three layers keeps just one pair. We can take the
first as the survivor of maximum private depth. Seven labels remain.

On the analogous tree for the retained labels, $A_v=\varnothing$.
At each leaf the two other pairs already have full excess. Thus for
every omitted pair the only required vertex is $v$. Attaching five
leaf edges there restores the tree. Theorem~\ref{thm:restore} also
works for other label placements, for instance with $u$ at a leaf.
\end{example}

\step{Releasing a basis}
We use iterative compression, as in graph treedepth
\cite[proof of Theorem~1.1]{NPS}. Undoing one deletion can complete a
long circuit and raise depth arbitrarily. Undoing a contraction costs at most one level
by~\eqref{eq:step}.

Choose a basis $e_1,\ldots,e_r$ and put $N_i=M/\{e_1,\ldots,e_i\}$.
Start with the one-vertex tree for $N_r$. For $i=r,\ldots,1$ do the following.
\begin{enumerate}[beginpenalty=10000]
\item Put one edge above the current tree and place $e_i$ at the old
root. This gives a tree for $N_{i-1}$, since $e_i$ is a nonloop there.
Let $H$ be its height.
\item With no protected labels, use the single-path search to reduce
$N_{i-1}$ to at most $S(H)$ labels. Record each reduction.
\item Solve the restriction exactly. Undo the reductions in reverse
order to obtain an optimal tree for $N_{i-1}$ by Proposition~\ref{prop:compress}.
\end{enumerate}
Each $N_i$ is a minor, so $H\le d+1$. For a threshold $t$ stop at the
first optimum greater than $t$, using $H\le t+1$. A threshold at
least the rank can be capped at the rank.

This proves fixed-parameter tractability. Section~\ref{sec:search}
replaces the exhaustive searches to improve the running time.

\subsection{Protecting a boundary}\label{sec:protect}
\head{Protecting a boundary}
Suppose we intend to add labels $Q$ disjoint from $E$ that interact with $M$
through $A$. For an extension $N$ of $M$ by $Q$ the condition is
\begin{equation}\label{eq:boundary}
    r_N(A\cup Q)-r_N(A)=r_N(E\cup Q)-r_N(E).
\end{equation}
We also allow the ranks on $E$ to change. In Lemma~\ref{lem:roletrim}
one restriction must work for several quotients.
Call $N$ on $E\cup Q$ \emph{compatible} with $(M,A)$ if
\begin{align}
 r_N(Y)-r_N(X)&\le r_M(Y)-r_M(X)
                       &&(X\subseteq Y\subseteq E),\label{eq:weaker}\\
 r_N(E\cup Q)-r_N(A\cup Q)&=r_M(E)-r_M(A).\label{eq:sameprivate}
\end{align}
The first condition says $N\res E$ is a quotient of $M$
\cite[Section~2.1]{BS}. In an extension the second condition is
exactly~\eqref{eq:boundary}. Contracting any subset of $A\cup Q$
and retaining the contracted labels as loops preserves compatibility,
by diminishing returns and the contraction formula.

For $X\subseteq E$ and $V\subseteq E\cup Q$ we have
\begin{equation}\label{eq:compare}
 r_N(V\cup X)-r_N(V)\le r_M((V\cap E)\cup X)-r_M(V\cap E),
\end{equation}
with equality if $A\cup Q\subseteq V$.
Indeed discard outside labels from the conditioning set by~\eqref{eq:diminish}
and use~\eqref{eq:weaker}. Above $A\cup Q$, the nonnegative losses along
a chain from $A\cup Q$ through $V$ and $V\cup X$ to $E\cup Q$ sum to
zero by~\eqref{eq:sameprivate}, forcing equality at every step. In
particular compatibility persists on intermediate restrictions keeping
$A\cup Q$.

\begin{lemma}[Protected restriction]\label{lem:protect}
The set $Z$ produced by the reduction in
Proposition~\ref{prop:compress} works simultaneously
for all compatible $N$. Any tree for $N\res(Z\cup Q)$ of height at
most $H$ lifts to one for $N$ of the same height using only the
local reduction data, ranks in $M$ and the given tree.
\end{lemma}
\begin{proof}
Consider one reduction with exterior $B\supseteq A$. Compatibility
persists on this restriction. Use $B\cup Q$ as exterior in $N$.
Equality in~\eqref{eq:compare} gives
$N/(B\cup Q)=M/B$ on $E\setm B$, so the private matroids, ranks $p_i$
and depths $h_i$ survive, and Corollary~\ref{cor:exceptions} applies
with the enlarged exterior. Define $A_w$ and required vertices using the
\emph{original} closure for $\rho$ in $M$. The layers satisfy
\eqref{eq:pair} for this closure, so both counts in
Theorem~\ref{thm:restore} apply unchanged.

To transfer~\eqref{eq:absorb}, take $j\in\cl(J)\setm J$ and
$C_J\subseteq Y\subseteq (E\cup Q)\setm C_j$. In $N$ the gain of
$C_j$ over $Y$ is at most its gain over $Y\cap E$ in $M$,
namely $p_j$, by~\eqref{eq:compare} and~\eqref{eq:absorb}. It is at
least its gain over the whole complement $(E\cup Q)\setm C_j$,
also $p_j$ by equality in~\eqref{eq:compare}. Now apply the proof of
Theorem~\ref{thm:restore} in reverse order of reduction. Contracted
labels kept as loops can be added at the root and erased afterwards.
\end{proof}

\section{Searching for a split}\label{sec:search}
\head{Searching for a split}

Splitting into components is free. Even a connected matroid can have
exponentially many splits of cost one. We guess just enough of a
split to determine what remains to be solved.

\subsection{Completing a split at its partial cost}
Prescribe nonempty disjoint sets $P,Q$ and put $S=P\cup Q$.
We seek a split $A,B$ with $P\subseteq A$, $Q\subseteq B$ and the same cost,
\begin{equation}\label{eq:tight}
                  \lambda_M(P,Q)=\lambda_M(A,B)=k.
\end{equation}

\begin{lemma}\label{lem:complete}
All completions satisfying~\eqref{eq:tight} are obtained by assigning
the components $C$ of $M/S$ independently. A component may go to the
side of $P$ precisely when
\begin{equation}\label{eq:assign}
                       r_{M/P}(C)=r_{M/S}(C),
\end{equation}
and likewise for $Q$. A component allowed on neither side rules out
a completion. For fixed $P,Q$, all such completions have the same
residual rank on $Y\subseteq E$, given by
\begin{equation}\label{eq:res}
          r_{D_{A,B}}(Y)=
          \lambda_M(P\cup Y,Q\cup Y)-k.
\end{equation}
\end{lemma}
\begin{proof}
For $A'=A\setm P$, $B'=B\setm Q$ we have
\[
   r_{M/P}(A')+r_{M/Q}(B')\ \ge\
   r_{M/S}(A')+r_{M/S}(B')\ \ge\ r_{M/S}(E\setm S).
\]
Equality throughout is equivalent to~\eqref{eq:tight}. The second
inequality is tight exactly when each component of $M/S$ stays on
one side. For the first, equality of the two ranks on $A'$ implies
equality on every subset of $A'$, since the rank lost by further
contraction is nondecreasing. Conversely, if~\eqref{eq:assign}
holds on every component placed there, subadditivity bounds
$r_{M/P}(A')$ by the sum of their ranks in $M/S$. This is exactly
$r_{M/S}(A')$. The other side is symmetric.

In $M/P$ ranks add over $A'$ and $B$, since
\[
 \lambda_{M/P}(A',B)=r_{M/P}(A')+r_{M/P}(B)-r(M/P)
                   =\lambda_M(A,B)-\lambda_M(P,B)=k-k=0
\]
by monotonicity of $\lambda_M$ and~\eqref{eq:tight}.
The restriction to $B$ therefore agrees with $M/A$, and on $A'$
the ranks agree with those of $M/S$. Regarding contracted labels
as loops when writing ranks, we obtain
\[
 r_{M/P}(Y)=r_{M/S}(Y\cap A)+r_{M/A}(Y\cap B).
\]
Add the analogous equality for $M/Q$ and subtract
$r_{M/S}(Y)=r_{M/S}(Y\cap A)+r_{M/S}(Y\cap B)$ (from the direct sum on
$E\setm S$ in $M/S$). Expanding the contraction ranks gives
\[
 r_{D_{A,B}}(Y)=r_{M/P}(Y)+r_{M/Q}(Y)-r_{M/S}(Y)
               =\lambda_M(P\cup Y,Q\cup Y)-k,
\]
proving~\eqref{eq:res}. The two child optima may change, but their
maximum $\delta(D_{A,B})$ is fixed.
\end{proof}

\begin{example}[Two ways to complete the same split]\label{ex:threepairs}
Take the seven retained columns of Example~\ref{ex:seven} and omit
$u$. Relabel the three surviving pairs as
\[
                       L_i=\{x_i,u-x_i\},\qquad i=1,2,3.
\]
Here $u,x_1,x_2,x_3$ are independent. Prescribe $P=L_1$, $Q=L_2$. They
span two planes with intersection $\langle u\rangle$, so the cost is
one. After contracting $P\cup Q$, the third pair forms a parallel
class. Contracting just $P$ or just $Q$ already makes it parallel, so
we can put the whole of $L_3$ on either side. Dividing it would raise
the cost. For either completion the residual matroid consists of
three disjoint parallel classes. Thus one common edge and three leaf
edges, one for each pair, suffice. The union of any two pairs is a
four-element circuit, so the depth is exactly two.
\end{example}

We must fix both the division and its cost. A four-circuit split into pairs has cost
one, but the residual parallel classes depend on the division.
In the uniform matroid $U_{3,5}$, of rank $\min(3,|X|)$ on $X$,
prescribe $\{1,2\}$ and $\{3,4\}$. Adding label 5 to either part raises
the cost from one to two. Label 1 becomes a residual loop precisely
when 5 joins the second part.

\subsection{Finding a small part of every useful split}
Call a split feasible at budget $h$ if
$k+\delta(D_{A,B})\le h$. The number of labels requiring explicit
assignment depends on the \emph{remaining} budget $h-k$.

\begin{lemma}\label{lem:seed}
Fix a basis $D$ and a split $A,B$ of cost $k>0$ feasible at budget
$h$. There are $k$ labels of $E\setm D$ such that the union $S$ of their fundamental
circuits has the following properties. Both $P=S\cap A$ and $Q=S\cap B$
are nonempty independent sets, \eqref{eq:tight} holds, and
\[
                       |P|,|Q|\le k\,2^{h-k}.
\]
\end{lemma}
\begin{proof}
Extend $D\cap A$ and $D\cap B$ to bases of their respective sides.
This uses exactly $r(A)+r(B)-|D|=k$ additional labels. Take the \emph{seed} $S$ as
in the statement using these labels. The two sides of $S$ are
independent, and $D\cap S$ is a basis of $S$ by the fundamental
circuits. Thus $\lambda_M(P,Q)=|S|-r(S)=k$. In particular neither
side can be empty.

The nullity (size minus rank) of $(M/B)\res P$ is $k$, since
$\lambda_M(P,B)=k$ and $P$ is independent in $M$. There are no
coloops. Every $e\in P$ is spanned in $M$ by the other labels of
one of the chosen circuits, all in $(P\setm\{e\})\cup B$.
A matroid without coloops and of nullity $k$ is covered by the $k$
fundamental circuits of any basis. Indeed a basis label in none of
them could be deleted leaving all other labels spanned by the reduced
basis. The private restriction has depth at most $h-k$, so these
circuits have size at most $2^{h-k}$ by Lemma~\ref{lem:circuit}.
This bounds $|P|$ and the same proof bounds $|Q|$.
\end{proof}

\begin{lemma}[Exchange table]\label{lem:exchanges}
Fix a basis $D_0$ of a matroid $M_0$ on $E_0$. The \emph{radius-$t$
exchange table} records all independence answers on sets of the form
\begin{equation}\label{eq:exchanges}
            (D_0\setm U)\cup P,\qquad
   U\subseteq D_0,\quad P\subseteq E_0\setm D_0,\quad |U|=|P|\le t .
\end{equation}
For any $Z\subseteq E_0$, it determines $r_{M_0}(Z)-|D_0\cap Z|$
truncated at $t$ (at saturation this is only a lower bound unless a
separate upper bound is known). For a contracted subproblem
$M=M_0/(E_0\setm X)$, set
\[
   \eta_X=|D_0\cap X|-r_M(X)
      =r_{M_0}(E_0\setm X)-|D_0\setm X|\ge0.
\]
Then $\eta_{E_0}=0$, a split $A,B$ of $M$ of cost $k$ satisfies
$\eta_A+\eta_B=\eta_X+k$, and at a component step the child excesses sum
to $\eta_X$. Whenever $\eta_X\le t-h$, the table gives the exact rank in
$M$ of every $Y\subseteq X$ with $|Y\setm D_0|\le h$.
\end{lemma}
\begin{proof}
For $0\le j\le t$, the difference $r_{M_0}(Z)-|D_0\cap Z|$ is at least
$j$ precisely when a positive answer with $|P|=j$ has $P\subseteq Z$ and
$U\cap Z=\varnothing$. One direction follows from independence of
$(D_0\cap Z)\cup P$. For the other, extend $D_0\cap Z$ to a basis of $Z$,
take $j$ of the new labels as $P$ and extend $(D_0\cap Z)\cup P$ to a
basis using only elements of $D_0$.

The formulas for $\eta_X$ agree since
$r_M(X)=|D_0|-r_{M_0}(E_0\setm X)$. The ranks of $M/B$ and $M/A$
sum to $r_M(X)-k$, giving $\eta_A+\eta_B=\eta_X+k$. For components,
ranks add. Finally, adding $Y$ to $E_0\setm X$ raises the excess by
at most $|Y\setm D_0|$. If $|Y\setm D_0|\le h$ then $h\ge0$, so both
the original excess $\eta_X$ and the new one are at most
$\eta_X+h\le t$. Even a lookup returning $t$ is therefore exact.
\end{proof}

\begin{proposition}[Local search]\label{prop:local}
On $m$ labels one can find an optimal tree up to threshold $t$, or
certify that the optimum is greater than $t$, in time
\[
                      2^{O(2^t)}(m+1)^{O(t+1)}.
\]
The number of independence queries can be limited to
$(m+1)^{O(t+1)}$.
\end{proposition}
\begin{proof}
Cap $t$ at the input rank. At budget $h$ accept rank zero, reject positive rank
at budget zero, and handle singletons directly. Solve the components
separately if disconnected. On a connected instance with at least two
labels choose a basis and compute its fundamental circuits.

If the rank is $h$, keep a path of height $h$ as a candidate.
A split of cost $h$ can succeed only with two rank-zero children,
forcing $r(E)=h$. Thus the path covers this case. If the rank is
below $h$, every optimal split has cost below $h$.
\begin{enumerate}
\item For each $1\le k<h$, choose $k$ nonbasis labels in every
possible way. Form the union $S$ of the corresponding circuits.
Skip it if $|S|>2k\,2^{h-k}$.
\item Try every division of $S$ into two nonempty independent parts
$P,Q$ of size at most $k\,2^{h-k}$ each. Since the basis labels in
$S$ span it, the partial cost is $k$. Use Lemma~\ref{lem:complete}
to obtain \emph{one} completion whenever possible.
\item Solve its two summands at budget $h-k$. Among the successful
splits take one minimizing $k$ plus the larger of the returned depths.
Return the best successful split tree from Lemma~\ref{lem:binary},
falling back to the path if available, and reject if neither exists.
\end{enumerate}
Unless the path already suffices, Lemma~\ref{lem:seed} supplies a
division in step~(ii) from any optimum within budget. The chosen
completion may move labels between children. By~\eqref{eq:res} the
labelled direct sum, hence the larger child optimum, stays fixed.
Induction proves correctness.

Guessing $k$ and the $k$ labels takes $(m+1)^{O(k)}$ choices,
followed by at most $2^{2k2^{h-k}}$ divisions.
The costs along a path sum to at most $t$, and
\[
               k2^{h-k}\le 2^h-2^{h-k}
\]
since $k\le2^k-1$. Hence the exponents for the divisions telescope.
There is at most one component step between positive costs, and at
most $m$ choices of which component to follow. Formally, encode a
node by the choices along its path, the child followed at each split
and an end marker. This gives $2^{O(2^t)}(m+1)^{O(t+1)}$ nodes even
counting failed guesses and discarded divisions. With rank access
the work per guess is polynomial in $m+1$.

\step{Reusing answers throughout the search}
Fix a basis $D_0$ of the initial local input $M_0$ on $E_0$ and build
the radius-$t$ exchange table of Lemma~\ref{lem:exchanges} in
$(m+1)^{O(t+1)}$ independence queries. Every recursive input on $X$ is
$M=M_0/(E_0\setm X)$, since for a direct summand restriction agrees with
contracting its complement, and at remaining budget $h$ we have
$\eta_X\le t-h$ by Lemma~\ref{lem:exchanges}.

Choose the current basis $D$ greedily inside $D_0\cap X$, which spans
$M$. Count as extras the labels outside $D_0$. Fundamental
circuits and components use at most one extra per test. In steps~(i)--(ii),
$S$ contains only $k$ nonbasis labels and
$D\setm S$ is a basis after contracting $S$. Computing the components
of $M/S$ therefore uses at most $k+1$ extras in a test. For a component
$C$, $D\cap C$ is a basis in $M/S$ restricted to $C$, and remains
independent in $M/P$. So \eqref{eq:assign} amounts to testing that
each label of $C$ is spanned by $P\cup(D\cap C)$ in $M$. Every such
test uses at most $k+1\le h$ extras, and likewise for $Q$.
By Lemma~\ref{lem:exchanges} every lookup is exact, and scanning the
entire table per lookup fits the time bound above.
\end{proof}

\begin{lemma}[Checking a tree]\label{lem:table}
Given the basis, the radius-$t$ table determines all valid labelled
trees of height at most $t$.
\end{lemma}
\begin{proof}
For each branch of a proposed tree with $|D_0|$ edges first check
$0\le s_v=|D_0\cap X_v|-m_v\le\dep_T(v)-1$. These inequalities
follow respectively from~\eqref{eq:local} and~\eqref{eq:cover} on
$D_0\cap X_v$. Now~\eqref{eq:local} is exactly
$r(E_0\setm X_v)-|D_0\setm X_v|\le s_v$.
The table detects a violation since $s_v+1\le t$.
\end{proof}

\subsection{The basic algorithm}
\begin{theorem}\label{thm:basic}
The two output guarantees of Theorem~\ref{thm:main} can be met
deterministically with independence access in
$2^{O(2^u)}(n+1)^{O(1)}$ time.
\end{theorem}
\begin{proof}
In Proposition~\ref{prop:compress} replace exhaustive search on each
private matroid and on the last restriction by
Proposition~\ref{prop:local} at threshold $H$.
Every call has $m\le S(H)=2^{O(H\log(H+2))}$, so the factor
$(m+1)^{O(H+1)}$ fits inside $2^{O(2^H)}$. Basis release uses
$H\le u+1$. There are polynomially many reductions and calls.
The hierarchy, selection and lifting outside the local searches
use $2^{O(H)}(n+1)^{O(1)}$ time. This proves the time bound and
also improves the construction time in Lemma~\ref{lem:protect}.

After a negative answer pass once through the labels, deleting
or contracting each if the resulting minor still exceeds $t$.
If neither works, both one-element minors meet the threshold and
retain this property under operations elsewhere, by commutation
and minor monotonicity. This leaves an excluded minor in at most
$2n$ further decisions. At $t=0$ keep just one
nonloop if there is one.
\end{proof}

\section{Realizing the tree in any representation}\label{sec:matrix}
\head{Matrix coordinates}

The tree search uses only independence tests. We need the entries
to turn the tree into row operations. Recall that the dual graph
joins rows used by a common column. Each column support is a clique,
so placing adjacent rows in ancestor order makes every support a chain
and conversely. The minimum forest height in vertices is therefore
the tree-depth of this graph.

Let $A$ represent $M$ over $\F$, with columns indexed by $E$.
First keep a row basis, so there are $r=r_M(E)$ rows.
The height correspondence is due to Chan et al.%
~\cite[Theorems~1 and~13]{CCKKP}. Their Theorem~20 and Corollary~22
give a vector realization even for a prescribed tree with leaf
labels. For an abstract extension see~\cite[Section~5]{BKL}.
Our direct construction allows internal labels and gives a sharp
bound on the number of columns needed for each edge.

\begin{proposition}\label{prop:matrix}
For any depth-decomposition $(T,f)$ there is a row basis
with one row per nonroot vertex $v$, zero outside $X_v$.
Its row at $v$ gives the coordinate at a pivot $e_v$ in a column
basis $B_v$ that may depend on $v$. The pivots can exhaust any
prescribed column basis $F$. Choosing the $e_v,B_v$ takes polynomially
many independence queries. Evaluating the rows uses $A$.
\end{proposition}
\begin{proof}
At each step of Lemma~\ref{lem:pivot} extend the exterior and
earlier pivots to a hyperplane of rank $r-1$. Since $F$ spans,
choose $e_v\in F$ outside it. The $r$ independent pivots exhaust
$F$. For $B_v$ take a basis of the hyperplane together with $e_v$.
The coordinate at $e_v$ in this basis is a linear functional on
the column span. Evaluating it on all columns gives a row in the
row space, zero outside $X_v$. On the pivots, with rows and columns
in postorder, the resulting matrix is upper triangular with diagonal
ones. Hence the rows are independent.
\end{proof}

Delete the root of $T$ to obtain the row forest. Conversely, given any
row forest, keep independent rows spanning the row space, joining each
to its nearest surviving ancestor when there is one. Add a common root.
Each column is supported on a single path and may be assigned to its
deepest supporting row, or to the root for a zero column. The union of
the prescribed paths supports the columns in any test set, giving
\eqref{eq:cover}. These arguments also apply when $r=0$, with the
empty row forest.

For the original $m$-row matrix, express the constructed rows in
terms of the original rows and append a left-kernel basis to these
coefficient vectors. The resulting multiplier $D$ is invertible
since the first $r$ images are independent. The extra zero rows
of $DA$ (empty label sets in Lean) are isolated and do not raise
a positive height. If $A=0$ and $m>0$, the dual tree-depth is one
and the matroid depth zero.

\subsection{How many columns are needed for an edge?}
An \emph{extended depth-decomposition} labels each nonroot vertex $v$
by a vector $g_v$ so that these vectors form a basis of the original
column span and every column is spanned by the vectors on its path.
One obtains such vectors by taking the basis dual to the coordinate
functionals in Proposition~\ref{prop:matrix}. They can be chosen
sparsely even for a prescribed tree.

\begin{proposition}\label{prop:labels}
Given a depth-decomposition of height $H$, one can realize it so that
each $g_v$ at depth $i$ is a linear combination of at most $2^{H-i}$
columns of any one prescribed basis, all labelled in $X_v$, with
at most $Hr$ nonzero coefficients in total. On a circuit of size $2^H$, $H\ge1$, every
realization of every optimal tree needs at least $2^{H-i}$ columns
at \emph{each} such vertex, even allowing columns outside $X_v$.
\end{proposition}
\begin{proof}
Write $a_e$ for column $e$ of $A$ and $c_{we}$ for its coordinates
from Proposition~\ref{prop:matrix}. At the pivot $e_v$ its coordinate
at $v$ is one. All its ancestors have zero coordinates there, since
their rows were chosen later. Thus
\[
        g_v=a_{e_v}-\sum_{w} c_{w e_v}g_w ,
\]
where $w$ ranges only over strict descendants on the path from $v$
to $f(e_v)$. There is at most one per subsequent depth. By downward
induction on $i$ this takes at most
$1+\sum_{j=i+1}^{H}2^{H-j}=2^{H-i}$ columns. Only pivots in $F\cap X_v$
occur. After collecting terms each pivot contributes at most once
per edge on the path to its vertex, at most $H$ times.

Now take a circuit of size $2^H$ in any optimal realization.
Move labels down to leaves, preserving the span conditions.
Equality holds throughout the count in Lemma~\ref{lem:circuit}.
Thus $b_v=1$ everywhere below the root, the first edge is unique
and branching thereafter is binary. All leaves have depth $H$
and carry two labels.

Write the columns in the basis of the edge vectors. Split $X_v$
into its two child sets, or two singletons at a leaf. Each half
$Y$ has $2^{H-i}$ labels. The $|Y|-1$ coordinate rows in its
branch are independent and supported on $Y$. For the circuit relation
$c$, each such row $\varphi$ satisfies
$\sum_{e\in Y}c_e\varphi(a_e)=\varphi\bigl(\sum_e c_ea_e\bigr)=0$, so
their one-dimensional nullspace on $Y$ is generated by $c$ restricted to
$Y$, which is nonzero in every entry. This holds even for a singleton.

Every strict descendant coordinate of $g_v$ is zero, and the rows of
either half vanish outside it. Thus in any expression for $g_v$ the
coefficients on each half belong to that nullspace. Since the row at $v$
is supported on $X_v$ and the $v$-coordinate is one, at least one half
contributes, using every column there. Summing over the $2^{i-1}$
vertices at each depth gives at least $H2^{H-1}$ nonzero coefficients.
\end{proof}

For leaf-labelled trees with every branch at capacity in their sense,
Chan et al.~\cite[Lemma~33 and the preceding remark]{CCKKP} give
$2^{2H-1}$ and note the refinement $H2^{H-1}$. Proposition~\ref{prop:labels} gives the
depth-dependent bound $2^{H-i}$ on an arbitrary prescribed tree.

\subsection{Entry bounds and bit complexity}
For rational $A$ let $P$ be the maximum of one and the absolute
values of entries of primitive circuit relations, extended by zeros.
These are integral kernel vectors of minimal nonempty support with
relatively prime entries. Each reduced entry of $DA$ has numerator
and denominator of magnitude at most $P$. Indeed basis
columns in row $v$ give zero or one. For $x\notin B_v$,
let $c$ be the primitive relation on the unique circuit in
$B_v\cup\{x\}$. Then the entry is
\[
                             -c_{e_v}/c_x .
\]
This fundamental-circuit ratio is used at a common basis
in~\cite[proof of Theorem~11]{BKKPS}. Varying the bases preserves
the bound at optimal depth. It bounds $DA$ alone. Even one
small input entry can require a large multiplier to normalize.
The pair of columns $(1,N)$ with prime $N$ shows that one cannot in
general improve $P$. For any rational nonzero scale, either its
denominator is divisible by $N$ or the scaled second column has
numerator divisible by $N$.

For a more explicit estimate, suppose each numerator and denominator
of an input entry has absolute value at most $2^\beta$, with $\beta\ge1$.
On a circuit of size $k\ge2$ take $k-1$ independent original rows
of those columns. Their signed maximal minors give a relation. After
multiplying by the product of the denominators in this submatrix, each
coordinate has magnitude at most $(k-1)!\,2^{\beta k(k-1)}$ by
determinant expansion. For integer input the exponent improves to
$\beta(k-1)$. Since $k\le2^d$ by Lemma~\ref{lem:circuit}, each
entry of $DA$ takes $O(4^d\beta)$ bits, or $O(2^d(\beta+d))$ for
integer input.

For the edge vectors $g_v$ there is also a direct bit bound. Unfold the
recursion in Proposition~\ref{prop:labels} as a tree of occurrences,
allowing repetitions. It has $s\le2^{d-i}$ nodes in a height-$d$ tree.
Each coordinate of $g_v$ is the sum of $s$ signed terms, one per node,
consisting of an input coordinate times the coefficients on its path.
Clear the $s$ coordinate denominators and the $s-1$ edge denominators
together. Each cleared term has magnitude at most
$2^{s\beta}P^{s-1}$, since for each factor we use either its numerator
or its denominator. Thus each entry of $g_v$ has
$O(2^{d-i}(\beta+\log_2(P+1)))$ bits.

\begin{proof}[Proof of Theorem~\ref{thm:matrix}]
Apply Theorem~\ref{thm:basic} for the basic time bound, or use
the faster search of Appendix~\ref{sec:fast} for the stated bound,
and realize the final tree by Proposition~\ref{prop:matrix}. Each
independence test uses elimination on a submatrix of the input.
Each such test and the final basis solves take polynomially many
field operations and zero tests.

Over $\Q$, multiply $A$ by a common denominator $a$ to obtain an integer
matrix $A'=aA$. This leaves all ranks and coordinate ratios unchanged,
and the integer entries have bit lengths at most linear in the total
input bit length (since $A$ is nonzero, $m+n\le 2mn$). Minors have
polynomial bit lengths by determinant expansion. Elimination with
reduced fractions has the same polynomial bound, since Schur complement
entries are ratios of minors with the pivot block in the denominator.
Fix a row basis $R_0$ and a column basis $B_0$ of $A'$. For each
nonroot $v$ solve the nonsingular system
$u_v^{\mathsf T}A'[R_0,B_v]=\mathbf e_{e_v}^{\mathsf T}$ (for instance
by Cramer's rule) and pad $u_v$ with zeros off $R_0$. For each
$i\notin R_0$ solve $c_i^{\mathsf T}A'[R_0,B_0]=A'[i,B_0]$ and subtract
the padded row $c_i^{\mathsf T}$ from $\mathbf e_i^{\mathsf T}$ to obtain
a left-kernel row. With $D'$ formed from these rows, return $D=aD'$, so
$DA=D'(aA)$. Thus $D$ also has polynomial bit complexity. No
intermediate coordinate changes are needed during compression.
\end{proof}

This optimizes the row presentation and makes no algorithmic
claim for integer programming with unrestricted coefficients.

\subsection{The numerical parameter in the earlier rational algorithm}
\head{Rational entry bounds}
For integer input Theorem~3 of Chan et al.~\cite{CCicalp} names only
depth as a parameter. The conference abstract and journal version%
~\cite[Theorem~3]{CCKKP} also name entry complexity. For rationals,
the conference paper~\cite[Theorem~32]{CCicalp} bounds input
\emph{entry complexity}. Theorem~35 of~\cite{CCKKP} (journal p.~698
and arXiv v5, pp.~43--44) takes positive integers $d,K$ and a rational
representation with entries in the \emph{interval} $[-K,K]$.
It states that one can test the depth bound $d$ and on success
find an optimal extended depth-decomposition in fixed-parameter
time in $d,K$. Read literally, this covers arbitrary rational input
with depth alone as parameter. Common rescaling puts all entries in
$[-1,1]$ without changing any column spans. The proof invokes
Lemma~34, whose finite-field reduction assumes \emph{integer} entries
in the interval. Clearing denominators need not preserve $K$. This
leaves a gap in the algorithmic proof under the literal interval
hypothesis. Their integer application in Theorem~3 has the needed
hypothesis.

The additional uniform bound in Theorem~35 on the entry complexity of
the edge vectors $g_v$ in terms of $d,K$ is false under the interval
hypothesis alone. For a positive integer $N$ take independent vectors
$w=(1,1/N,0)^{\mathsf T}$, $u=(0,1,0)^{\mathsf T}$ and
$v=(0,0,1)^{\mathsf T}$, and use the five columns
\[
                         w,\ u,\ w-u,\ v,\ w+v .
\]
All entries lie in $[-1,1]$. The two triangles sharing $w$ give a
connected matroid of depth two, as seen using $w$ above the two
leaves $u,v$. Projecting along the unique first edge (as in
Lemma~\ref{lem:colors}) of any optimal extended tree must lower the
depth of both triangles. Its vector must therefore lie in both of their
planes, hence on $\langle w\rangle$. Indeed projection outside either
plane preserves the corresponding triangle. Every nonzero vector on
$\langle w\rangle$ has the form $\lambda w$; writing $\lambda=p/q$ in
lowest terms, either $\gcd(|p|,N)\le\sqrt N$ and the reduced denominator
of $\lambda/N$ is at least $\sqrt N$, or $|p|>\sqrt N$. Hence the entry
complexity grows without bound as $N$ grows, although the hypothesis
holds with $K=1$. Theorem~\ref{thm:matrix} gives the computation
in the full rational bit model, and the entry bounds above retain
the necessary dependence on bit size.

\section{Exponential restrictions and excluded minors}\label{sec:exp}
\head{Exponential restrictions}

Keeping $H+1$ layers at \emph{each} level gives the factor of order
$H$ in the base of~\eqref{eq:bounds}. We reduce $S(H)$ to a single
exponential by counting edges across levels. The price is that
surviving labels may move. The gain is a smaller restriction that
works even when the tree to be restored is taller than $H$.

\begin{theorem}[Relocation]\label{thm:move}
Let $\delta(M)\le H$, $A\subseteq E$ and $W(H)=2^{12(H+1)}$.
There is a set $A\subseteq Z\subseteq E$ with $|Z|\le(1+|A|)W(H)$
such that for every $N$ on $E\cup Q$ compatible with $(M,A)$,
\[
                      \delta(N\res(Z\cup Q))=\delta(N).
\]
Any tree for $N\res(Z\cup Q)$ lifts without a height increase,
even if its height exceeds $H$. The choice of $Z$ needs only $M,A,H$.
The lift uses only $M$, the recorded reductions and the given
labelled tree.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:size} assuming Theorem~\ref{thm:move}]
Use $A=\varnothing$, $H=d$ and take the better bound
$B(d)=\min\{S(d),W(d)\}$ from Proposition~\ref{prop:compress}
and Theorem~\ref{thm:move}. If deleting any element lowers $d$,
the whole ground set has size at most $B(d)$.

A minor-minimal failure at threshold $t$ has a nonloop. Contract it
and use~\eqref{eq:step} to see that the original depth is $t+1$.
Hence the size is at most $B(t+1)$. This gives an effective finite
list at each threshold by enumerating rank tables through this size
and checking the axioms, the depth and the one-element minors.

Suppose $\delta(M)>t\ge1$ and all circuits have size at most $2^t$.
Take a minor-minimal failure $N=(M/C)\res A$ with $A,C$ disjoint.
A basis $D$ of $C$ and a basis $L$ of $N$ together form a basis of
$C\cup A$. For each $x\in A\setm L$ mark the members of $D$ in its
fundamental circuit relative to this basis. For the set $U$ of marks,
\[
             |U|\le (2^t-1)|A|,\qquad (M/U)\res A=N .
\]
Indeed $L$ is independent and spans $A$ modulo $U$. Further
contraction to $C$ loses no rank on $A$ and hence none on its
subsets. Thus $M\res(A\cup U)$ still fails and has size at most
$2^t B(t+1)$. If instead there is a longer circuit, it already
fails by Lemma~\ref{lem:circuit} and must be the whole matroid in a
restriction-minimal example.
\end{proof}

\begin{corollary}\label{cor:minor}
For $t\ge1$, depth at most $t$ is equivalent to having no circuit
longer than $2^t$ and no restriction on at most $2^t B(t+1)$
elements of depth greater than $t$.
\end{corollary}

\step{Reduction to one deletion}
While $|E|>(1+|A|)W(H)$ choose $x\in E\setm A$ so every tree for
$N\setm x$ lifts, for every compatible $N$. Repeat on the restriction
and lift in reverse order. Compatibility persists, and restriction
gives the opposite depth inequality.

The order of choices matters. In the hierarchy of $M$ we seek a path
to a label $x$ with many earlier layers along the way. Otherwise a
starting side and $O(H+1)$ bits would identify each unprotected label.
Only after fixing $x$ do we see a tree $T$ for $N\setm x$. We may
then move a whole group containing $x$.

We first ask what such a move costs in edges of $T$. This explains
which paths to seek in $M$. If the simplest moves fail, each failure
identifies a path in $T$. We assign distinct edges to witnesses on
all these paths at once. A witness's first edge cannot also serve
a branch away from its path. This saving gives a second bound on the
cost. When two paths diverge, a component reserved on each side
bounds the cost on the other.

\subsection{Moving a group}\label{sec:demands}
Write $U=E\cup Q$, $V^-=V\setm\{x\}$ and $r=r_M$.
Let $T$ be a tree of height $t$ for $N\res U^-$.
For $x\in G\subseteq E\setm A$ put
\[
 F=E\setm G,\quad P=M/F,\quad
 a=r_P(G),\quad a'=r_P(G^-),\quad b=\beta(G)=r(G)-a .
\]
By~\eqref{eq:compare}, $N/(F\cup Q)=P$, so $r_N(U)-r_N(U^-)=a-a'$ and
$0\le a'\le r_N(U^-)=|E(T)|$.
Restoring $x$ allows only $a-a'$ new edges. To attach all $a$ edges
of $P$ we must free $a'$ old ones. Suppose $P$ has a tree of
height $h_*\le t$, so $t_0=t-h_*\ge0$. Remove the labels of
$G^-$, erase $a'$ edges of $T$ by identifying their endpoints,
and attach the tree of $P$ at the image of a vertex $u$.
This gives $r_N(U)$ edges. Labels outside $G$ stay at the images
of their old endpoints.

Identify each nonroot vertex with its entering edge. Write $[u]$
for the root path to $u$. At $w$ let $X_w,m_w$ be the old branch
labels and edge count, $Y_w=U^-\setm X_w$ and $Y=Y_w\cap E$.
In capacities we silently intersect arguments with the relevant
ground set. The connectivity across $G,F$ after contracting $Y$
and keeping contracted labels as loops is
\begin{align}
 \kappa_w(G)
  &=r(Y\cup G)+r(Y\cup F)-r(Y)-r(E)\notag\\
  &=r(Y\cup G)-r(Y)-a+r_P(Y\cap G).\label{eq:missing}
\end{align}
On the attachment path only the surviving private contribution
needs to be erased. Off the path the new group will be outside
the branch, so allow also for this connectivity.

\begin{lemma}\label{lem:price}
The local inequalities hold if in each branch at $w$ we erase
at least $\min\{m_w,d_w^0\}$ edges, where
\begin{equation}\label{eq:firstprice}
 d_w^0=\nu_{P\res G^-}(X_w)+
    \begin{cases}0&w\in[u],\\ \kappa_w(G)&w\notin[u].\end{cases}
\end{equation}
Height stays at most $t$ if at most $t_0=t-h_*$ edges of $[u]$ survive.
\end{lemma}
\begin{proof}
A fresh edge has the private capacity since its exterior contains
$F\cup Q$. A surviving old edge still separates the same unmoved
labels. Its old count is at most $r_N(U^-)-r_N(Y_w)$.
On $[u]$ the exterior loses $Y\cap G$, dropping in rank by at
least $r_P(Y\cap G)$ by diminishing returns. Erasing
$a'-r_P(Y\cap G)$ edges below or at $w$ thus allows us to add $a$.
Off $[u]$ we add no edges, and by~\eqref{eq:compare} the exterior
gains at most $r(Y\cup G)-r(Y)$. Subtracting $a-a'$ gives $d_w^0$.
A wholly erased branch needs no test. Only paths entering
the new tree could increase the height.
\end{proof}

\begin{lemma}[Antichain test]\label{lem:antipay}
Let $t_0=t-h_*\ge0$ and $0\le a'\le |E(T)|=r_N(U^-)$, where
$a'=r_P(G^-)$ is the number of edges to free. Force erasure of every
edge of $[u]$ beyond depth $t_0$. Integer branch demands $d_w$ with
$0\le d_w\le m_w$ can be met with exactly $a'$ erasures, including the
forced ones, if and only if for every antichain $\mathcal W$ of old
edges (pairwise incomparable under ancestry)
\begin{equation}\label{eq:antipay}
 \sum_{w\in\mathcal W}d_w+
 \begin{cases}
  (\dep_T(v)-1-t_0)_+ & v\in\mathcal W\cap[u],\\
  (\dep_T(u)-t_0)_+   & \mathcal W\cap[u]=\varnothing
 \end{cases}
 \ \le a'.
\end{equation}
Here $s_+=\max(0,s)$ and the empty antichain is allowed.
\end{lemma}
\begin{proof}
The branches in $\mathcal W$ are disjoint, so we need their demands
plus all forced erasures outside them. If $\mathcal W$ meets $[u]$,
it does so at a single edge $v$. The forced edges outside are then
those strictly above $v$, of which there are $(\dep_T(v)-1-t_0)_+$ since $t_0\ge0$.
Otherwise all forced edges count, giving the second case of~\eqref{eq:antipay}.

Conversely, let $f_w$ count forced edges in the branch at $w$.
Compute the minimum number $e_w$ of \emph{further} erasures there
in postorder by
\[
       e_w=\max\Bigl\{0,\ d_w-f_w,\ \sum_{z\text{ child of }w}e_z\Bigr\}.
\]
After meeting the child minima we can always reach the residual
demand $d_w-f_w$, since the branch has $m_w-f_w$ unforced edges.
Unrolling the recurrence selects $w$, the empty set or a union of
antichains from its children. Thus the root-child minima sum to the
maximum of $\sum_{w\in\mathcal W}(d_w-f_w)$ over antichains. Negative
terms can be dropped. Adding back all forced erasures cancels the
subtractions within the chosen branches, leaving only forced erasures
outside them. This gives the maximum left side of~\eqref{eq:antipay},
hence at most $a'$. Pad to
exactly $a'$ since $a'\le |E(T)|$. The traversal takes polynomial time.
\end{proof}

\subsection{Choosing a label before seeing the tree}\label{sec:move-path}

Build the hierarchy of Section~\ref{sec:algorithm} at root budget
$H$. Split each nonsingleton component using an \emph{optimal}
private tree, resetting the budget to its private depth before the
split. At each side $Z$ group the unmarked components (those disjoint
from $A$) by boundary $\beta(C)$. In each class repeatedly apply
Lemma~\ref{lem:select} to the remaining components, ordering
each pass by nonincreasing private depth. Use closure on all
unmarked components of the side. For boundary zero take singleton
layers in this order.

A layer in the class with $\beta(C)=a$ has size at most
$2^{\beta(Z)-a+1}-1$. Indeed for $a>0$ the induction bounding
the list in Lemma~\ref{lem:select} starts with rank $a$ here,
since each nonempty sublist has excess at least $a$. Thus a
sublist of excess $a+c$ has at most $1+2(2^c-1)$ members.
For $a=0$ the singleton rule suffices.

For an unprotected label $x$, follow its path in the hierarchy.
Keep the suffix starting at the first side where its component
is unmarked. Index the sides of this suffix by $i=1,\ldots,m$,
and write $Z_i$ for the side and $D_i$ for its component containing
$x$. At the last side $D_m=\{x\}$. We use the following notation.
\[
\begin{array}{lll}
 h_i=\text{budget at }Z_i, & d_i=\delta(M_{D_i}),&
 k_i=\text{cost of splitting }D_i,\\
 b_i=\beta(Z_i),& a_i=\beta(D_i),& c_i=b_i-a_i,\\
 r_i=b_i+h_i,& \Phi_i=2r_i+h_i.&
\end{array}
\]
Recall also that on the visible tree $T$ of height $t$, the private
matroid $P$ of the moved group $G$ has tree height $h_*$ and
$t_0=t-h_*$. The factor two in
$\Phi_i$ pays for using one reserve on each side when two paths diverge
in Section~\ref{sec:follow}.
Set $k_m=0$. After a split we have
$h_{i+1}=d_i-k_i$. By~\eqref{eq:boundary-cost},
$b_{i+1}\le a_i+k_i$, so $r_{i+1}\le a_i+d_i$.
In particular the $r_i$ and $\Phi_i$ are nonincreasing and
\begin{equation}\label{eq:payments}
  m\le H+1,\qquad r_1\le H,\qquad
  \sum_i(c_i+h_i-d_i)\le r_1.
\end{equation}
The last inequality follows by telescoping, with $r_{m+1}=0$.

Let $\ell_i$ be the number of layers preceding $D_i$ in its class.
Give the level the score
\begin{equation}\label{eq:points}
 q_i=\left\lceil\frac{\ell_i}{c_i+1}\right\rceil,\qquad
 \gamma_i=\bigl(q_i-c_i-(h_i-d_i)-2\bigr)_+ .
\end{equation}
Think of $\gamma_i$ as the number of edges we can save at this
level. The division allows for a choice among $c_i+1$ intervals
on a path. The subtractions pay for keeping a reserve and for
the extra path length in the edge count.

\begin{lemma}\label{lem:encoding}
If $|E|>(1+|A|)W(H)$, some unprotected $x$ has
$\sum_i \gamma_i>5H$. For such a path there exists $s$ with $\gamma_s>0$,
$\sum_{i\ge s}\gamma_i>\Phi_s$ and
\begin{equation}\label{eq:advance}
             \sum_{i=s}^{j-1}\gamma_i\ \ge\ \Phi_s-\Phi_j+2c_j
                            \qquad (s<j\le m).
\end{equation}
\end{lemma}
\begin{proof}
If $\sum_i \gamma_i\le5H$, then $\sum_i q_i\le8H+2$
by~\eqref{eq:payments}. Given the initial side, encode the
suffix in order. At level $i$ use the following bits.
\begin{itemize}
\item Encode $c_i$ and $\lfloor q_i/4\rfloor$ in unary with
terminators, then $q_i\bmod 4$ in two bits.
\item Use $c_i$ bits for $(c_i+1)q_i-\ell_i$ and $c_i+1$ bits for
the index in the layer. Indeed $c_i+1\le 2^{c_i}$.
\item At a split use one bit for the side followed.
\end{itemize}
From $Z_i$ we know $b_i=\beta(Z_i)$, so decoding $c_i$ identifies the
class $a_i=b_i-c_i$. The value of $q_i$, the offset $(c_i+1)q_i-\ell_i$
and the index then identify the layer and its member $D_i$.
This determines the label, since the hierarchy and orders are fixed.
The length is at most $\sum_i(3c_i+q_i/4+6)\le11H+13/2$.
The initial side is the root or a child of a marked component.
At most $H|A|$ marked components split, by charging each to a
protected label below it. Counting all code lengths and using
$2H\le2^H$ gives at most
$(1+2H|A|)2^{11H+7}+|A|\le(1+|A|)W(H)$ labels including $A$.

Put $\Phi_{m+1}=c_{m+1}=0$. Start after the last minimum of the partial
sums of $\gamma_i-(\Phi_i-\Phi_{i+1}+2c_{i+1})$, including the initial zero.
The total is positive since $\Phi_1+2\sum_i c_i\le5H$.
Every nonempty partial sum from the new start is positive, giving
the asserted inequalities.
\end{proof}

Extend Example~\ref{ex:seven} to fourteen pairs $C_1,\ldots,C_{14}$
with $H=2$ and $A=\varnothing$. Split off $\{u\}$ and take
$x\in C_{14}$ with $C_{14}$ last in its class.
At the pair level $Z_2$ we have $h_2=d_2=b_2=a_2=1$, $c_2=0$ and
$\ell_2=q_2=13$, giving $\gamma_2=11>5H$, while the final singleton
level has $h_3=0$, $b_3=a_3=1$ and $\gamma_3=0$. The potentials are
$\Phi_2=5$ and $\Phi_3=2$, so $s=2$ satisfies $\sum_{i\ge2}\gamma_i=11>5$
and~\eqref{eq:advance} reads $11\ge3$.

\subsection{Obstructions on the visible tree}\label{sec:obstruct-move}
Fix $x,s$ from Lemma~\ref{lem:encoding} and a visible tree $T$
for $N\res U^-$. Use only the \emph{active} levels $i\ge s$ with
$\gamma_i>0$. At each such side $Z_i$ take the unmarked components
of $M_{Z_i}$, with all other labels of $M$ as exterior. Use
$\rho$ and closure as in Lemma~\ref{lem:weighted}. Index components
by their label sets and write $C(\mathcal C)$ for the union of a
collection $\mathcal C$. For each nonroot vertex $w$ put
\[
                 A_w=\{C:\kappa_w(C)=0\}.
\]
Here $\kappa_w(C)$ is given by~\eqref{eq:missing} with $G=C$,
also when $x\notin C$.

These sets increase down the tree, since connectivity can only
decrease under further contraction. Also $A_w$ is closed for
$\rho$. To see this, put $J=C(A_w)$. Each of its component sets
is a direct summand in $M/Y$, so their union is too. For any index
$C\notin A_w$, contracting $J$ in $M/Y$ therefore leaves the
connectivity across $C,E\setm C$ unchanged. In $M/J$ this
connectivity is at least as large, by monotonicity. Its value is
\[
        r(J\cup C)-r(J)-\nu_M(C)
                =\rho(A_w\cup\{C\})-\rho(A_w).
\]
The left side is at least $\kappa_w(C)>0$, as required.
This reasoning also shows that $\kappa_w$ vanishes on the union
of any subcollection of $A_w$.

\step{Trying $D_i$ alone}
Call $w$ required here if $D_i\notin A_w$. The required edges are
closed under ancestry. First, $d_i\le t$. Indeed $\gamma_i>0$ forces
$q_i\ge3$, hence $\ell_i\ge1$. Each earlier layer has a component
of private depth at least $d_i$, by~\eqref{eq:pair} with two copies
of $\cl(\varnothing)$ if $a_i>0$, and by the ordering if $a_i=0$.
Its private matroid is a minor of $N\res U^-$. Contract all labels
outside the unmarked components of this side, including $A\cup Q$.
By~\eqref{eq:compare} the surviving components keep their private
ranks, since deleting $x$ affects only the summand on $D_i$.

If all required edges lie on a path of length at most $t-d_i$,
take $G=D_i$ and attach at the deepest required vertex $u$, or at the
root if there are none. Here $t_0=t-d_i\ge0$ and $\dep_T(u)\le t_0$, so
there is no forced erasure. By~\eqref{eq:firstprice} the bounded demands
$d_w=\min\{m_w,d_w^0\}$ satisfy $d_w\le d_w^0=\nu_{P\res G^-}(X_w)$,
whose sum over any antichain is at most $a'$ by superadditivity.
This completes the restoration by Lemmas~\ref{lem:price}
and~\ref{lem:antipay}. In particular this settles $a_i=0$.

\step{A fork or a depth limit}
Suppose this move fails at every active level, so $a_i>0$. Follow
the required edges from the root to the first fork or depth $t-d_i$,
whichever comes first. Call this path $\mathcal P_i$. At a fork
strictly before the limit, take two distinct required children $w,w'$.
At the limit, take one required child $w$ twice, so $w'=w$. Failure
of the move guarantees such a child, at depth $t-d_i+1\le t$, hence
$d_i>0$ in this case.

Each earlier layer supplies a component $C$ of private depth at least
$d_i$ outside $A_w\cup A_{w'}$. It meets both indicated branches,
since a fully visible component missing a branch has $\kappa$ zero
there. Its private rank is positive. At a fork the branches are
disjoint, so $|C|\ge2$, and at the depth limit $d_i>0$.

\step{Making a reserve at each active level}
We need a reserve that spans $D_i$ for $\rho$ while $x$ is still
absent. The other witnesses must supply many first marks on one short
path. To leave room for a joint attachment, truncate $\mathcal P_i$
at depth $(t-h_i)_+$ if it goes that far. The distance from the new
end to $w$ is at most $h_i-d_i+1$. At each vertex $v$ of the truncated
path consider the closed set
\[
              \mathcal F_v=\bigcap_{y\text{ incomparable to }v} A_y ,
\]
taking $\mathcal F_{\mathrm{root}}$ to be all unmarked components of
$M_{Z_i}$. Then $D_i\in\mathcal F_v$. A required $y$ incomparable to
$v$ would force a fork at their last common ancestor, by closure under
ancestry, stopping $\mathcal P_i$ strictly above $v$. Along the path
the sets $\mathcal F_v$ decrease. Each strict drop lowers $\rho$ by
at least one, from at most $b_i$ to at least $a_i$, giving at most
$c_i+1$ distinct sets.

Let $\mathcal H$ consist of all components of private depth at least
$d_i$ in the earlier layers of the class of $D_i$. Call $v$ \emph{good}
if $\mathcal H\cap\mathcal F_v$ spans $D_i$ for $\rho$. The root is
good. Otherwise applying~\eqref{eq:pair} with two copies of
$\cl(\mathcal H)$ in any earlier layer would give a member of
$\mathcal H$ outside $\cl(\mathcal H)$.

If every position on the truncated path is good, choose one component
per earlier layer as above, each from $\mathcal H$ outside
$A_w\cup A_{w'}$. Otherwise let $z$ be the first bad position, and
replace $A_w,A_{w'}$ by the two closed sets
\[
                A_w,\qquad\cl(\mathcal H\cap\mathcal F_z).
\]
Both miss $D_i$, so each earlier layer still supplies a $C\in\mathcal H$
outside both. The new witness meets $X_w$ but may miss $X_{w'}$ at
the original fork. Since $C\notin\mathcal F_z$, it meets $X_y$ for
some $y$ incomparable to $z$. The child $w$ of the end of $\mathcal P_i$
lies strictly below $z$, so $X_y$ and $X_w$ are disjoint. Again
$|C|\ge2$ and $C$ has positive private rank.

Assign each chosen $C$ to the last position $v$ on the truncated path
with $C\subseteq X_v$, allowing the root with $X_{\mathrm{root}}=U^-$.
Then $C\in\mathcal F_v$ since $C$ misses every incomparable branch.
For a modified witness $C\notin\mathcal F_z$, so by nesting $v$
strictly precedes $z$. Thus every assigned position is good.

Group the choices by $\mathcal F_v$. A largest group has at least $q_i$
members. Let $v_i$ be the deepest assigned position in this group and
$L_i$ a member assigned to $v_i$ itself (so $L_i\subseteq X_{v_i}$, even
if earlier members are not). Every member of the group belongs to
$\mathcal F_{v_i}$. In the family $\mathcal H\cap\mathcal F_{v_i}$ start
with $L_i$ and add components raising the excess until the family is
spanned. At most $c_i+1$ components in total are needed since the first
has excess $a_i$. Call this collection $\mathcal R_i$. It spans the
group and $D_i$. The members of the chosen group outside $\mathcal R_i$
form $\mathcal I_i$. These are the components we will count.

\step{The group to move}
At level $s$ take $G$ to be the union of $D_s$ and all members of
$\mathcal R_s\cup\mathcal I_s$. Their private matroids form a direct
sum, so we can attach their optimal trees at one vertex. The maximum
height $h_*$ is at most $h_s$ by the hierarchy and at most $t$ since
$d_s\le t$ and every other private matroid here survives as a minor
of $N\res U^-$. Thus $\dep_T(v_s)\le(t-h_s)_+\le t-h_*=t_0$.
The components forming $G$ have total excess $b$ and all belong to
$\mathcal F_{v_s}$. By monotonicity of $\rho$ and the union property
of $A_y$,
\begin{equation}\label{eq:safe}
        b\le b_s,\qquad
        \kappa_y(G)=0\quad\text{if $y$ is incomparable to $v_s$}.
\end{equation}

\subsection{Counting edges from different levels together}\label{sec:charges}
\head{One assignment across levels}

For a second bound on erasures we count private marks from all
levels at once. Put $\mathcal I=\bigcup_i\mathcal I_i$ over active levels and
$K=G\setm C(\mathcal I)$, as in Figure~\ref{fig:levels}.
Choices at level $i$ are disjoint from $D_i$, which contains
all later choices. Hence the components counted are pairwise
disjoint and every reserve lies in $K^-$. In particular
$L_i\subseteq K^-\cap X_{v_i}$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
   edge/.style={line width=.65pt,ink},
   label/.style={inner sep=2pt,fill=white}]
 \draw[edge] (0,0) rectangle (14.55,.88);
 \fill[soft] (3.65,.01) rectangle (5.9,.87);
 \fill[soft] (8.06,.01) rectangle (10.22,.87);
 \foreach \x in {1.35,3.65,5.9,8.06,10.22,12.70}
    \draw[edge] (\x,0)--(\x,.88);
 \foreach \x/\y in {1.36/3.64,5.91/8.05}
    \draw[line width=1.8pt,rust] (\x,.07)--(\y,.07);
 \node at (.675,.44){$F$};
 \node[rust] at (2.5,.46){$C(\mathcal I_s)$};
 \node[teal] at (4.78,.44){$C(\mathcal R_s)$};
 \node[rust] at (6.98,.46){$C(\mathcal I_j)$};
 \node[teal] at (9.14,.44){$C(\mathcal R_j)$};
 \node at (11.46,.44){$x\in D_j$};
 \node at (13.63,.44){rest};
 \draw[edge] (1.35,1.48)--(1.35,1.72)--(14.55,1.72)--(14.55,1.45);
 \node[label] at (7.95,1.72){$G$};
 \draw[edge] (5.9,1.00)--(5.9,1.22)--(14.55,1.22)--(14.55,1.00);
 \node[label] at (10.22,1.22){$D_s$};
\end{tikzpicture}
\caption{The case of two active levels $s<j$. We move all of $G$. The two
underlined parts supply private marks in one assignment. Removing
these parts from $G$ leaves $K$, which includes both shaded reserves
and the label $x$. The components of $\mathcal I_j$
lie inside $D_s$ and need not be summands of $P$.}
\label{fig:levels}
\end{figure}

Write $p_{\mathcal I}=\sum_{C\in\mathcal I}r_{M_C}(C)$.
For $V\subseteq G$ let $g_0(V)=r(V)-r_P(V)$, the rank lost on
contracting $F$. This is nondecreasing. To compare the loss on $L_j$
alone with the loss $b$ on all of $G$, put $\sigma_j=r_s-r_j+c_j$.

\begin{lemma}[Ranks after reserving components]
The following identities and bounds hold, the last for every active $j$:\label{lem:pooledrank}
\begin{gather}
 r(G)=r(K)+p_{\mathcal I},\qquad
 a=r_P(K)+p_{\mathcal I},\qquad
 a'=r_P(K^-)+p_{\mathcal I},\label{eq:rankpooled}\\
 r(K)-r(K^-)=a-a',\label{eq:savedx}\\
 g_0(K^-)=b,\qquad g_0(L_j)\ge b-\sigma_j .\label{eq:guardrank}
\end{gather}
\end{lemma}
\begin{proof}
For $C\in\mathcal I_i$ the reserve $\mathcal R_i$ spans $C$,
with $C(\mathcal R_i)\subseteq K^-$. Thus $C$ gains its private rank over any
superset of $K^-$ disjoint from $C$ by~\eqref{eq:absorb}.
This gives~\eqref{eq:rankpooled}.
Put $R_0=C(\mathcal R_s)$. The set $\mathcal R_s$ spans every component
making up $G$ at level $s$, including $D_s$. Since these are direct
summands in $P$,
\[
       b=\rho(\mathcal R_s)=g_0(R_0)
           \le g_0(K^-)\le g_0(K)\le g_0(G)=b .
\]
This proves~\eqref{eq:savedx} and the first part
of~\eqref{eq:guardrank}.

Within $P$, the component $L_s$ has boundary zero. For $j>s$, every
$X\subseteq G$ satisfies $P_X=M_X$, so starting at the direct summand on
$D_s$ in $P$ and following the hierarchy splits incurs the same costs
$k_i$. By~\eqref{eq:boundary-cost} in $P$,
$\beta_P(L_j)\le\sum_{i=s}^{j-1} k_i$. Since $\nu_P(L_j)=\nu_M(L_j)$, we
have $g_0(L_j)=r(L_j)-r_P(L_j)=a_j-\beta_P(L_j)$, whence (also for
$j=s$, where the sum is empty)
\[
         g_0(L_j)\ge a_j-\sum_{i=s}^{j-1} k_i
                    \ge a_j-(h_s-h_j)
                    = b_s-\sigma_j\ge b-\sigma_j .\qedhere
\]
\end{proof}

\step{One assignment}
In the matroid of $T$ contract $(F\cup Q)\cup K^-$.
What remains is the direct sum of the private matroids on
$C\in\mathcal I$. Indeed their ranks add by~\eqref{eq:rankpooled}
and each agrees with its rank over the entire complement, hence
also on subsets by diminishing returns. These calculations transfer
by~\eqref{eq:compare} since the contracted set contains $A\cup Q$.
Apply Lemma~\ref{lem:colors} \emph{once for all levels}.
The private marks are disjoint and the remaining edges realize
the restriction to $(F\cup Q)\cup K^-$.

To bound the marks without computing them, extend $[v_i]$
towards the required child $w$ by at most $h_i-d_i+1$ edges,
stopping at $w$ if reached. Call this path $\mathcal P_i^+$ and let
$s_{i,y}$ count its edges in the branch at $y$. For
$C\in\mathcal I_i$ put $p_C=r_{M_C}(C)$ and
$\nu_C^\circ(X)=\min\{\nu_{M_C}(X),p_C-1\}$. Set
\begin{equation}\label{eq:pi}
 \pi_{i,y}=\min\left\{\sum_{C\in\mathcal I_i}\nu_{M_C}(X_y),\
         s_{i,y}+\sum_{C\in\mathcal I_i}\nu_C^\circ(X_y)\right\},
               \qquad \pi_y=\sum_i\pi_{i,y}.
\end{equation}

\begin{lemma}\label{lem:credit}
The number $\pi_{i,y}$ bounds the marks for $\mathcal I_i$ in the
branch of $y$. For any antichain $\mathcal W$,
\begin{equation}\label{eq:marksum}
 \sum_{y\in\mathcal W}\pi_{i,y}\le
       \sum_{C\in\mathcal I_i} r_{M_C}(C)
       -\begin{cases}
           \gamma_i&\mathcal W\cap[v_i]=\varnothing,\\
           0&\text{otherwise}.
        \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
For $C\in\mathcal I_i$ let $q_C$ be the lower endpoint of its first
mark $a_C$. Every label path of $C$ uses $a_C$, so $C\subseteq X_{q_C}$.
In all three cases $a_C$ lies on $[w]$. At a fork the original witness
meets both $X_w$ and $X_{w'}$, forcing $a_C$ onto the common prefix.
At the depth limit it meets $X_w$ and~\eqref{eq:top} places $q_C$ at
depth at most $t-d_i+1=\dep_T(w)$. A modified witness meets $X_w$ and
$X_y$ for some $y$ incomparable to the first bad position $z$. Since
$w$ lies strictly below $z$, this common prefix ends strictly above $z$.

In fact $a_C$ lies on $\mathcal P_i^+$. If $q_C$ is on the truncated
path, the position assigned to $C$ is at or below $q_C$ since
$C\subseteq X_{q_C}$. Thus $q_C\in[v_i]$ by the choice of the deepest
position $v_i$. Otherwise $q_C$ is below the end of the truncated path,
so all of $C$ lies below that end. Both its assigned position and
$v_i$ must equal that end. The distance from there to $w$ is one if
we kept all of $\mathcal P_i$, and otherwise at most
$(t-d_i+1)-(t-h_i)_+\le h_i-d_i+1$, even when $t<h_i$ and only the
root was kept.

The private capacity bounds all marks for $C$ in a branch.
If we count only marks other than its first, $p_C-1$ is another
bound. Since the first marks are distinct and on $\mathcal P_i^+$, the
second expression in~\eqref{eq:pi} is also an upper bound.

The capped function $\nu_C^\circ$ is still superadditive on disjoint
sets. Indeed, if just one of two sets meets $C$ the assertion is
immediate, as $p_C>0$. If both meet $C$, their uncapped capacities
sum to at most $p_C-1$ by connectedness. Otherwise the first part
of $C$ and its complement would be rank additive, since that part
lies in the complement of the second.

We can therefore sum either bound over an antichain.
The first gives $\sum_C p_C$. For the second we get $\sum_C(p_C-1)$
plus the slots used on $\mathcal P_i^+$. If $\mathcal W$ misses $[v_i]$,
disjointness gives
\[
         \sum_{y\in\mathcal W}s_{i,y}
                   \le |\mathcal P_i^+\setm[v_i]|\le h_i-d_i+1 .
\]
The total saving is at least $|\mathcal I_i|-(h_i-d_i+1)\ge \gamma_i$
since $|\mathcal I_i|\ge q_i-c_i-1$.
\end{proof}

\step{The second demands}
The term $\pi_w$ accounts for the private marks. For the remaining
labels in $K^-$ we use $P'=P\res K^-$ on the attachment path and
$R'=M\res K^-$ off it. Thus we set
\begin{equation}\label{eq:secondprice}
 d_w^1=\pi_w+
 \begin{cases}
       \nu_{P'}(X_w)&w\in[u],\\
       \nu_{R'}(X_w)&w\notin[u].
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:secondprice}
The local inequalities hold if in each branch at $w$ we erase at least
$d_w=\min\{m_w,d_w^0,d_w^1\}$ edges.
\end{lemma}
\begin{proof}
At any surviving edge meeting $d_w^0$, Lemma~\ref{lem:price} applies.
Consider instead a surviving edge meeting the second demand $d_w^1$.
In the complementary tree at least $m_w-\pi_w$ edges remain
from its old branch. Even if the top edge was contracted, sum over
the highest surviving branches inside it. Their label sets are
disjoint subsets of $X_w\setm C(\mathcal I)$. Thus by superadditivity,
with $Y'=Y_w\setm C(\mathcal I)$,
\[
 m_w-\pi_w\le r_N(U^-)-p_{\mathcal I}-r_N(Y').
\]
On $[u]$ we add $a$ edges. Here
$r_N(Y')-r_N(Y_w\setm G)\ge r_{P'}(Y\cap K)$ by diminishing returns.
Since $a'=p_{\mathcal I}+r_{P'}(K^-)$, erasing the additional
$\nu_{P'}(X_w)$ suffices.
Off $[u]$ we need at most
\begin{align*}
 r_N(Y'\cup G)-r_N(Y')-(a-a')-p_{\mathcal I}
   &= r_N(Y'\cup K)-r_N(Y')-(a-a')\\
   &\le r(K)-r(Y\cap K)-(a-a')=\nu_{R'}(X_w)
\end{align*}
beyond $\pi_w$. For the equality, add the components $C\in\mathcal I$ to
$Y'\cup K$ one by one. Each gains at most $p_C$ over its reserve in
$K^-$ by~\eqref{eq:compare} and~\eqref{eq:absorb}, and at least $p_C$
over the full complement by diminishing returns and equality
in~\eqref{eq:compare}. For the inequality, apply~\eqref{eq:compare} at
$Y'$, decrease the conditioning set $Y'\cap E$ in $M$ to
$Y'\cap K=Y\cap K=K^-\setm X_w$ by diminishing returns, and
use~\eqref{eq:savedx}. Thus either demand suffices at each edge.
The erasures we choose need not be the private marks.
\end{proof}

\begin{example}[Why the reserve must span]
Take just two parallel nonloops $e,x$. Suppose we try the second
demand without the spanning requirement, with $G=K=\{x\}$,
$F=\{e\}$, $\mathcal I=\varnothing$ and $u$ the root.
The old tree consists of the edge to $e$. Here $P$ has rank zero
and $K^-$ is empty, so~\eqref{eq:secondprice} would require
no erasure. Attaching $x$ at the root leaves the old edge with
capacity zero, a violation. Indeed $r(K)-r(K^-)=1$ while $a-a'=0$.
The first demand correctly requires the edge to lie on the
attachment path if it is to survive.
\end{example}

\subsection{Following the reserved components}\label{sec:follow}
\head{Completing the relocation}

Start with the path to $v_s$ and extend it to later positions
as long as they are comparable. At the first divergence we stop.
Figure~\ref{fig:follow} shows how the reserves bound $g_0$ inside
a branch, and at divergence also outside it.

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=.8cm,font=\small,
 old/.style={line width=1.1pt,ink},next/.style={line width=1.25pt,rust,dashed},
 dot/.style={circle,fill=ink,inner sep=1.7pt},
 piece/.style={fill=soft,draw=teal,line width=.65pt}]
 \begin{scope}[shift={(-3.6,0)}]
 \draw[old] (0,0)--(0,-2);
 \draw[next] (0,-2)--(0,-4);
 \draw[piece] (0,-4)--(-.91,-5.15)--(.91,-5.15)--cycle;
 \foreach \y in {0,-1,-2,-3,-4} \node[dot] at (0,\y){};
 \node[left] at (0,0){root};
 \node[left] at (0,-1){$v_s$};
 \node[left] at (0,-2){$u=v_i$};
 \node[right] at (0,-3){$y$};
 \node[right] at (0,-4){$v_j$};
 \node[teal] at (0,-4.78){$L_j$};
 \node at (0,-5.75){(a) Extend to $v_j$};
 \end{scope}
 \begin{scope}[shift={(3.5,0)}]
 \draw[old] (0,0)--(0,-2)--(-1.5,-3)--(-1.5,-4);
 \draw[next] (0,-2)--(1.5,-3)--(1.5,-4);
 \foreach \x/\k in {-1.5/i,1.5/j}{
  \draw[piece] (\x,-4)--(\x-.91,-5.15)--(\x+.91,-5.15)--cycle;
  \node[teal] at (\x,-4.78){$L_{\k}$};
  \node[dot] at (\x,-3){};
  \node[dot] at (\x,-4){};
 }
 \foreach \y in {0,-1,-2} \node[dot] at (0,\y){};
 \node[left] at (0,0){root};
 \node[left] at (0,-1){$v_s$};
 \node[left] at (-1.5,-4){$u=v_i$};
 \node[right] at (1.5,-4){$v_j$};
 \node at (0,-5.75){(b) Stop at $v_i$};
 \end{scope}
\end{tikzpicture}
\caption{The solid path is $[u]$. The dashed edges lead to the next
position $v_j$. In (a), $L_j$ lies in $X_y$ for every new vertex
$y$. In (b), $L_i$ lies in $X_u$ and $L_j$ lies outside $X_u$.
All the indicated components are in $K^-$.}
\label{fig:follow}
\end{figure}
For any vertex $v$ set
\[
     \Gamma(v)=\sum_{i:\,v_i\text{ at or above }v} \gamma_i,\qquad
     \Gamma^-(v)=\sum_{i:\,v_i\text{ strictly above }v} \gamma_i ,
\]
where ``above'' means ancestor, and only active levels occur in
the sums. Here $X_v$ still refers to the visible tree.

\begin{lemma}\label{lem:fork}
Suppose $u$ is at or below $v_s$. For each $y$ on $[u]$ strictly
below $v_s$, require
\begin{equation}\label{eq:prefix}
       \Gamma^-(y)\ge b-g_0(K^-\cap X_y)+(\dep_T(y)-1-t_0)_+ .
\end{equation}
Suppose also that
\begin{equation}\label{eq:terminal}
  \Gamma(u)\ge \min\{b,2b-g_0(K^-\cap X_u)-g_0(K^-\setm X_u)\}
                         +(\dep_T(u)-t_0)_+ .
\end{equation}
Then the bounded demands $d_w=\min\{m_w,d_w^0,d_w^1\}$
satisfy~\eqref{eq:antipay}.
\end{lemma}
\begin{proof}
Take an antichain $\mathcal W$. If it meets $[v_s]$, use
$d_w\le d_w^0$ and~\eqref{eq:firstprice}.
Every member other than the edge on $[v_s]$ is incomparable to $v_s$.
Thus~\eqref{eq:safe} and private superadditivity suffice, since
$\dep_T(v_s)\le t_0$.

Otherwise use $d_w\le d_w^1$ and~\eqref{eq:secondprice}. For
$S\subseteq K^-$ we have
\[
 \nu_{R'}(S)=\nu_{P'}(S)+b-g_0(K^-\setm S)
\]
by~\eqref{eq:guardrank}. If $y\in\mathcal W\cap[u]$, the
branches other than that of $y$ have their $K^-$ labels in
$S=K^-\setm X_y$. Hence their total second terms in~\eqref{eq:secondprice}
are at most $\nu_{R'}(S)$. The term for $y$ is
$\nu_{P'}(K^-\setm S)$. By superadditivity in $P'$ the total is
at most $r_{P'}(K^-)+b-g_0(K^-\cap X_y)$. The first terms sum
to at most $p_{\mathcal I}-\Gamma^-(y)$ by~\eqref{eq:marksum}.
This proves the test by~\eqref{eq:prefix}.

If $\mathcal W$ misses $[u]$, each of its branches is either below
$u$ or incomparable to it. Apply the same capacity identity to
$S=K^-\cap X_u$ and its complement separately. These two bounds sum
to at most
\[
              r_{P'}(K^-)+2b-g_0(S)-g_0(K^-\setm S).
\]
Alternatively, bounding the second terms together by
$r_{R'}(K^-)=r_{P'}(K^-)+b$ suffices.
Now~\eqref{eq:marksum} saves $\Gamma(u)$, so~\eqref{eq:terminal} suffices.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:move}]
Start at $u=v_s$ and consider the later active levels $j$ in order.
If $v_j$ is at or above $u$, stay put. If it is strictly below,
extend the path to $v_j$. For every new vertex $y$ on this extension,
$K^-\cap X_y$ contains $L_j$ and $\Gamma^-(y)$ includes all the earlier
active scores. Moreover
\[
     (\dep_T(y)-t_0)_+
         \le ((t-h_j)_+-t_0)_+\le h_s-h_j .
\]
By~\eqref{eq:guardrank} the right hand side of~\eqref{eq:prefix}
is at most
\[
   \sigma_j+h_s-h_j\le 2\sigma_j+h_s-h_j=\Phi_s-\Phi_j+2c_j .
\]
This is covered by~\eqref{eq:advance}.

If $v_j$ is incomparable to $u$, stop. We have $u=v_i$ for an
earlier active level $i$. Now $K^-\cap X_u$ contains $L_i$, while
$K^-\setm X_u$ contains $L_j$. The right hand side
of~\eqref{eq:terminal} is at most
$\sigma_i+\sigma_j+h_s-h_i\le 2\sigma_j+h_s-h_j$,
since $r_i-c_i=a_i+h_i\ge r_{i+1}\ge r_j$.
All earlier active scores count in $\Gamma(u)$, so~\eqref{eq:advance}
supplies the required bound.

If every position is comparable to the current $u$, then at the
end $\Gamma(u)$ includes every active score. This exceeds $\Phi_s$ by
Lemma~\ref{lem:encoding}. But $b+\max(0,\dep_T(u)-t_0)\le
b_s+h_s\le\Phi_s$, so~\eqref{eq:terminal} again holds.

We have therefore found a suitable $u$. Apply Lemmas~\ref{lem:fork},
\ref{lem:antipay}, \ref{lem:price} and~\ref{lem:secondprice}. All choices
use just the local matroid, the hierarchy and the visible tree.
\end{proof}

\subsection{Oracle cost of one restoration}\label{sec:move-algorithm}
On a local ground set of $m$ labels the hierarchy takes polynomially
many calls to Proposition~\ref{prop:local} on minors at threshold $H$.
Each call can return the chosen split as well as its tree, or we can
split the tree by Lemma~\ref{lem:binary}. Finding the layers, computing
the scores and recording the path use $2^{O(H)}(m+1)^{O(1)}$
further time and queries. This can be repeated at most $m$ times.

A lift may involve arbitrarily many outside labels, yet it needs
only polynomially many local ranks in $m+1$. The distinct nonempty
$X_w\cap E$ are nested or disjoint. Adjoin $E^-$ and its singletons.
Each internal node of the inclusion tree has at least two children,
so there are at most $2m-1$ nonempty sets. Include also the
empty set. Each $Y_w\cap E$ is the complement in $E^-$ of
one of these sets.

Cache the ranks in~\eqref{eq:missing} for each such local branch
and each unmarked component at every side $Z_i$ on the chosen
path. On a truncated path the
$\mathcal F_v$ are obtained by intersections and have at most $c_i+1$
distinct values, each needing just one test of goodness. The choices
of witnesses and reserves take polynomially many further local ranks
per level. With these choices made, the ranks in both demands,
including~\eqref{eq:pi}, again depend only on the local sets
$X_w\cap E$. Paths and edge counts use the given tree without
queries. This proves the claim, with polynomial bookkeeping in the
size of the tree and the local input.

\section{Counting independence queries}\label{sec:queries}
\head{Counting independence queries}
We replace basis release by a bottom-up merge. One forest guides
all the merges, so we learn the fundamental circuits of the full input
only once per threshold. This gives the independence bound of
Theorem~\ref{thm:main} in the time of Theorem~\ref{thm:basic}.

\subsection{A forest on any specified basis}
The \emph{support} $S_e$ of $e$ outside a basis $D$ is its
fundamental circuit less $e$, or equivalently the set of $x\in D$
for which $D-x+e$ is a basis. A loop has empty support. We need
a form of the approximation of~\cite[Section~3]{KKLM}, also used
in~\cite[Theorem~10 and proof of Theorem~11]{BKKPS}, that needs
only the initial supports.

\begin{lemma}\label{lem:guide}
Given the supports, one can construct, without further queries, a rooted
forest on $D$ making every $S_e$ a chain. If all circuits have size at
most $k\ge2$, its height, counting vertices, is at most $\binom{k}{2}$.
If this height is exceeded, a circuit of size greater than $k$ can be
found with $O(n)$ further independence queries.
\end{lemma}
\begin{proof}
Make each support a clique on $D$. In each connected component remove
a nonempty support, placing it on a path. Recurse below its last vertex
on the remaining components. After the first removal on a branch, always
use the remaining part of a support meeting both the preceding removed
block and the current component. This is possible by connectedness
before the preceding removal. All remaining vertices of the chosen
support are in the same component. An initial vertex in no support
stands alone. The vertices of each clique are comparable, so every
support is a chain.

Along a descending sequence of nonempty blocks $R_0,\ldots,R_i$ let
$e_j$ be the distinct nonbasis labels used, and take
$v_j\in R_j\cap S_{e_{j+1}}$ for $0\le j<i$. We exhibit a circuit
of size at least $|R_i|+i+1$. Start with the fundamental circuit of
$e_i$. For $j=i-1,\ldots,1$ the current circuit contains $v_j$.
The original circuit of $e_j$ is still fundamental in the current
basis, since it misses all later blocks. It contains $v_j$ and
$v_{j-1}$. If the current circuit contains $v_{j-1}$, leave it
unchanged and count $v_j$. Otherwise exchange $v_j$ for $e_j$ in
the basis and count $e_j$.

In the latter case the new fundamental circuit of $e_i$ contains the
symmetric difference of the two preceding circuits. Indeed it contains
$e_j$, since otherwise the old circuit of $e_i$ would still be
fundamental despite the removal of $v_j$. Eliminating $e_i$ against
its old circuit must give the unique circuit of the old basis plus
$e_j$. Eliminating $e_j$ against its old circuit must likewise give
the old circuit of $e_i$. This proves the inclusion. Thus we have
$v_{j-1}$, and keep all of $R_i$ and everything already counted, since
the fundamental circuit of $e_j$ misses later blocks and their
nonbasis labels.
Finally count $v_0$ for $i>0$, and $e_i$. This proves the assertion,
also for $i=0$.

It follows that $|R_i|\le k-1-i$ at every position under the circuit
bound. Summing gives the claimed height. If the height is exceeded,
choose a violating prefix. Each membership test in a current circuit
is a single basis-exchange query, and one scan recovers the final
circuit.
\end{proof}

\subsection{Reducing the number of large queries}
Fix a threshold $t\ge1$. Find $D$ greedily and cap the threshold
at $|D|$, returning the trivial tree if the rank is zero.
For each $e\notin D$ recover $S_e$ by bisecting the basis, as in
the exchange searches of Nguyễn~\cite[Section~2, Case~1]{Nguyen} and
Chakrabarty et al.~\cite[Algorithm~2]{CLSSW}. In the form of
Aprile and Ronco~\cite[Lemma~1 and Algorithm~1]{AR}, a single
query tests whether $S_e$ meets $Z\subseteq D$, since
\[
             S_e\cap Z=\varnothing
             \quad\Longleftrightarrow\quad
             (D\setm Z)\cup\{e\}\text{ is dependent}.
\]
Explore positive intersections depth first, stopping at $2^t$ members
of one support. This costs $O((1+2^t)\log(n+2))$ queries per label,
including the last unfinished search path. On stopping, one scan gives
a circuit longer than $2^t$. Otherwise apply Lemma~\ref{lem:guide}
with $k=2^t$. Either source of a long circuit gives an excluded minor
as described below.

If neither test fails, give the forest of height at most
$L=\binom{2^t}{2}$ a dummy root. Place each basis label at its own
vertex and each nonbasis label at its deepest support vertex, using
the dummy root for empty support. These placements are permanent
and serve only to order the merges.

\step{What to protect}
At a vertex let $U$ be the basis labels on the path through the vertex,
empty at the dummy root. Take as pieces the full label set below each
child and each individual nonbasis label assigned at the vertex.
For the union $V$ of \emph{any} selection of these pieces, let
$W=E\setm(U\cup V)$. Then
\begin{equation}\label{eq:guidecut}
                   M/U=(M/U)\res V\ \oplus\ (M/U)\res W.
\end{equation}
Indeed $U\cup V$ and $U\cup W$ are each spanned by the basis labels
they contain, since every support is a chain ending at its assigned
vertex, so no nonbasis label in $W$ has a support vertex inside a child
subtree in $V$. Their ranks therefore sum to $r(M)+|U|$. This
proves~\eqref{eq:guidecut}.

It follows that for any $V'\subseteq V$ and $Q\subseteq W$,
\[
            r(U\cup V'\cup Q)-r(U\cup V')=r(U\cup Q)-r(U).
\]
This is~\eqref{eq:boundary} for $U\cup V'$ with $U$ protected and
$Q$ outside. It holds even after earlier reductions remove basis
elements outside $U$, so we never recompute supports.

\step{How to merge}
Process vertices in postorder. Start with $U$ and add one piece at
a time, taking from each child only the labels it passes up.
At each addition proceed as follows.
\begin{enumerate}
\item Solve the current local restriction up to threshold $t$ by
Proposition~\ref{prop:local}. If it fails, it is a restriction of the input
itself, so reject and extract a certificate as below.
\item Apply Theorem~\ref{thm:move} to the local matroid with
$H=t$, protecting $U$. Compute each private optimum in the hierarchy
by Proposition~\ref{prop:local}. Each such instance is a minor of
one already known to meet the threshold. Record the deletions and
the data for restoration.
\end{enumerate}
The live labels here are $U$ and the survivors $V'$ of the pieces
processed so far. All other live labels lie in $W$ of~\eqref{eq:guidecut}.
At a real vertex pass just the current basis label and $V'$ to the
parent, omitting the strict ancestors. The whole path $U$ survives
even at a vertex with no additions. At the dummy root solve the
final restriction.

On success undo the reductions in reverse order. Each lift thus sees
exactly the outside labels present at reduction, so~\eqref{eq:boundary}
holds by~\eqref{eq:guidecut}. By Theorem~\ref{thm:move} the final
restriction's optimum lifts to an optimum.

\step{Accounting}
There are at most $n$ additions, one per real vertex passed to a
parent and one per nonbasis label. By Theorem~\ref{thm:move}, each
processed set has size at most $(1+L)W(t)$, which also bounds $|U|$.
Thus the largest local input has size at most
\[
                   m_t=2(1+L)W(t)+1=2^{O(t)}.
\]
Each addition rebuilds the hierarchy at most $m_t$ times, making
$(m_t+1)^{O(1)}$ calls to Proposition~\ref{prop:local}. Even selection
takes polynomial time in $m_t+1$ since $b\le t$ by~\eqref{eq:potential}
and Lemma~\ref{lem:weighted}. Combining all contractions, each minor
test costs at most two greedy rank computations on the local input.
Thus an addition uses $(m_t+1)^{O(t+1)}=2^{O(t^2)}$ queries and
$2^{O(2^t)}$ time apart from global bookkeeping.

Each deletion needs one lift, costing polynomially many further
queries in $m_t+1$ by Section~\ref{sec:move-algorithm}, regardless
of the number of restored labels. Forming queries and maintaining
sets and trees add at most a fixed polynomial factor in $n+1$ to time.

One can also run this procedure using only Lemma~\ref{lem:protect}
for the reductions. This keeps all old paths fixed at each lift.
It gives local size $2^{O(t\log(t+1))}$ and query cost
$2^{O(t^2\log(t+1))}$ per addition. Indeed the sets $A_w$ in
Theorem~\ref{thm:restore} depend only on the local branch labels,
again giving linearly many distinct sets in the local size.

\step{Negative certificates and optimization}
For $t\ge1$, restrict to any circuit found with more than $2^t$
labels and contract it down to $2^t+1$ labels. This is an excluded minor
by Lemma~\ref{lem:circuit}, since
any deletion leaves a free matroid and contraction shortens the circuit.
For a failed local restriction use the single pass in the proof of
Theorem~\ref{thm:basic}, with at most $2m_t$ calls to
Proposition~\ref{prop:local} on its minors. This stays within the
bound for one addition. Record the surviving and contracted labels
in the original ground set. For $t=0$, a single
nonloop certifies rejection and otherwise the solitary root suffices.

Finally, trying thresholds from zero to the first success finds the
optimum with the stated bounds in $d$, by summing the support costs
geometrically and absorbing the $d+1$ trials in the other parameter
factor. For $d>0$ the last rejection
also supplies a minor certifying optimality.

\subsection{Access to the dual}\label{sec:dualq}
\head{Access to the dual}
A greedy spanning test can use $n$ primal queries per dual
independence test. We avoid this extra factor.

\begin{corollary}\label{cor:dual}
Using an independence oracle for $M$, we can solve the problems
of Theorem~\ref{thm:main} for $M^*$ within the same bounds, taking $d=\delta(M^*)$.
\end{corollary}
\begin{proof}
Find a basis $D$ of $M$, so $D^*=E\setm D$ is a basis of $M^*$.
Cap the threshold at $|D^*|$. For positive threshold and each $e\in D^*$
find its support in $D$ by the bisection method.
Record incidences in reverse, since
$x\in S_e$ if and only if $e\in S^*_x$ for $x\in D$, by complementary
basis exchange. Stop if any $S^*_x$ has accumulated $2^t$ elements.
In that case a linear scan of exchanges recovers a dual
circuit of size greater than $2^t$. The total
number of incidences found before stopping or
finishing is at most $2^t n$, so the query bound still holds even
if some individual primal supports are large.

The guide forest and its circuit test can now be run on the dual.
All basis-exchange tests including those on modified bases cost one
primal query by complementation. All later dual independence tests concern sets $X$
of size at most $m_t$. To decide if $E\setm X$ spans $M$, start with
$D\setm X$ and extend greedily using only
\[
                    \left(\bigcup_{x\in D\cap X}S^*_x\right)\setm X .
\]
Every other available nonbasis label is already spanned by $D\setm X$.
This costs at most $2^t|X|$ primal queries and is exactly the desired
dual independence test. For $t=0$ use the complementary basis directly.
\end{proof}

\head{Dual access and rank queries}
\step{The matrix interpretation}
The structural bounds also transfer to $\delta(M^*)$, exchanging
deletion with contraction. For a represented matroid this parameter
is deletion$^*$-depth~\cite[Definition~32 and Theorem~2]{GPP}.
See also~\cite[Observation~5.6(b) and Proposition~5.27]{BHJP} for
the recursive conventions. Deletion$^*$-depth is zero on free
matroids and takes the maximum on components. Otherwise it is one
plus the minimum after adjoining a row indexed by the columns and
increasing the rank.

Here is a short proof over any field. For a row space $W\subseteq\F^E$
write $M(W)$ for the column matroid of a row basis. When it is
connected of positive rank, $\delta(M(W))$ is one plus the minimum
of $\delta(M(W'))$ over hyperplanes $W'$ of $W$. Indeed the root
has just one branch as in Lemma~\ref{lem:colors}. Remove its first
row in Proposition~\ref{prop:matrix}. Conversely put a completing
row above a forest for $W'$. Under the nondegenerate standard bilinear
pairing on $\F^E$, $W^\perp$ represents $M(W)^*$ and $(W^\perp)^\perp=W$.
Adjoining a row to $W^\perp$ therefore cuts $W$ by an ambient functional,
and every hyperplane occurs by extension of a functional. This works
even when $W\cap W^\perp\ne0$. Components agree under duality,
and the row space splits across them since the dimensions of its
projections add to its dimension. Thus the recursions agree.

\section{Linear dependence on the ground set with rank queries}\label{sec:rankaccess}
\head{Learning the fundamental graph}

Only the search for fundamental circuits costs a factor $\log n$.
A rank query can read several incidences at once if their contributions
add. We exploit sparsity to find blocks of rows where this works.

\begin{theorem}\label{thm:ranks}
With rank access the algorithm of Section~\ref{sec:queries} uses
$2^{O((u+1)^2)}(n+1)$ deterministic queries, including for the dual
and for negative certificates, with the same time bound.
For any given basis the entire fundamental graph can be learned in
polynomial time with $O(2^{3d}n)$ rank queries.
\end{theorem}

\subsection{Queries on a basis}
Fix a basis $D$ and let $Y=E\setm D$. Recall the support $S_y\subseteq D$
of $y\in Y$. View the labels in $D$ as rows and those in $Y$ as columns.
Let $G$ be the graph on the rows making each $S_y$ a clique. Write
$e_G(X)$ for the number of its edges inside $X$.

\begin{proposition}\label{prop:learnsupports}
Suppose $e_G(X)\le L|X|$
for all $X\subseteq D$. The entire list of
supports can be found in deterministic polynomial time with
\[
             O\left((1+L)\left(n+\sum_{y\in Y}|S_y|\right)\right)
\]
rank queries. The procedure need not know $L$ or the graph.
\end{proposition}

Given $B\subseteq Y$, we will ask which rows have a neighbour in $B$.
Call this a \emph{request} on those rows. The answer at row $x$ is
a bit $v_x$. One rank query gives, for any $A\subseteq D$,
\begin{equation}\label{eq:coinrank}
             f_B(A)=r((D\setm A)\cup B)-|D\setm A|.
\end{equation}
This is submodular in $A$ by taking complements and subtracting a
modular function, with $f_B(\varnothing)=0$ and
$f_B(\{x\})=v_x$. At depth one this counts the classes
represented in $A$ and touched by $B$, since each nonloop class has
one basis label. This additive case is the partition-query mechanism
of Chakrabarty and Liao~\cite[Lemma~9, Algorithm~4 and Claim~13]{CL}.
In general $f_B(A)$ need not be the sum of its singleton values.
We will organize the rows into blocks where it is.

For disjoint $U,V\subseteq D$, test whether
\begin{equation}\label{eq:crossrank}
             f_B(U)+f_B(V)=f_B(U\cup V).
\end{equation}
Success implies equality for every pair of subsets, one on each
side, by submodularity. Failure certifies an edge of $G$ across the
cut. Indeed, contract $D\setm(U\cup V)$. If there is no such edge,
each label in $B$ is spanned by one side. The rank of $B$ in this
contraction is then the sum of its ranks after contracting one or
the other side, since $U\cup V$ is a basis. These are precisely the
three terms of~\eqref{eq:crossrank}. A successful test can still
have a crossing edge.

\step{Reading a block}
When $f_B$ is additive, reading the bits is the classical
coin-weighing problem~\cite{Lindstrom,CM}. We give the binary
case of Bshouty's Fourier construction~\cite[Section~2]{Bshouty}. On a block of
$p$ rows where $f_B$ is additive we can read all bits using
$O(p/\log_2(2+p))$ queries. Choose the least positive integer $j$
with $j2^{j-1}\ge p$. Use $2^j$ tests indexed by binary strings
of length $j$. Each row gets a different pair $(U,i)$ with
$\varnothing\ne U\subseteq [j]$ and $0\le i<|U|$. For that row
choose $2^i$ distinct even-parity strings on $U$. Include it in a
test when the test string restricts to one of these choices.

Decode in decreasing order of $|U|$, subtracting the contributions
of decoded rows. Sum the remaining answers with signs given by parity
on $U$, positive for even. A row whose index set misses any coordinate
of $U$ cancels in pairs. Only rows indexed by $U$ remain. Dividing
by $2^{j-|U|}$ gives the integer whose bits at positions $i$ are the
desired answers for $(U,i)$, with zero for an unused pair. This proves
the claim, including polynomial decoding time.

\subsection{Sharing the cost of failed cuts}
\begin{lemma}\label{lem:parallelread}
On the same $m\ge1$ rows $X$, a sequence of up to
$\lceil\log_2(2+m)\rceil$ requests can be answered in order using
$O(m+e_G(X))$ rank queries altogether. Each request can depend on all
earlier replies.
\end{lemma}
\begin{proof}
The main point is to make every failed cut certify a different edge,
even across requests. There is no need to find those edges.
Choose $p$ to be the largest power of two at most $m^{1/12}$.
Bounded $m$ can be handled by singletons. Assume $p\ge2$.

Maintain a list of forbidden pairs of rows, initially empty, throughout
the sequence. For each new request start with singleton blocks.
A block is certified if $f_B$ is additive on all its subsets. Grow
certified blocks through sizes $b=1,2,4,\ldots,p/2$ as follows.

At each size use at most $p$ passes. In one pass greedily take batches
of $p$ available blocks of size $b$. No two rows in different blocks
of a batch may form a forbidden pair. When a batch is taken, forbid
all pairs of rows in it for the future. Process the batch by the rule
below. If a greedy choice gets stuck before filling a batch, handle
\emph{all} rows of the incomplete batch and all blocks still waiting
in that pass by singleton queries, removing them from the construction.
They will be few.

\begin{enumerate}
\item Bisect the list of blocks in a full batch. Test~\eqref{eq:crossrank}
on the unions of the two halves. On success match blocks across the
halves in any bijection. Each matched union is a certified block of
size $2b$. Set these aside for the next size.
\item On failure recurse on the two halves separately. A block reached
alone is unmatched. Return unmatched blocks to the \emph{next} pass
at size $b$. Use singleton queries for any that remain unmatched
after all $p$ passes.
\end{enumerate}

\head{Keeping failures on distinct edges}
Every failed test has a witnessing edge between two blocks in
different halves. Within a batch each pair of rows can cross only one
of the tested cuts. Across batches the pair is forbidden. Thus the
total number $F$ of failures over the sequence is at most $e_G(X)$.
A batch with $f$ failures has $2f+1$ recursion nodes and
leaves at most $2f$ unmatched blocks. Batches with no failure create
$p/2$ mergers each, so there are $O(m/p)$ of those per request.
All blocks still unmatched after $p$ passes have been unmatched $p$
times at their size. They cost at most $2F$ singleton queries in
total since their sizes are at most $p$.

To count the incomplete batches, a row has participated in at most
$O(p\log^2(2+m))$ batches, each containing at most $p^2$ rows.
Consequently a block conflicts with at most
$O(p^4\log^2(2+m))$ other disjoint blocks. At a stalled greedy choice,
every waiting block conflicts with one of fewer than $p$ chosen
blocks. Including those chosen, this leaves
$O(p^6\log^2(2+m))$ rows. Over all passes and sizes their direct
cost per request is
\[
         O(p^7\log^3(2+m))=O(m/\log(2+m)).
\]
Finally read the completed blocks of size $p$ by coin weighing, also
at cost $O(m/\log(2+m))$ per request. Summing proves the lemma.
\end{proof}

\subsection{Locating the neighbours of every row}
\head{Locating all the incidences}

\begin{proof}[Proof of Proposition~\ref{prop:learnsupports}]
Put $N=|Y|>0$, the other case being trivial. Write $\delta_x$ for
the unknown number of neighbours of row $x$ in $Y$.
Use scales $a=1,2,4,\ldots$ until every row has been finished.
Let $m_a$ be the number of unfinished rows at the start of scale $a$.
At this scale use the same set of $m_a$ rows for all requests.

Reset each unfinished row's candidate set to $C_x=Y$. In
each round partition $Y$ into $8a$ bins, allowing empty bins, and
make one request per bin. Remove from each $C_x$ the bins where the
row gives answer zero. No true neighbour is ever removed. Freeze any
set of size at most $64a$, even at the start of the scale. At the
end check the frozen sets individually, using one query per candidate,
finishing those rows. In particular if $64a\ge N$ no rounds are needed.

To finish most rows of degree at most $a$, put $s_x=|C_x|$ for
each unfrozen row in a round. Choose bins $P_i$ satisfying
\[
  \sum_{x\ \mathrm{unfrozen}} \frac1{s_x}
         \sum_{i=1}^{8a}\left(|C_x\cap P_i|-\frac{s_x}{8a}\right)^2
        \le m_a.
\]
Uniform independent allocation satisfies this in expectation, since
the expected contribution of each row is $1-1/(8a)$. Place one
column at a time minimizing the conditional expectation. This is a
deterministic polynomial computation using the known candidate sets.
For instance the only varying terms after expansion count pairs
assigned the same bin, weighted by $1/s_x$. Pairs involving still
unplaced columns have unchanged probability $1/(8a)$.

Except on at most $m_a/8$ rows per round the individual contribution
is at most eight. On each such good row the union of any $a$ bins
then contains at most
\[
                  \frac{s_x}{8}+\sqrt{8a s_x}<\frac{s_x}{2}
\]
candidates, by Cauchy--Schwarz and $s_x>64a$. When $\delta_x\le a$
at most $a$ bins can return a positive answer. Thus each good round
at least halves the remaining candidates of such a row. Use
$2\lceil\log_2(2N/a)\rceil$ rounds when needed. An unfinished
low-degree row must have been exceptional in at least half of them.
Consequently
\[
 m_{2a}\le m_a/4+|\{x:\delta_x>a\}|,\qquad
 \sum_a a m_a\le 2|D|+8\sum_x\delta_x .
\]
The second inequality follows by summing the first with weights
$2a$ and using $\sum_{a<\delta_x}a\le2\delta_x$.

Group consecutive requests into sequences as in
Lemma~\ref{lem:parallelread}, resetting forbidden pairs between sequences.
Including individual
checks, the cost at scale $a$ with $m=m_a>0$ is
\[
  O\left((1+L)ma\left(1+
                  \frac{\log(2N/a)}{\log(2+m)}\right)\right).
\]
If $m\ge\sqrt{N/a}$ the ratio is bounded. Otherwise, before the
factor $1+L$, the extra cost is at most
$O(\sqrt{Na}\log(2N/a))$. This sums to $O(N)$ by the geometric
choice of scales. This proves the query bound. All passes and all
pool constructions take polynomial time, also with exact rational
weights since a common denominator can use the product of at most
$n$ positive integers at most $n$.
\end{proof}

\subsection{When the threshold is unknown or too small}
\begin{proof}[Proof of Theorem~\ref{thm:ranks}]
For $t\ge1$ put $k=2^t$ and $L=\binom{k}{2}$. Suppose all supports
have size less than $k$ and the guide in Lemma~\ref{lem:guide} has
height at most $L$. Every edge joins comparable rows and each row has
fewer than $L$ ancestors, so $e_G(X)\le L|X|$. The support search in
Proposition~\ref{prop:learnsupports} costs $O(k^3 n)$ rank queries.
For $t=d\ge1$ both conditions hold by Lemmas~\ref{lem:circuit}
and~\ref{lem:guide}. This proves the graph bound without knowing $d$,
also for $d=0$ when the basis is empty.

We can enforce this budget without a depth promise. Stop the search
as soon as either inequality below holds.
\[
        F>Lm\quad\text{in any one sequence in
        Lemma~\ref{lem:parallelread}},\qquad
        \sum_a a m_a>2|D|+8(k-1)|Y|.
\]
Include $a m_a$ in the second test before starting scale $a$. This keeps the
query count within $O(k^3 n)$, since the accounting for a partial
sequence holds up to the current test. Indeed unfinished batches
add only the current recursion path, or at most $2F+1$ tests
including its completed subtrees in that batch.

On normal completion still check the supports and guide as in
Section~\ref{sec:queries}. An overflow proves that one check must
fail, but we need the circuit itself. Bisect the larger of $D$ and $Y$,
trying the bounded search on each of the two rectangles formed by
a half and the other side. Omitting rows means contracting basis
labels and omitting columns means deleting them. Thus the supports
simply restrict and each rank query costs one original rank query.
If a child search stops, descend into that child alone. Otherwise
combine the two lists to recover the full list at the stopped node.
One of the two checks must fail there. An oversized fundamental
circuit is explicit, and a failure in the guide yields a long circuit
by Lemma~\ref{lem:guide}. The sizes decrease geometrically, since
each child has at most $3n/4+1/2$ labels at a node of size $n$.
Bounded sizes can be scanned directly. This gives a circuit longer
than $k$ in a specified minor, sufficient to produce an excluded
minor as in Section~\ref{sec:queries}.

Keep track of the omitted basis labels as contractions and the
omitted nonbasis labels as deletions. All remaining independence
tests cost one rank query each. A dual rank uses
one primal rank after finding $r(E)$. The threshold zero case and
the iteration over thresholds proceed as before.
\end{proof}

\section{Oracle lower bounds}\label{sec:lower}
\head{Oracle lower bounds}

Robinson and Welsh~\cite{RW} studied the oracle complexity of
matroid properties. Jensen and Korte~\cite{JK} gave a general theorem
ruling out polynomial independence-query bounds for many such
properties. Here we separate two sources of query cost. At a fixed
depth, a tree can carry substantial information about the labels. At growing depth,
many distinct rank answers can each decide the value.

\subsection{Construction and decision at depth one}
\begin{proposition}[Construction]\label{prop:matching}
Constructing an optimal depth-decomposition can require
$\Omega(n\log n)$ independence queries or $\Omega(n)$ rank queries
at depth one, even with a promise of representability over every
field. This holds for worst-case
expected cost with success probability at least $2/3$ on every input.
\end{proposition}
\begin{proof}
We adapt the parallel-pair construction and counting argument of
Aprile and Ronco~\cite[Theorem~3, pp.~7--8]{AR}. The key observation
here is that the tree determines the pairs.
For a hidden permutation $\pi$ of $[m]$ take the direct sum of
parallel pairs $\{b_i,x_{\pi(i)}\}$, $1\le i\le m$. An independence
query asks whether the specified labels contain no matched edge,
the complementary answer to a hidden-matching query~\cite{ABKRS}.
See also~\cite[Section~1]{CL} for the information bound for partitions.

The tree has $m$ edges. The $b_i$ form a basis, so in a height-one
tree they occupy different leaves. Replacing $b_i$ by $x_{\pi(i)}$
gives another basis. Thus the two must be at the same leaf and the
tree recovers the matching.

For completeness, let $Q$ be the worst expected count. Truncate
after $\lceil6Q\rceil+1$ queries. By Markov's inequality the success
probability on a uniform permutation is still at least $1/2$. Some
fixed random tape succeeds on at least $m!/2$ permutations, each
requiring a different leaf. With branching factor $a$ we have
$a^{\lceil6Q\rceil+1}\ge m!/2$. Take $a=2$ for independence and
$a=n+1$ for ranks. A known loop covers odd sizes.
\end{proof}

All these matchings have depth one. To make decision costly we hide
one change in a two-colouring.

\begin{proposition}[Decision]\label{prop:valueone}
Deciding $\delta(M)\le1$ takes $O(n)$ randomized independence queries
with one-sided error at most $1/4$. Even with rank queries, success
probability at least $2/3$ on every input can require $\Omega(n)$
expected queries on a depth-one input. This lower bound holds for
rank-two matroids representable over every field.
\end{proposition}
\begin{proof}
Find a basis $D$ greedily. Depth at most one is equivalent to
$|S_y|\le1$ for every $y\notin D$. A larger support gives a circuit
of size at least three. Otherwise every nonloop is a basis label or
a parallel copy of one.

Colour the labels of $D$ independently and uniformly with two
colours. Use the complementary tests of Aprile and
Ronco~\cite[Algorithm~3, lines~15--16]{AR}. For each $y\notin D$
test independence of $(D\setm C)\cup\{y\}$ for both colour
classes $C$. Reject if both tests succeed, meaning that
$S_y$ meets both classes. This never rejects a yes instance, and
detects any fixed support of size at least two with probability
at least $1/2$. Two independent trials suffice.

For the lower bound fix two labels with columns $e_1,e_2$.
Colour each of the other $m=n-2$ labels independently and uniformly
by these two columns. The depth is one. Changing any one of the $m$
columns to $e_1+e_2$ creates a triangle and gives depth two.
Say that a monochromatic query of size at least two \emph{sees}
all its variable labels. A rank query distinguishes a change
exactly when it sees the changed label on the original input.
On each original input every variable label must be seen with
probability at least $1/3$. Indeed, run the algorithm with the same
random tape on that input and its change at the label. With probability
at least $1/3$ both decisions are right, so some answer differs.

We may assume finite expected query count on each original input.
Since there are only $2^m$ such inputs, almost every tape gives
a finite tree of queries on them. Fix such a tape.
Each query has at most two possible answers, since only the empty
set has rank zero. At a leaf $s$ reached with probability $p_s>0$
over the colouring, let $\ell_s$ be the number of queries and $t_s$
the number of distinct variable labels seen. Join all pairs of
labels in each monochromatic query. Each resulting component has
constant colour, prescribed if it meets a fixed label. Every other
component of seen labels has at least two labels and only one free
bit. Thus $p_s\le 2^{-t_s/2}$.

Splitting a unit mass in halves down the binary tree gives
$\sum_s 2^{-\ell_s}\le1$. Consequently
$\mathbb E\,2^{t_s/2-\ell_s}\le1$ and by convexity
$\mathbb E\ell_s\ge\mathbb E t_s/2$. Averaging over tapes gives at
least $m/6$ expected queries, hence this many on some original input.
\end{proof}

\subsection{One change of rank and the exchange radius}
We reverse the single rank increase in circuit-hyperplane relaxation%
~\cite[proof of Proposition~3.3 and Remark~3.4]{FV}.
Start with $U_{r,2r-1}$, $r\ge2$, of rank function $\min\{r,|X|\}$.
Lower the rank of just one $r$-set $Z$ by one. Both matroids are
rational. Take independent coordinate vectors. For the modified matroid
first quotient by the line through the sum of those in $Z$, losing one
unit exactly on supersets of $Z$. Truncate both ranks at $r$.

To truncate, while the rank exceeds $r$ project along a rational
direction in the column span outside all spans of at most $r$ columns.
These proper subspaces cannot cover the column span. A product of
nonzero linear forms vanishing on the respective subspaces is a nonzero
polynomial, which cannot vanish everywhere over $\Q$ by induction on
the number of variables. Thus we preserve all independent sets of
size at most $r$.

In the uniform matroid every set of positive capacity has size at
least $r$, so by~\eqref{eq:local} two incomparable edges are impossible.
The depth is $r$. After the change, $Z$ and $E\setm Z$ both have
capacity one. A path of length $r-2$ followed by two leaf edges
for these parts gives height $r-1$. Thus the radius $t=r-1$ in
Lemma~\ref{lem:table} is necessary even for decision. Take as common
basis $E\setm Z$ with one element of $Z$. The only differing answer
is at distance $t$. Under a promise of depth at most $d\ge2$, radius
$d-1$ is therefore necessary and sufficient for the value, by testing
all smaller heights. For $d=1$ the basis size alone decides
between zero and one.

Checking a given tree under the promise can still require radius
$d$. For $d=1$, two basis labels and an extra copy of either one
give different valid leaf assignments. For $d\ge2$ use $r=d+1$
and a second $r$-set $H$ meeting $Z$ in $r-2$
labels. Compare lowering the rank of $H$ alone with lowering both.
These are matroid ranks: every proper subset of a lowered set has size
at most $r-1$, preserving monotonicity, while in the uniform submodular
inequality a lowered set paired with an incomparable set has slack at
least one, and the pair $H,Z$ has slack two. Both depths are $d$. Use the
tree for $H$ for the upper bound, and delete a common label then
contract any remaining label to obtain $U_{d,2d-1}$ for the lower
bound. The tree for $Z$ works only after both changes. The same basis
as before works if its one label in $Z$ lies outside $H$.

Using a common random tape as in Proposition~\ref{prop:valueone},
each possible single change in the uniform instance forces a query
of its $Z$ with probability at least $1/3$. This is the singleton
case of the block sensitivity argument~\cite{BYKS}. Thus even the
value can cost $\binom{2r-1}{r}/3$ expected rank queries on that
instance. This gives $\Omega(2^n/\sqrt n)$, also at even sizes by
adding a known loop. Indeed at least three quarters of all subsets
have size within $\sqrt n$ of $n/2$, by the variance $n/4$, and
$\binom{2r-1}{r}$ is a largest binomial coefficient. Next we arrange exponentially
many labels at linear depth.

\subsection{A quadratic exponent in the depth}
\head{A quadratic exponent in the depth}
Groups of points on rank-two flats give many places to hide a single
rank change. Each group has one more label than we can afford to split
off at its turn. The key is to show that the hidden change saves
exactly one level.

\begin{theorem}\label{thm:groups}
For each integer $g\ge1$ there is a rationally representable matroid
of depth $d=8g+1$ on
$n=2^{4g+1}-2^{3g+1}+12g+1$ elements on which computing the value of
the depth requires at least
\[
                      \tfrac13\,2^{(7g^2+g)/2}
\]
rank queries in expectation. The same bound holds for deciding whether
the depth is at most $8g$. It applies to algorithms correct with
probability at least $2/3$ on each matroid promised representable
over $\Q$, when the only access to the matroid is by queries.
\end{theorem}

The input forcing this bound is fixed independently of the algorithm.
For $g=1$ it has
$29$ elements and depth $9$, dropping to $8$ after the hidden change.
Since $n=2^{\Theta(d)}$, any polynomial factor in $n$ is $2^{O(d)}$.
Thus no $2^{o(d^2)}(n+1)^{O(1)}$ query bound is possible.
Korhonen and Oum~\cite[Section~7]{KO} ask about unconditional query
lower bounds for branch-width in a similar size regime. Their
question for that parameter remains separate.

\step{Paying for a split}
Recall $\dd(X)=\delta((N\res X)^*)$. In~\eqref{eq:split} we pay the
rank difference at each split along a path. Let $R(s)$ be the largest
size of a uniform rank-two restriction whose \emph{dual} fits budget $s$.
Then
\begin{equation}\label{eq:room}
           R(2j)=2\cdot 2^j,\qquad R(2j+1)=3\cdot 2^j.
\end{equation}
Here and below a part with fewer than two labels has the obvious
restricted rank. Indeed $R(0)=2$ and $R(1)=3$. For $s\ge2$ we can
separate one label at cost one or have at least two on each side at
cost two. Thus $R(s)=\max\{1+R(s-1),2R(s-2)\}$, giving the formula.
We will repeatedly use $\dd(Y)\le \dd(X)$ for $Y\subseteq X$, by minor
monotonicity.

\step{One hidden set}
Put $c=6g$, $t=8g$, $f=2c+1-g$, and
\[
        b_i=R(t-2i)=2^{4g+1-i}\qquad(1\le i\le g).
\]
Take $f$ individual labels and $g$ further disjoint groups $G_i$ of
$b_i+1$ labels each. For $X$ let $\sigma(X)$ count the individual
labels in $X$ and up to two from each group. Define $N$ by
\[
                     r(X)=\min\{c,\sigma(X)\}.
\]
Choose $c-g$ of the individual labels once and for all. Add one label
from each $G_i$ to obtain a set $Z$ of size $c$. The modified instance
$N_Z$ has the same rank function except that $r_{N_Z}(Z)=c-1$.

\step{Realizing exactly one rank change}
Represent $\sigma$ over $\Q$ by taking a separate axis for each
individual and a separate plane with basis $u_i,v_i$ for each
group, all in direct sum. In the $i$th plane use the columns
$u_i+jv_i$ for $0\le j\le b_i$. Generic rational truncation at $c$, as
above, gives $N$.

For $N_Z$, before truncation quotient by the line through the sum
of the columns marked by $Z$. A set spans this sum exactly when it
contains every marked individual and, in each group, either the
marked column or at least two columns. By the direct sum this requires
$\sigma\ge c$, with equality only for $Z$. A unit loss above $c$
disappears upon truncation. Both total ranks are $c$, since there are
$c+1$ unmarked individuals. This proves the claimed rank tables and
their rational realizability.

\step{Fitting the budgets}
For the \emph{duals}, split off the $b_i$ labels of $G_i\setm Z$ for
$i=1,\ldots,g$ in that order. Each split costs two since the remaining
rank stays $c$. The $i$th departing part fits its remaining budget
$t-2i$ exactly by~\eqref{eq:room}. The
remaining $2c+1$ labels have rank $c$, so the depth for their dual is
at most $c+1$ by rank. In the modified case split $Z$ from its
complement within this remainder. This costs $c-1$, and the two children
each have dual rank one. Hence
\[
                   \delta(N^*)\le t+1,\qquad
                   \delta(N_Z^*)\le t .
\]

\subsection{Why the unmodified instance cannot fit}
Assume a binary partition for $N$ has budget $t$. Call a part full
if it has rank $c$. From the root follow the unique full child while
there is exactly one. Denote the successive other children by
$P_1,\ldots,P_h$ and the two children at the final split by $A,B$.
A full part cannot be a singleton. The cost before the final split is
$p=\sum_j \sigma(P_j)$, since each $P_j$ is below full rank. The
intersections of a group with the parts $P_1,\ldots,P_h,A,B$ will be
called its pieces, ignoring empty intersections.

\step{The final split}
There are two cases.
\begin{enumerate}
\item If $A,B$ are both full, the final split costs $c$, so $p\le2g$.
\item If neither is full, then
\[
    f+2g=\sigma(E)\le p+\sigma(A)+\sigma(B)\le c+t .
\]
The lower bound follows by subadditivity. The upper bound holds
because the amount paid is $p+\sigma(A)+\sigma(B)-c$.
In particular all the group pieces together contribute at most
$c+t-f=3g-1$ to this sum of $\sigma$ values.
\end{enumerate}
In both cases $A$ and $B$ have remaining budgets at most $2g$
(in the second case at most $g-1$). Each terminal piece thus has
at most $R(2g)$ labels.

\step{Every group must split}
Call a piece in a $P_j$ large if it contains at least two labels.
Order the large pieces by their $P_j$, breaking ties arbitrarily.
Their number $a$ satisfies $2a\le3g-1$ in either case above
(since $2g\le3g-1$ for $g\ge1$), so $a\le2g-1$.
The $i$th large piece has at most $b_i$ labels, extending the formula
$b_i=2^{4g+1-i}$ past $g$ as necessary. Indeed by the time it
separates we have paid at least $2i$. This includes the split at
which it leaves, whose cost pays two for \emph{each} large piece
in that part, including all ties. Apply~\eqref{eq:room} to the
dual of the restriction to the piece.

Outside the large pieces there are fewer than $3g$ singleton group
pieces in the departing parts and at most $2g$ terminal pieces.
The number of group labels outside the large pieces is at most
\[
 3g+2gR(2g)=3g+g\,2^{g+2}<2^{2g+2}\le\min\{b_a,b_g\},
\]
using $g\le2^{g-1}$ and $a\le2g-1$, with $b_0=2^{4g+1}$.
In particular every group has a large piece, so $a\ge g$.
If a group $G_i$ were a single piece, it would occupy a position
$j<i$ because $|G_i|=b_i+1$. This would leave at least
$b_j-(b_i+1)\ge b_g-1$ places unused. But by the geometric sum,
the total number of group labels would then be strictly less than
\[
             \sum_{\ell=1}^a b_\ell -(b_g-1)+b_a
                 = b_0-b_g+1.
\]
There are in fact $b_0-b_g+g$ such labels. This proves that every
group splits.

\step{Contradiction in both cases}
When neither terminal is full, each group contributes at least three
to the sum of $\sigma$ values since it has at least three labels and
is split. This contradicts the bound $3g-1$. When both terminals
are full, the $g$ necessary large pieces already cost $2g$. Thus
$p=2g$, no individual label or singleton group piece was split off,
and there was exactly one large piece per group. At least one label
per group remains in $A\cup B$, giving at least $f+g=2c+1$ labels.
The remaining budget is zero, so $A,B$ must both be independent in
$N$ and together have at most $2c$ labels. This proves
$\delta(N^*)=t+1$. Contracting any $e\in Z$ gives $N_Z^*/e=N^*/e$
(since neither $\{e\}$ nor any superset of it equals $E\setm Z$), so
$\delta(N_Z^*)=t$ by~\eqref{eq:step}.

\begin{proof}[Proof of Theorem~\ref{thm:groups}]
The duals are rational by Section~\ref{sec:dual}. Since
\[
       r_{N^*}(Y)=|Y|-c+r_N(E\setm Y)
\]
and likewise for $N_Z$, the only changed query is $E\setm Z$, whose
rank drops from $n-c$ to $n-c-1$.

Couple the runs on $N^*$ and $N_Z^*$ by using the same random tape.
With probability at least $1/3$ both runs are correct, and hence
give different outputs for either task. Until the exceptional query,
identical answers force identical actions, including any stopping
decision. Thus on the fixed input $N^*$ each of the distinct sets
$E\setm Z$ is queried with probability at least $1/3$. Summing their
indicators gives the following lower bound on the expected query count,
\[
     \tfrac13\prod_{i=1}^g(b_i+1)
          \ge \tfrac13\,2^{\sum_{i=1}^g(4g+1-i)}
          = \tfrac13\,2^{(7g^2+g)/2}.
\]
This argument allows arbitrary stopping times. Summing the group
sizes and the $f$ individual labels gives the stated $n$.
\end{proof}

\appendix
\section{Faster search for one optimum}\label{sec:fast}
\head{Faster search for one optimum}

The basic search spends one bit per seed label to guess a division.
We group labels that can be sent together to either side. Most groups
interact with the rest through just one unit of rank. For these we
guess how many times each kind of use occurs in one successful
hierarchy, then assign groups to those uses by matching.

\begin{theorem}\label{thm:events}
On $m$ labels at threshold $t$, the local search of
Proposition~\ref{prop:local} can be performed in
$2^{O(\cost(t))}(m+1)^{O(t+1)}$ time using
$(m+1)^{O(t+1)}$ independence queries.
\end{theorem}

This local result uses only Sections~\ref{sec:trees}--\ref{sec:search}.
Sections~\ref{sec:exp}--\ref{sec:rankaccess} supply the small inputs
and global query bounds.

We use the dual recurrence~\eqref{eq:split}. The matroid $M$ and
basis $D$ are primal, $N=M^*$ and $R=N/T$ are dual, and
$\dd(X)=\delta((N\res X)^*)$. We return to primal matroids $P,F,H$
for protected compression in Lemma~\ref{lem:roletrim} and
Section~\ref{sec:fast-tables}. A hierarchy recursively partitions
labels, deducting each split cost from both child budgets. It routes
each piece until its first division, so we can omit the route from
the record. We first assume rank access, then supply all tests from
one exchange table.

\subsection{Turning implications into independent choices}
\head{Independent choices}
Fix a connected local input $M$, a budget $h$, a cost $1\le k<h$
and a seed $S$ as in the search in Proposition~\ref{prop:local}.
Let $D$ be the basis used there, $N=M^*$, $T=E\setm S$ and
\[
             R=N/T=(M\res S)^*,\qquad r(R)=k .
\]
Every seed label is a nonloop of $R$ since $S$ is a union of
circuits. A division of $S$ has
independent parts in $M$ exactly when each part spans $R$, by
the dual rank formula.
Guess disjoint bases $B_1,B_2$ of $R$, one on each indicated side.
We keep the bound $|S|\le 2k\,2^{h-k}$ but no longer bound the two
parts individually.

Write $\mathcal C$ for the components of $N\res T$. For
$C\in\mathcal C$ and $i=1,2$ put
\[
       U_{Ci}=\{e\in S:e\notin\cl_N(B_i\cup(T\setm C))\}.
\]
A full assignment respecting the guesses has cost $k$ exactly
when every $C$ stays intact and
\begin{equation}\label{eq:forces}
     e\in U_{Ci}\text{ assigned to side }i
                 \quad\Longrightarrow\quad C\text{ assigned to side }i .
\end{equation}
Indeed if side $i$ receives $T_i\subseteq T$, its rank in $N$
is at least $k+r_N(T_i)$. The two lower bounds sum to at least
$2k+r_N(T)=r_N(E)+k$. Equality requires the direct sum on $T$
and each side spanned by $B_i\cup T_i$. Adjoining bases of all
components to $B_i$ gives a basis of $N$. The unique
fundamental circuit for any remaining seed label meets exactly
the components required in~\eqref{eq:forces}.

\begin{lemma}\label{lem:free}
For fixed $B_1,B_2$ the possible divisions of $S$ admitting a
completion can be partitioned in polynomial time per guess into
at most $|S|^{2k}$ cases. In each case there are fixed sides
$L_1,L_2$, containing $B_1,B_2$, and disjoint groups
$J_1,\ldots,J_b$ covering the remainder. Each group meets $S$.
Assigning the groups in all possible ways gives one
representative cost-$k$ completion per seed division in the
case. Other completions of that division may exist. For
each $i$, the components of $(N/L_i)\res\bigl(\bigcup_j J_j\bigr)$ are
precisely the $J_j$.
\end{lemma}
\begin{proof}
Consider the directed graph on $S$ with arcs
\[
                 e\longrightarrow f
       \quad(e\in U_{C1},\ f\in U_{C2},\ C\in\mathcal C).
\]
In a completion, putting $e$ on the first side forces $f$
there, and putting $f$ on the second side forces $e$ there.
Order the strongly connected components topologically, breaking
ties and ordering labels within them arbitrarily. Thus an arc
pointing backwards has both ends in one component.

\step{One more pair of bases}
Guess the greedy basis of $R$ on the first side in this order,
and on the second side in reverse order. Each side spans $R$.
Mark each guessed label with its side, as well as the labels
of $B_1,B_2$. In each pass mark for the opposite side every label outside
the guessed basis that is independent over its earlier members.
These inclusions and exclusions characterize the greedy bases.
Propagate marks along arcs for the first side and against
arcs for the second, rejecting conflicts. Whenever a marked label
requires $C$ by~\eqref{eq:forces}, fix $C$ there. All exclusions
that this puts on remaining labels were included in the arcs.

\step{Why the remaining requirements agree}
Consider $C$ not yet fixed. Every unmarked
$e\in U_{C1}$ must also lie in $U_{C2}$. Indeed $e$ is spanned
in $R$ by earlier members of the first greedy basis. None of
these earlier members lies in $U_{C1}$, or $C$ would be fixed.
Nor can one lie in $U_{C2}$, since the arc from $e$ to that
earlier member would point backwards and $e$ would be marked.

To finish the argument put $N'=N/(T\setm C)$. In $N'$ these
earlier members are spanned by both $B_1$ and $B_2$, by definition
of the two sets. If $e\notin U_{C2}$ then $B_2$ also spans
$e$ in $N'$. Contracting $C$ preserves all ranks on the
closure of $B_2$ in $N'$, since it preserves the rank of $B_2$.
So the earlier members already span $e$ in $N'$. Then $B_1$
spans it there as well, contradicting $e\in U_{C1}$. The reverse
inclusion follows in the reverse order.

Join each unfixed component to the unmarked seed labels in this
common set. If the set is empty, assign the component once and for
all, which leaves the residual matroid unchanged by
Lemma~\ref{lem:complete}. The connected groups, including isolated
unmarked seed labels, now have the asserted freedom. Each division
determines its greedy bases, so cases for the fixed initial pair are
disjoint. Different initial pairs can represent the same division.

Since $N$ is connected of size at least two, $N\res T$ has no loops.
Let $T_j'=J_j\cap T$ and $t_j=r_N(T_j')$.
The rank of $L_i$ together with any groups equals
$r_N(L_i)$ plus their $t_j$ summed, by equality in the rank
bounds above. In $(N/L_i)\res\bigl(\bigcup_j J_j\bigr)$ the bases of
the $T_j'$ therefore form a basis. Their internal fundamental circuits
are unchanged. Each remaining seed label has fundamental
support meeting exactly the surviving components to which
we joined it. This follows by contracting a basis of $L_i$
consisting of $B_i$ and bases of its assigned components.
An isolated unmarked seed label becomes a single loop of $N/L_i$, hence
a connected component there. The fundamental graph thus gives the
claimed components.
\end{proof}

\subsection{The ranks of free groups}
Write $t_j=r_N(J_j\cap T)$. For indices $I$ put
$J_I=\bigcup_{j\in I}J_j$ and $s(I)=r_R(S\cap J_I)$.
Call $s_j=s(\{j\})\ge1$ the \emph{seed rank} of $J_j$. Then
\begin{equation}\label{eq:groupgain}
             r_N(J_I)=s(I)+\sum_{j\in I} t_j .
\end{equation}
For a proof put $J=J_I$ and $T_i=L_i\cap T$. Assign $J$ to side $i$
and all remaining groups to the other side. The gain of the
seed labels on side $i$ over $T_i\cup(J\cap T)$ is $k$, unchanged
by further contracting the rest of $T$. Thus this gain is unchanged
also on the subset $J\cap S$. Hence for both $i$,
\[
          r_N(J\cup T_i)=s(I)+\sum_{j\in I}t_j+r_N(T_i).
\]
Likewise $r_N(J\cup T_1\cup T_2)$ is at least the right hand
side with both $r_N(T_i)$ included, by contracting the rest of $T$.
Submodularity gives the upper bound in~\eqref{eq:groupgain}.
Contracting $T$ gives the reverse bound.

\head{The ranks of free groups}
Fix either side $L_i$. On any subset $X$ of the groups put
\[
           \bar r(X)=r_{N/L_i}(X),\qquad
           \sigma(X)=r_N(X)-\bar r(X).
\]
This difference is nondecreasing and on $J_I$ it equals
$s(I)\le k$. In particular, if $A,B$ split $J_I$ at cost $q$
in $N$, and $u$ groups split, then
\begin{equation}\label{eq:integral}
          u+\sigma(A)+\sigma(B)\le q+s(I).
\end{equation}
Indeed every group that splits contributes at least one to
the split cost for $\bar r$ by Lemma~\ref{lem:free}.

The next bounds limit both the number of choices that we make
individually and the number of classes for which we guess counts.

\begin{lemma}\label{lem:rare}
Suppose $\dd(J_I)\le f$ and put $s=s(I)$. Among the groups indexed by $I$,
\begin{enumerate}
\item the number of groups with $s_j\ge2$ plus the number of
distinct parallel classes in $R$ represented by groups with $s_j=1$
is at most $2s\,2^{f/2}$,
\item for any integer $a\ge0$, at most $2s\,2^{f-a}$ groups
with $s_j=1$ have $\dd(J_j)>a$.
\end{enumerate}
\end{lemma}
\begin{proof}
In each case restrict to the groups being counted, using one
representative per class in (i). This can only lower $s$ and
the depth. Induct on the number of labels. The bounds hold for
at most one group. Otherwise split the union feasibly at cost
$q$ by~\eqref{eq:split}. Let $x,y$ be the seed ranks of the
groups left intact in the two children and $u$ the number of
groups divided. By~\eqref{eq:integral},
\[
                    x,y\le s,\qquad u+x+y\le s+q .
\]
Count the divided groups directly. The intact groups on each
side fit budget $f-q$ by restriction.

For (i) write $A(f)=2\cdot2^{f/2}$ and $z=A(f-q)$.
At seed rank zero there are no groups, and at rank one we kept
at most one. Thus $s\ge2$. If $y<2$ the total is at most
$xz+y+u\le sz+q\le sA(f)$, since each step of $A$ gains at
least $1/2$. The case $x<2$ is symmetric. For $q\ge2$
use $x+y\le2s$ on the term with factor $z-1$ to get
\[
       (x+y)z+u\le2sz+q-s\le sA(f),
\]
since $A$ doubles in two steps and $s(q-2)/2\ge q-s$. For $q=0$ the result is
immediate. If $q=1$ and $x,y\ge2$, then $s\ge3$, so
$(s+1)z\le\sqrt2\,sz$.

For (ii) put $v=f-a$. There are no such groups for $v\le0$.
If $q<v$, use induction to obtain
$u+2(x+y)2^{v-q}\le2(s+q)2^{v-q}\le 2s\,2^v$.
Otherwise all these groups split, by restriction. In each, the two parts fit
$f-q$, so the induced cost must be at least $a+1-(f-q)=q-v+1$.
The private cost is positive and differs by at most one.
By the calculation of~\eqref{eq:integral} the number of groups
is at most
\[
                 \frac{q+s}{\max(1,q-v)}\le v+1+s\le 2s\,2^v .\qedhere
\]
\end{proof}

\subsection{How the groups interact}
\head{How the groups interact}

Fix a case of Lemma~\ref{lem:free}, with its notation $N,R,L_i$.
Choose an integer cutoff $0\le a<h$, to be specified later. Call a group \emph{small} if
$s_j=1$ and $\dd(J_j)\le a$.
Assign all other groups individually. Work first on one side $i$.
Let $C_{\mathrm{fix}}$ be $L_i$ together with the groups assigned individually
to this side. Any subset of the small groups can join $C_{\mathrm{fix}}$. The
\emph{available exterior} of a small group consists of $C_{\mathrm{fix}}$ and
all other small groups. The opposite fixed side is excluded.

Write $r=r_N$. For a small group $J$ and $X\subseteq J$, put
\[
             p_J(X)=r_{N/L_i}(X),\qquad
             \sigma_J(X)=r(X)-p_J(X).
\]
The nondecreasing difference $\sigma_J$ is zero or one, and
$\sigma_J(J)=1$. Call $X$ \emph{active} if $\sigma_J(X)=1$.
The \emph{class} $g(J)$ is the parallel class of its seed
labels in $R$. Several groups may belong to the same class.

\begin{lemma}\label{lem:roleformula}
There is a function $\rho$ such that for $Y\subseteq C_{\mathrm{fix}}$ and
any pieces $X_J\subseteq J$ of the small groups,
\begin{equation}\label{eq:roleformula}
 r\left(Y\cup\bigcup_J X_J\right)=
    \sum_J p_J(X_J)+
    \rho\bigl(Y,\{g(J):\sigma_J(X_J)=1\}\bigr).
\end{equation}
The class argument is a set, ignoring multiplicities. The
formula holds also after contracting, in any number of the
groups, sets $U_J$ with $\sigma_J(U_J)=0$. In such a group
replace $r\res J,p_J$ by their contractions by $U_J$ and
$\sigma_J(X)$ by $\sigma_J(X\cup U_J)$. The function $\rho$
does not change.
\end{lemma}
\begin{proof}
For $W$ in the available exterior of $J$ and $X\subseteq J$,
we claim that
\[
         \lambda_N(X,W)=\sigma_J(X)b_J(W),\qquad
         b_J(W)=\lambda_N(J,W)\in\{0,1\}.
\]
Indeed contracting the entire available exterior leaves $p_J$
by the direct sum in Lemma~\ref{lem:free}. Thus the interaction
is at most $\sigma_J(X)$. If this is one, the gain of $J\setm X$
over $X$ is unchanged by contracting the entire exterior, so
also by contracting $W$. This proves the claim.

Subtracting private ranks, we may therefore drop an inactive
piece and replace an active one by the full group. If two
full groups of one class are present then their connectivity
is one by~\eqref{eq:groupgain}. Either can be removed without
changing the difference. If just one is present, its contribution
is independent of which member represents the class, since
$b_J(W)=b_{J'}(W)$ when both are available outside $W$,
by expanding the two equalities
$\lambda_N(J,W\cup J')=\lambda_N(J',W\cup J)=1$. This gives $\rho$ by
taking one full representative of each indicated class and
subtracting their private ranks. Finally the rank of the
contracted union is just $\sum_J p_J(U_J)$ by the formula
with $Y=\varnothing$. Subtraction proves the last assertion.
\end{proof}

Thus an inactive piece is a summand in the restriction to
it and any subset of its available exterior. In a partition
the sum of child ranks less the parent rank is the sum of
the private differences plus a correction depending only on
the fixed labels and sets of active classes at each node.

\subsection{Where a small group first needs a description}

Use the dual recurrence~\eqref{eq:split}. Above budget $a$
we may insist that small groups stay intact, stopping also
when a node consists of just one small group. To prove this,
let a feasible node of budget $f>a$ split through such a
group $J$. Write $W$ for all other labels there.
When $b_J(W)=0$, separate $J$ for free. Otherwise the original
split costs at least one more than the induced split on $W$,
taking its cost as zero if one side becomes empty.
Indeed each part of $J$ gains at least its private rank over
its share of $W$, and these private ranks sum to at least
$p_J(J)+1$ by connectedness in $N/L_i$. The total gain over $W$ is only $p_J(J)$. Thus
$\dd(W)\le f-1$ by restriction and~\eqref{eq:split}. Separate
$J$ at cost one and use $\dd(J)\le a\le f-1$. Induction on
size proves the assertion. This step concerns the original
groups, before any contractions within them.

When the budget first falls to $f\le a$ we shorten all small
groups still present.

\begin{lemma}\label{lem:roletrim}
For each side and small group $J$ there is a set $Z_J\subseteq J$
of size $2^{O((a+1)\log(a+2))}$ with $\sigma_J(J\setm Z_J)=0$.
On any union of whole small groups on that side and any subset
of $C_{\mathrm{fix}}$, contracting their omitted sets in the dual description
preserves feasibility at every budget $f\le a$.
\end{lemma}
\begin{proof}
On $J$ put
\[
            P=(N\res J)^*,\qquad F=((N/L_i)\res J)^* .
\]
The nondecreasing difference
$r_F(X)-r_P(X)=1-\sigma_J(J\setm X)$ has maximum one.
Thus $\delta(P)\le a$ and $\delta(F)\le a+1$, by adding one
common edge to a tree for $P$. Extend a basis of $P$ by one
label $e$ to a basis of $F$. The fundamental circuit $A$ of $e$
in $P$ has size at most $2^a$ and is independent in $F$. Hence
the rank difference is one already on $A$. Apply
Lemma~\ref{lem:protect} to $F$ with $A$ protected at height $a+1$.
The retained $Z_J$ has the required size and inactive complement.

Shorten one group at a time. Let $H$ be the primal matroid at
the current node with labels $J\cup W$, so $H^*$ is the current
restriction after the earlier contractions. On $J$ its dual rank
is still $r\res J$ by Lemma~\ref{lem:roleformula}, so $H/W=P$.
The increments on $J$ in $H^*/W$ dominate those in $N/L_i$.
Indeed we have contracted only part of the available exterior,
whose full contraction leaves $p_J$. By the dual rank formula
the increments in $H\res J$ are thus bounded by those in $F$.
Since $r_P(J)-r_P(A)=r_F(J)-r_F(A)$, $H$ is compatible with
$(F,A)$. Lemma~\ref{lem:protect} gives the conclusion, as deleting
$J\setm Z_J$ in $H$ is exactly the required dual contraction.
\end{proof}

\subsection{A forest recording the first divisions}
\head{Recording the first divisions}

Consider a node of budget $f\le a$ after shortening on one side.
Write $r$ for its rank in the dual description, $\dd$ for the
corresponding depth, $p$ for a group's private rank and
$\sigma=r-p$ for its indicator. Each shortened group starts
active since the contracted set was inactive. Its private
restriction may now be disconnected.

\step{Private components}
At each node the present labels of each group are partitioned into
pieces on which $p$ adds. Start with one piece per group. Restriction
and refinement into private components preserve additivity.
On any union of subsets of the pieces, the indicator is the maximum
of the individual indicators. If all vanish use subadditivity of
$r$ and additivity of $p$. Otherwise use monotonicity of the
indicator. Thus each active private component can be treated as
a separate piece of the same class in~\eqref{eq:roleformula},
even on further subsets. Each inactive component is a direct
summand and can be detached. Inactivity alone would not justify
detaching an arbitrary subset of a piece.

At its \emph{entrance} an active piece is a whole shortened group
or an active part just created by a division. At entrance budget
$f$, detach its inactive private components, requiring their
union to fit $f$. A \emph{forest} is an unordered multiset
of rooted trees. Pair the active private components bijectively
with trees they admit, according to the following rules.
\begin{enumerate}
\item \emph{Stop at $s$}, for $0\le s\le f$. The component $U$ must satisfy $\dd(U)\le s$. The weight is $2^s$.
\item \emph{Divide, leaving budget $g$}, for $0\le g<f$.
Record a positive integer $u$ and two ordered child entries,
each inactive or a nonempty forest at budget $g$. With $v$
active entries, require $u+v-1\le f-g$. The component must
admit a split into nonempty parts of the indicated activities
with private cost
\[
                  p(A)+p(B)-p(A\cup B)=u .
\]
Each inactive part must fit $g$. Each active part must admit
its indicated forest, using the private components within that
part. Charge this event
\[
                         u\max(1,v)2^g .
\]
The weight of the tree is this charge plus the weights of
its child forests.
\end{enumerate}
The weight of a forest is the sum of the tree weights. At
every entrance budget $f$, including recursive entrances,
require weight at most $2^f$. These requirements are all
local. In particular there is no instruction for which
child to follow while the component is still intact.

\begin{lemma}\label{lem:events}
At any feasible node as above there is a choice of admitted
forests, one per group, with the following property. Replacing
the groups simultaneously by any distinct available shortened
groups of the same respective classes admitting those forests on
this side preserves feasibility at the given budget.
\end{lemma}
\begin{proof}
Use one successful hierarchy of~\eqref{eq:split} for all
groups together, separating direct summands for free before a
positive split. After detaching inactive private components,
restrict the hierarchy to the remaining labels, which is
legitimate by minor monotonicity.

\step{Routing an intact component}
Call a global component mixed for a private component $U$
if it meets $U$ and also contains a label outside $U$.
At a free separation an active $U$ meeting a mixed component
$C$ stays intact. Indeed $U\cap C$ must be active, since otherwise
it would be a proper direct summand of $C$. But splitting $U$
with at least one side active costs at least one even on
$U$ alone, since its private cost is positive. This is
impossible at a free separation. When $U$ meets no mixed
component, separate it as a whole and record a stop at the
current budget. It is then a union of global components.

At a split of cost $k>0$ from budget $j$, route intact components
without recording their paths. Record divisions of the others with $g=j-k$. Each
has ordinary local cost $u+v-1\le k$ by monotonicity of connectivity,
so the test holds even for an earlier entrance at $f>j$. In each
child detach inactive parts and recurse on the private components
of the active parts. At budget zero the dual description must be
independent, so no mixed component can remain.

\step{Paying for all descendants}
From any one forest entrance track its active private components
and their active descendants. At each reached node of budget $j$
we prove by induction on the remaining hierarchy that all future
charges for the \emph{whole collection} there sum to at most $2^j$.
The pieces have additive private ranks and share a class. Thus any
nonempty subcollection has rank equal to its total private rank
plus one. Two distinct pieces have connectivity one, so they stay
together at free separations. A piece can stop only when it is the
last one present.

Consider a paid split with cost $k$ leaving budget $g=j-k$.
Let $b$ be the number of children still having a tracked
active piece. Include pieces passing intact. Write $u_i,v_i$
for the data of the tracked pieces cut here. On the union
of the tracked pieces the split costs exactly
\[
                  \sum_i u_i+b-1\le k .
\]
This follows by adding the private costs and the changes in
the single indicator. In particular
\begin{equation}\label{eq:workbudget}
                b+\sum_i u_i\max(1,v_i)\le 2^k .
\end{equation}
For $b=0,1$ the left side is at most $k+1$ since $v_i\le b$.
For $b=2$ it is at most $2+2(k-1)=2k$.
Applying the induction hypothesis once per child retaining any tracked
piece, all later charges, including stops, are at most $b2^g$.
The charges at this split are at most $(2^k-b)2^g$.
This proves the weight bound, using just $2^j$ for a solitary
stop and passing the same budget through a free separation.
The argument works starting at every entrance, so the
recursive weight requirements also hold.

\step{Replaying the forests together}
The one successful hierarchy used to extract all the forests supplies
every unrecorded route. Pair each replacement's active private
components with the trees in its prescribed multiset and choose
witnesses for their local tests. The old occurrences supply the
positions, so the multiset needs no ordering.

Route each new component as before until its recorded event, keeping
the fixed labels in place. At a free separation remove each stop in
its own part. At a paid split divide just the components with a
recorded event there, using their local witnesses. Detach inactive
portions in the child where they arise. New inactive private
components at an entrance also separate freely, with their own
tested budget.

To verify costs, subtract the parent rank from the sum of
the child ranks using~\eqref{eq:roleformula}. An intact private
component contributes zero to the private difference, and
a divided one contributes its recorded $u$. The correction
depends only on fixed labels and the set of active classes
at each part, unchanged by the replacement. The calculation
applies also to a free separation with any number of parts,
including separate whole stops. Zero total cost means a direct
sum. A positive cost guarantees both sides are nonempty.
Thus the new hierarchy fits. In particular we charge the split
creating an inactive portion \emph{before} detaching it. Inactive
contractions leave $\rho$ unchanged by Lemma~\ref{lem:roleformula}.
\end{proof}

\subsection{Counting the forests}
\head{Counting the forests}

For a division of total tree weight $m$, the child forests
weigh at most $m/2$. Indeed they weigh at most $v2^g$ together,
covered by the division charge. We exploit this saving at
successive scales using the fact that a forest is unordered.

\begin{lemma}\label{lem:forestcount}
The number of distinct forests above of weight at most
$S\ge1$, allowing all entrance budgets, is at most
\[
                       2^{O(S/2^{\log^* S})}.
\]
Only events, their integer data and the child entries are
recorded. The entrance budget itself is external.
\end{lemma}
\begin{proof}
Let $F(S)$ count these forests, including the empty forest.
First $\log_2 F(S)\le C S$ for an absolute constant $C$.
Use parentheses for each multiset, in sorted order, and a
constant alphabet for the event types and child activities.
Write integers in unary. The stop charge pays for $s+1$
symbols and the division charge pays for $u+g+1$ up to a
constant factor. There are only two child entries per event.
This gives the bound even without using the sorting.

Put $N_{i+1}=2^{N_i^6}$ for a sufficiently large absolute
integer $N_0$, and
\[
                    \theta_i=\sup_{S\ge N_i}
                                  \frac{\log_2 F(S)}S .
\]
For $S\ge N_{i+1}$ store the multiplicities of all trees
of weight less than $N_i^2$. There are at most $2^{C N_i^2}$
types, by considering singleton forests. Thus
$2^{C N_i^2}\lceil\log_2(S+1)\rceil=O(S/N_i)$ bits suffice.

For each remaining tree of weight $m\ge N_i^2$ use
$O(\log_2(m+1))$ bits for $m$, the root data and the two
child weights, using self-delimiting integers. List the trees
in a fixed order with an end marker. This overhead summed
over trees is $O(S/N_i)$. A child of weight $w<N_i$ has
at most $2^{C N_i}$ possibilities, costing just $O(S/N_i)$
bits in total since there are at most $2S/N_i^2$ children
in this description. For the other children use their
indices among forests of weight at most $w$, taking at most
$1+\theta_i w$ bits. Their weights sum to at most $S/2$.
Consequently
\[
                \theta_{i+1}\le\tfrac12\theta_i+O(1/N_i),
                \qquad \theta_i=O(2^{-i}),
\]
since $\sum_i 2^i/N_i$ converges.

Finally $\log^* N_i\le i+O(1)$. For the ordinary tower
$T_0=2$, $T_{j+1}=2^{T_j}$ take a constant $b$ with
$N_0\le T_b^{1/12}$ sufficiently far out. Induction gives
$N_i\le T_{b+i}^{1/12}$ since $\sqrt T\le T/12$ there.
For $N_i\le S<N_{i+1}$ we thus have $\log^* S\le i+O(1)$,
as needed.
\end{proof}

\subsection{Testing the forests from one exchange table}\label{sec:fast-tables}
\head{Testing the forests}

We need to shorten groups while keeping every query near
the original basis.

\begin{lemma}\label{lem:aligned}
Given a basis $D$ of a matroid of depth at most $H$ on $m$
labels, the conclusion of Lemma~\ref{lem:protect} holds with
the extra condition that $D\cap Z$ is a basis of the retained
restriction, and with size bound
\[
                  (1+|A|)(3H+3)(8(3H+3))^H .
\]
One can find the set using just the table~\eqref{eq:exchanges}
of radius $2H+2$ at $D$, in time
$2^{O(2^H)}(m+1)^{O(H+1)}$.
\end{lemma}
\begin{proof}
Use the hierarchy and the weighted test in
Section~\ref{sec:algorithm}, with $3H+3$ in place of $2H+3$.
Write $M'$ on $E'$ for the current ambient restriction and
$D'=D\cap E'$ for its basis.
At a side $X$ the components $C$ of the contracted matroid
have private ranks $p_C=\nu(C)$ computed in $M'$. Then
\[
   |D'\cap C|\ge p_C,\qquad
   \sum_C(|D'\cap C|-p_C)=|D'\cap X|-\nu(X)\le\beta(X)\le H .
\]
At a failing side set aside all marked components and all
components with a strict excess here, then choose the layers and
maximum from the rest. The extra contribution to the test on
the unmarked components is at most $H4^{\beta(X)}$, since
$\beta(C)\le\beta(X)$. Hence some component is still omitted
and the size proof of Lemma~\ref{lem:smallside} applies
with the changed constants. The extension argument
works unchanged. The omitted components have total private
rank equal to the number of basis elements removed.
Their private ranks add on their union since they are whole
components after contracting the exterior. Thus the
surviving basis elements form a basis.

In each restriction $r(U)-|D'\cap U|=r(U)-|D\cap U|$, so the
original table still supplies all truncated excesses. Recompute feasible splits
in the hierarchy by Proposition~\ref{prop:local}, without
needing a deletion routine on trees. If a path suffices
because rank is at most the remaining budget, any nontrivial
split $Y_1,Y_2$ of $C$ works, since the private ranks sum to that rank
less the cost; with $\eta_C=|D'\cap C|-r(M'_C)\le H$ (as in
Lemma~\ref{lem:exchanges}), the rank excess of $E'\setm Y_1$ over $D'$
is at most $\eta_C+r(M'_C)\le 2H$ (and likewise for $Y_2$), so the
radius-$(2H+2)$ table gives the exact split cost. Complete the hierarchy
to singletons.
At a node $X$ the basis excess $|D'\cap X|-\nu(X)$ is at most $H$.
A basis of the contracted matroid on $X$ lies in $D'\cap X$
and can be found greedily. Local exchanges through radius
$H+1$ there use only the original radius $2H+2$, as in
Lemma~\ref{lem:exchanges} and Proposition~\ref{prop:local}. This gives
the splits, components and private optima. In the ambient restriction every side,
component and union of components of a side has connectivity
at most $H$, by~\eqref{eq:boundary-cost}. The ordinary rank
excess over the basis on any such union is at most its
connectivity. Thus the table suffices also for the weighted
tests and all the closure queries. There are only polynomially
many local searches and reductions, giving the stated cost.
\end{proof}

\step{From the original basis to the groups}
At threshold $t$ take radius $5t+10$ at the basis $D_0$ of
the original local input $M_0$ on $E_0$. Recall the excesses
$\eta_X$ from Lemma~\ref{lem:exchanges}. At budget $h$ our
input is $M=M_0/(E_0\setm X)$ with $\eta_X\le t-h$.
In the notation of Lemma~\ref{lem:free}, $E=X$ and $D\subseteq D_0\cap X$
is the current basis, with $|S\setm D|=k$.
Thus $X\setm D$ is a dual basis meeting $T$ in a basis of
$N\res T$, by the rank of $R=N/T$. Ranks in $R$ come from
ranks on $S$ by duality. To find the components on $T$ and
the implications~\eqref{eq:forces}, keep the basis on $T$
and adjoin $B_1$ or $B_2$. By complementation, each dual
exchange costs a primal basis test with at most $k+1$ labels
outside $D$.

For a group $J=J_j$ with $s_j=1$, the matroid $P$ in
Lemma~\ref{lem:roletrim} equals $M_0/(E_0\setm J)$.
Here
\[
 \eta_J=|D_0\cap J|-r_P(J)\le\eta_X+1 ,
\]
since $r_N(J)=t_j+1$, $J\setm D$ contains $t_j$ dual basis
labels on $J\cap T$, and $|(D_0\cap X)\setm D|=\eta_X$.
Find a basis $D_P\subseteq D_0\cap J$ greedily and test
$\dd(J)\le a$ by Proposition~\ref{prop:local} at that basis.
All these tests need radius at most $\eta_J+a$.

On success, for either side $i$ put $Y=L_i\cup J$. It is a side
of a cost-$k$ split by Lemma~\ref{lem:free}. Thus $\eta_Y\le\eta_X+k$.
The matroid $F$ is the restriction to $J$ of $M_0/(E_0\setm Y)$.
Extend $D_P$ to $D_F=D_P\cup\{e\}$ and protect the circuit $A$
as in Lemma~\ref{lem:roletrim}. Use Lemma~\ref{lem:aligned} at
$H=a+1$ for that shortening, now with $D_F\cap Z_J$ a basis
of $F\res Z_J$. It contains $A$, and removing $e$ gives a basis
of $P\res Z_J$ by the rank difference. The retained size is still
at most
\[
                  K=2^{O((a+1)\log(a+2))}.
\]
A radius-$b$ exchange in $F$ or its shortening needs at most
$\eta_Y+1+b$ at $D_0$, since $D_F$ has at most one label
outside $D_0$. For $P$ the bound is $\eta_J+b$. Since $k,a\le h-1$ and
$h\le t$, at $b=4a+8$ we have
\[
 \eta_Y+1+(4a+8)\le(t-h)+k+4a+9\le 5t+4<5t+10,
\]
and similarly $\eta_J+(4a+8)\le 4t+5<5t+10$. These estimates cover the
basis and circuit choices, the aligned reduction (which needs only
$2(a+1)+2\le 4a+8$) and exchanges through $b=4a+8$.
By complementation this gives the latter tables for the shortened
ranks $p$ and $r$ themselves.

\step{Rank tests needed for admission}
On the shortened group a subset $U$ of connectivity $b$
for $r$ has connectivity at most $b+1$ for $p$, by
$r-p=\sigma$. Rank excess over the respective basis is
bounded by connectivity. At every forest entrance it
suffices to consider subsets reached by successive private
component partitions and recorded splits. Passing to a
union of private components increases the connectivity
to the full group by at most one, since the split inside
the present set has private cost zero and ordinary cost
at most one. Taking a child of a recorded split increases
it by at most $u+v-1\le f-g$ at current budget $f$.
Both assertions follow by~\eqref{eq:boundary-cost} in the
dual. There are at most $a+1$ component steps and total
paid increase at most $a$ on a path. A local terminal
depth test can add at most $a$ further units by the split
recurrence. Thus the two connectivities along a feasible test
are at most $3a+1$ for $r$ and $3a+2$ for $p$.

Use radius $4a+8$ on both shortened duals. Require excess
\emph{strictly below} the radius at every lookup, discarding a
split if any needed rank is unreadable. Find private components by
enumerating bipartitions of private cost zero and taking the minimal
nonempty shores, including the whole set as an option. For terminal
tests enumerate binary splits at the prescribed budget by the same rule.

We fill the table in increasing budget. To justify it, start at
$Z_J$, where connectivity is zero, and follow the tests downwards.
At every reachable entrance the bounds above put both ranks on both
shores of every true private zero cut strictly within range. Thus
the component step is exact. Each division passing the rank and
budget tests preserves the bounds, as do the splits of any feasible
terminal witness. Hence no witness is lost, every accepted hierarchy
uses exact ranks, and entries outside these paths cannot affect
the answer at $Z_J$.

\subsection{Choosing the cutoff and matching the groups}
\head{Matching the groups}

\begin{proof}[Proof of Theorem~\ref{thm:events}]
Keep the path candidate, component steps, seed guesses and
minimization in Proposition~\ref{prop:local}. Use its full search
for remaining budget $h<8$. For $h\ge8$ choose the largest
integer $0\le a\le\min(h-1,\lfloor2\log_2 h\rfloor)$ for
which there are at most $2^{\lfloor h/8\rfloor}$ nonempty
forests of weight at most $2^a$ satisfying the syntactic
weight conditions. Allow any root entrance budget, enforcing child
bounds using the recorded $g$. At $a=0$ the only nonempty
possibilities are a stop at zero and a division with
$g=0$, $u=1$ and two inactive entries. The elementary encoding
in Lemma~\ref{lem:forestcount} permits enumeration with sorting
in $2^{O(h^2)}$ time, so this choice is uniform.
That lemma gives
\[
                2^a=\Omega\bigl(h\,2^{\log^*(h+2)}\bigr).
\]
Indeed test the power of two just below a sufficiently small
constant times the expression on the right. Its iterated
logarithm differs from $\log^*(h+2)$ by at most a constant,
and eventually it lies below both upper limits on $2^a$.

\step{Necessary tests before enumeration}
For a cost $k$ and a case of Lemma~\ref{lem:free}, reject if
the combined number of higher-rank groups ($s_j\ge2$) and
rank-one classes exceeds $4k2^{(h-k)/2}$. Test depth on each
rank-one group as above. Reject if more than $4k2^{h-k-a}$ of
them have depth greater than $a$, or if any do when $h-k\le a$.
These are necessary conditions by Lemma~\ref{lem:rare} on
the two children, each with seed rank at most $k$ and budget
$h-k$. Assign all groups other than the small ones individually
in every possible way.

\step{Matching}
For arbitrary counts a perfect matching checks only local conditions.
The proposed uses may fail to fit together. For counts extracted
\emph{jointly} from a successful pair of child hierarchies, every
admissible perfect matching preserves both height bounds.

Count small groups by class, side, entrance budget $0\le f\le a$ and
nonempty forest. Include an unrestricted count per class and side
for groups isolated at higher budgets. Guess counts summing to the
number of small groups. Match groups to these positions, respecting
class and, where specified, forest admission on that side at that
budget. Bipartite matching takes polynomial time by augmentation,
since a larger matching supplies an augmenting path in the symmetric
difference. For each guess admitting a perfect matching choose just
one. Split the original labels accordingly and solve both actual
children recursively. This ensures soundness for every guess.

\step{Why one matching suffices}
Take a seed division supplied by Lemma~\ref{lem:seed}
for an optimal split of cost $k<h$, and pass first to its representative
cost-$k$ completion in the corresponding case of Lemma~\ref{lem:free}.
By~\eqref{eq:res} the labelled residual matroid is unchanged, so the
maximum of the two child optima equals $\delta(M)-k\le h-k$ (even though
the two ordered child optima may change). Now take optimal hierarchies
for these two representative children at their actual optimal heights.
Normalize both hierarchies above $a$ so small groups stay intact,
recording those isolated there as unrestricted. At each first node of
budget $f\le a$ shorten all remaining groups there by
Lemma~\ref{lem:roletrim} and extract their forests jointly from the
common hierarchy of that node by Lemma~\ref{lem:events}.

Take any admissible perfect matching for these counts. Match positions
of each kind to their old occurrences by any bijection.
At each first low-budget node use replacements shortened \emph{for this
side}. Apply Lemma~\ref{lem:events}, then undo the contractions in
reverse order with the actual new exteriors by Lemma~\ref{lem:roletrim}.
At earlier splits all groups are whole, so~\eqref{eq:roleformula}
preserves costs. Each isolated small replacement fits since its depth
is at most $a$. Neither child optimum exceeds its representative value.
Thus Lemmas~\ref{lem:seed}
and~\ref{lem:complete} give one optimum even if $h$ has slack.

\step{Cost}
The $O(2^{h/2}(a+1)2^{h/8})$ counts take $O(h+1)$ bits
each since there are at most $|S|\le2^h$ groups, costing
$O((a+1)(h+1)2^{5h/8})$ bits in all. By the pretests and
$k2^{-k/2}=O(1)$, the individually assigned groups cost
$O(2^{h/2}+2^{h-a})$ bits. Since $2^a\le h^2$, the total bit cost is
\[
 O\bigl(2^{h/2}+2^{h-a}+(a+1)(h+1)2^{5h/8}\bigr)
 =O(2^{h-a})
 =O\left(\frac{2^h}{(h+1)2^{\log^*(h+2)}}\right).
\]
On each shortened group tabulate admissibility in increasing
budget by enumerating subsets, partitions and pairings. Use
subset dynamic programming for terminal tests. By the table
bounds the work per case is at most
$2^{O(h^2+K\log(K+1))}(m+1)^{O(t+1)}$. Here
$K=2^{O(\log(h+2)\log\log(h+4))}$, so $h^2+K\log(K+1)=o(\cost(h))$.

This work multiplies the number of search nodes only once.
The seed and four bases take $(m+1)^{O(k)}$ choices.
Along any path the costs $k$ sum to at most $t$, including
a final rejected attempt. Component steps and child choices
cost $(m+1)^{O(t+1)}$ in total. Finally $\sum_{h\le t}\cost(h)=
O(\cost(t))$. On the upper half of the range both denominator
factors vary by at most constants, and the lower half contributes
$O(2^{t/2})$.
\end{proof}

\begin{example}[Why a local match need not suffice]
Use cutoff two and no shortening.
In the dual take independent $x,u$, put $z=x+u$ and use the columns
$x^3,z,u_1,u_2,u_3,u_4$, where superscripts and subscripts indicate
copies. For the primal basis complementary to $x,u_1$, the
fundamental circuit of $u_1$ is the seed
$z,u_1,u_2,u_3,u_4$. Use initial and greedy bases
$u_1,u_2$ and forward order $u_3,u_1,z,u_4,u_2$. Only $z$ requests
the component $x^3$, on either side. The two greedy guesses force
$u_3$ to side two. The fixed parts are $u_1$ and $u_2,u_3$.

At entrance budget two, both free groups $J=(x^3,z)$ and
$J'=(u_4)$ of the same class admit a stop at two. Their private
matroids are a parallel four and a loop. Putting $J$ on side one
and $J'$ on side two fits. On side one separate two copies of $x$
at cost one, leaving a triangle. Side two is a parallel triple.

Swapping fails. The six columns $x^3,z,u^2$ are connected of rank
two. A split of cost two cannot leave independent children. At cost
one the child nullities sum to three. Each child would have to be a
direct sum of circuits and coloops, by dualizing a height-one tree.
Thus we need three disjoint circuits, necessarily parallel pairs,
but at most two parallel pairs are disjoint. The proposed
pair of stops does not come from a successful hierarchy.

Now record the successful hierarchy. Separating two copies of $x$
gives $J$ a division with $u=v=g=1$, inactive child $x^2$ and active
child $\{x,z\}$. The latter separates from $u_1$ at cost one and stops
at zero (total weight $2+1=3$). On side two, separating $u_4$ at cost
one leaves $\{u_2,u_3\}$ of depth one and records a stop at one for
$J'$ (weight $2$). Neither group can take the other's place. The singleton
$J'$ admits no division, and $\dd(J)=2$ rules out a stop at one.
\end{example}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Apply Theorem~\ref{thm:events} throughout Sections~\ref{sec:queries}
and~\ref{sec:rankaccess}, including minor minimization. For $m=2^{O(t)}$
the time bound absorbs the local polynomial and exchange table cost
$2^{O((t+1)^2)}$. The query bounds include lifts and keep the same order.
Sum over thresholds as before.
\end{proof}

\clearpage
\head{References}

\end{document}